\documentclass[12pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsfonts,amsthm,amssymb}
\usepackage[marginratio=1:1,totalwidth=15.75cm,totalheight=22.275cm]{geometry}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}
\usepackage{graphicx,xcolor}
\usepackage[shortlabels]{enumitem}
\usepackage{mathrsfs,tikz}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{mainthm}[theorem]{Theorem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{knowninput}[theorem]{Input}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newtheorem*{remark*}{Remark}
\numberwithin{equation}{section}

\hypersetup{pdftitle={Absence of invariant line fields and density of hyperbolicity for finite-type maps},pdfauthor={}}

\allowdisplaybreaks[1]

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}  
\newcommand{\Ch}{\hat{\C}}

\definecolor{ink}{HTML}{173950}
\definecolor{sea}{HTML}{056966}
\definecolor{rust}{HTML}{934824}
\newcommand{\fint}{\mathop{\rlap{\kern.18em$-$}\int}\nolimits}
\newcommand{\parthead}[2]{\clearpage\section*{Part #1. #2}}
\begin{document}
\raggedbottom
\emergencystretch=1.5em
\title[Invariant line fields and hyperbolicity]{Absence of invariant line fields \\
and density of hyperbolicity \\ for finite-type maps}
\author{}
\date{25 December 2026}
\begin{abstract}
Ye and Chen have recently announced an AI-assisted proof of the 
\emph{no invariant line fields} conjecture for rational maps, which
in turn implies the famous \emph{density of hyperbolicity} conjecture.
They also announce both results for the complex exponential family 
$z\mapsto \lambda e^z$, $\lambda\in\C\setminus\{0\}$.

This manuscript shows that the results extend to the more general setting
of \emph{finite-type maps} of Adam Epstein, defined on 
arbitrary open subsets of compact complex one-manifolds. We consider this to be 
the most general natural setting of one-dimensional complex dynamics in which 
the question makes sense. (It is known that even density of $J$-stability, a weaker
property than hyperbolicity, fails in general for spaces of transcendental entire
functions, even those with bounded singular sets \cite[Theorem~1.1(a)]{ER}.) 

More precisely, the manuscript proves the absence of measurable
 invariant line fields on the
 part of the Julia set where all iterates are defined, apart from those that
 arise from parts of the Julia set on which the dynamics is generated by 
 integral torus endomorphisms or flexible Latt\'es maps. 
 When the
 target one-manifold is connected, we deduce density of 
  hyperbolicity in full
 natural parameter spaces. 
 
 When the target is disconnected,
 there is a further possibility for stable behaviour of a singular value.
  For example, it may map into a connected 
 component on which the map restricts to an expanding torus endomorphism. 
 More generally, it could enter a collection of components with the following 
 property: the function is defined on a dense open subset of each component,
 any point of this subset maps again to the collection, and the restriction of the map 
 to these subsets has no singular values. 
 
 Thus
 the density theorem generalises to the following statement: for an open dense set of
 parameters, the orbit of each singular value meets such a collection of components,
 enters an attracting basin or leaves the closure of the domain of definition.
 \end{abstract}
\maketitle

\section*{Introductory remarks by Lasse Rempe}
\textcolor{red}{This manuscript is a research draft resulting from investigations 
  using generative AI
 (OpenAI Codex, mostly using Astra 6.3), following the announcement of the
  NILF theorem for rational maps by Ye and Chen. 
  With the exception of the above abstract 
 and these introductory remarks, as well as some adjustments to statements in the introduction,
  the article is written entirely by the AI agent. I provided AI
  prompts and suggested improvements to the statements of the theorems in the
  introduction, but the proofs were substantially produced by the AI. I do not
  claim to have contributed significant mathematical ideas to their development, 
  beyond pointing the AI to certain previously known results, nor to currently
  understand
  the proofs fully. I am sharing the manuscript because I feel that it makes sense to have
  the results available in this general form, and in the hope that others will build on 
  them, and that the complex dynamics community may work together towards a 
  shared human understanding of the proofs and their implications.}
  
\textcolor{red}{In writing the article, the AI agent has been asked to be scrupulous in
giving references to prior work. Of course, with work by AI, it is not always easy to 
see where the ideas originated, and this should be kept in mind when consulting
the manuscript.} 
  
\textcolor{red}{A Lean formalisation of the results of the manuscript is currently in progress, and will be made available when it is completed.}
 
\section{Introduction}\label{intro}
An attracting periodic orbit persists under small perturbations.
The same is true of a singular value falling into its basin.
Can every map be approximated by one for which the eventual
behaviour of \emph{all} singular values can be certified by
following their orbits for a finite time? For rational maps this
is the classical density of hyperbolicity problem, going back to
Fatou, with the historical qualification discussed by McMullen \cite[Section 4.1]{McM}. For a map defined on only part of a surface there is a
second robust outcome. An orbit can leave the closure of the
domain.

Stability can be detected by observing repelling cycles, while
hyperbolicity requires control of the singular orbits. The work
of Mañé, Sad and Sullivan \cite{MSS} and Lyubich \cite{Ly}
on rational maps made this distinction central. One possible
source of deformations invisible to the attracting dynamics is
a measurable direction at almost every point of a set of positive
area in the Julia set, preserved by differentiation. Stretching
along these directions changes the complex structure compatibly
with iteration. McMullen and Sullivan \cite[Theorem 6.9]{MS}
count the resulting parameters together with the contributions
of Fatou components for rational maps. The second half of this
paper makes a related count when a map is defined only on part
of a surface.

\subsection{The maps and the orbits}
We use the conventions of Epstein \cite{Eps,Toulouse} and
Banerjee, Buff, Canela and Epstein \cite[Section~1]{BBCE}.
\begin{definition}[Finite type]\label{ft}
Let $X$ be a compact complex one-manifold (a finite
disjoint union of compact Riemann surfaces). Let $W\subset X$ be open.

Let $f\colon W\to X$ be holomorphic and nonconstant on every
component. A value $v\in X$ is \emph{regular} if it has an open
neighbourhood $U$ such that for each component $V$ of $f^{-1}(U)$,
$f\colon V\to U$ is a homeomorphism onto $U$. The remaining values
form the \emph{singular set} $S=S(f)$. We call $f$ a
\emph{finite-type map} if $S$ is finite and no isolated point of
$X\setminus W$ is a removable singularity.
\end{definition}
In the definition of a regular value, note that the neighbourhood
depends only on $v$; i.e., \emph{all} components must map 
homeomorphically. If $v$ has a neighbourhood $U$ that is omitted by $f$, then
$f^{-1}(U)=\emptyset$, and $v$ is trivially a regular value. If $\Omega$ is
a connected component of $W$ and $\Sigma$ is a connected component of
$X$ with $f(\Omega)\subset \Sigma$, then $\Sigma\setminus S \subset f(\Omega)$. 
Indeed the number of sheets is locally
constant there off $S$, and deletion of finitely many points
keeps the component connected. For example, $z\mapsto e^z$ on
the plane with target the sphere has singular values $0,\infty$
and no critical point. 

\begin{definition}[Julia set and the survivor set]\label{julia}
The \emph{orbit} of a point $z\in X$ is the finite or infinite sequence 
$(z_n)_{n=0}^{N}$, with $0\leq N \leq \infty$, defined by the conditions 
$z_0 = z$ and $z_n\in W$, $f(z_n) = z_{n+1}$ for $n<N$, and that $N$ is maximal
with this property. 
Hence the orbit includes the first point outside
$W$, if there is one, and then stops. In this event we say that $z$ \emph{absconds}. 
If $z$ does not abscond, $N=\infty$. The set of non-absconding 
points is also called the \emph{survivor set}. 

The Fatou set consists of points having a
neighbourhood on which either all iterates exist and form a
normal family, or some defined iterate takes the neighbourhood
into $X\setminus\overline W$. Write $J=J(f)$ for its complement and
\[
 J_\infty(f)=J(f)\cap\{z\in W\colon f^n(z)\in W\text{ for all }n\ge0\}.
\]
In other words, $J_{\infty}(f)$ consists of all points in the survivor set that do not
 have a neighbourhood on which all iterates are defined and form a normal family. 
\end{definition}

\begin{definition}[Line fields]\label{fields}
A line of angle $\theta$ modulo $\pi$, in a local conformal coordinate, is represented by
$e^{2i\theta}$. We allow the
coefficient zero wherever no line is specified. Thus a measurable
line field is represented by a measurable Beltrami differential
$\mu$ of modulus zero or one. We call it invariant under a finite-type map
$f\colon W\to X$ if
\[
        \mu(z)=(f^*\mu)(z)=\mu(f(z))\frac{\overline{f'(z)}}{f'(z)}
        \quad\text{for almost every }z\in W .
\]
Support on a set means vanishing almost everywhere off it.
A unit field is \emph{regular} on an open set if locally it is
the pull-back of the horizontal line field in a conformal coordinate.
\end{definition}

If $f\colon W\to X$ is a finite-type map, a \emph{cycle of whole components} 
consists of components $\Sigma_0, \Sigma_1,\dots , \Sigma_n=\Sigma_0$ 
of $X$, where $n\geq 1$, such that each $\Sigma_j$ is contained in $W$ and 
$f(\Sigma_j) = \Sigma_{j+1}$ for $j=0,\dots,n-1$. 
The \emph{first return} to $\Sigma_j$ is $f^n$, assuming that $n$ is chosen minimal. 
When $X$ is connected the only possible
cycle is $X$ itself, with $W=X$. We say that a cycle is of \emph{flexible Latt\`es type}
if each $\Sigma_j$ is a sphere, and the first return maps are flexible Latt\`es maps. 
We say that a cycle is of \emph{integral 
torus type} if each $\Sigma_j$ is a torus, and the first
return maps are non-injective integral torus endomorphisms (i.e., linear maps
of the form $z\mapsto az$ in suitable flat coordinates, where $a\in\Z$ and $\lvert a\rvert > 1$). 

Both flexible Latt\`es maps and integral torus endomorphisms are well-known to
support invariant line fields. In the toral case, these are simply 
the line fields corresponding to straight parallel lines. In the flexible 
Lattès case the map is double-covered by an integral torus endomorphism, and the invariant
line field is obtained via this double cover. 
In this case, the field is regular away from the branch values of the double cover.

The following theorem shows that these are the only cases. 

\begin{mainthm}[Classification of Julia line fields]\label{mainA}
Let $f\colon W\to X$ be a finite-type map that has
no cycles of whole components of flexible Latt\`es or integral torus type.
Then $f$ supports no non-zero measurable invariant line field on $J_{\infty}(f)$.

More generally, if $f\colon W\to X$ is any finite-type map, then every invariant
measurable line field supported on $J_\infty(f)$ is obtained as
follows, up to sets of area zero.

Choose a (possibly empty) collection of cycles of flexible Latt\`es or integral torus type.
For each chosen cycle, choose a standard
 invariant line field for the first return map on one of the components
 (regular except possibly at finitely many values). Pull back by the first entry to
 the chosen components, and extend as zero elsewhere. 
 
 (Conversely, every such choice yields an invariant line field supported on $J_{\infty}(f)$.)
\end{mainthm}
In particular, when $X$ is connected, we obtain the following.

\begin{corollary}
 Suppose that $f\colon W\to X$ is a finite-type map, where $X$ is a Riemann surface
  and $W\subset X$ is open. Then $f$ supports no non-zero 
  measurable invariant line field
  on $J_{\infty}(f)$, unless $W=X$ is a torus or a sphere, and $f$ is a 
  non-injective integral toral endomorphism or a flexible Latt\`es map, respectively. 
\end{corollary}

\subsection{Parameters and the density question}
\begin{definition}[Hyperbolicity]\label{hyp}
A singular value $s$ is \emph{captured} if its orbit tends to an
attracting cycle, possibly superattracting. It is \emph{stably absconding}
if an iterate $f^n(s)$, $n\geq 0$, lies in
$X\setminus\overline W$. We call $f$ \emph{hyperbolic} (with respect to $X$) if every singular
value is captured or is stably absconding.
\end{definition}
Both conditions are open under natural perturbations (meaning perturbations under 
which the functions and the sets of singular values move continuously; see below for 
formal definitions.) For the
first, a finite segment reaches an absorbing disc for the first return near a point of the attracting cycle,
which is stable under small perturbations of the map. Similarly, stably absconding
behaviour is stable under perturbations. 
 
If $W$ is dense, only capture is possible for a hyperbolic
map. In particular, this notion of hyperbolicity does not allow an omitted singular
value on the boundary; i.e., a transcendental entire function $f\colon \C\to\C$ is
never hyperbolic with respect to $X=\Ch$.

Note that expanding torus maps, which have no singular
values and whose whole non-wandering set is repelling, are 
included in our definition of hyperbolicity. 
We return to this example in Section~\ref{full}.

Let $f\colon W\to X$ be a finite-type map. Epstein defined a natural 
finite-dimensional parameter space associated to $f$. Informally speaking,
it consists of all finite-type maps $g\colon \tilde{W}\to \tilde{X}$ for which there
are quasiconformal homeomorphisms $\phi,\psi\colon X\to \tilde{X}$ with 
$\psi(W)=\tilde{W}$, $\phi\circ f = g\circ \psi$ and such that the complex dilatation
of $\psi$ vanishes off $W$, and $\phi$ and $\psi$ are isotopic. 
(More formally, the deformation space consists of equivalence classes of $g$ and
markings $(\phi,\psi)$; see Definition~\ref{markedspace} for a formal definition.) 
We note that, when $X$ is not a sphere, $\tilde{X}$ and $X$ may (and, in general, 
will) not be conformally equivalent to each other. 

\begin{mainthm}[Density in full natural parameters]\label{mainB}
Let $f\colon W\to X$ be a finite-type map, where $X$ is a compact Riemann surface.
Then hyperbolic maps form a dense open set in the Epstein deformation
space. 

In particular, hyperbolic maps are dense in the space of 
rational maps of degree at least two.
\end{mainthm}

\subsection{The holomorphic case}

An entire function is called \emph{hyperbolic} (with respect to $\C$) if all \emph{finite}
singular values are contained in attracting basins. The natural deformation spaces
of finite-type entire functions were defined by Eremenko and Lyubich \cite[Section~3]{EL}. We may 
ask about density of $\C$-hyperbolicity in these parameter spaces.

The question can be generalised. Let $f\colon W\to\Ch$ be a finite-type map with $\varnothing\ne W\subset\C$ that omits $\infty$. Then $\infty\in S(f)$. Following
Epstein, we may consider the
 submanifold of the parameter space described above where $\phi,\psi\colon \Ch\to\Ch$ 
 fix $\infty$. We say that $f$ is $\C$-hyperbolic if every \emph{finite} singular
 value is either captured or stably absconding. 
 
 \begin{mainthm}\label{mainC}
  $\C$-hyperbolicity is dense in every parameter space of holomorphic finite-type
   maps, as described above. 
 \end{mainthm} 

\subsection{Disconnected range}
With several components a critical value can land on an
expanding torus and remain there under all perturbations.
The critical value is singular for the whole map, but the
restriction to the torus is an unbranched covering.

\begin{mainthm}[Density for a disconnected target]\label{mainD}
Let $f\colon W\to X$ be a finite-type map with possibly disconnected
target. There is a dense open set in its Epstein deformation space
on which every singular value is captured, is stably absconding,
or has an iterate, possibly of order zero, in a union of components
of the target with the following properties.
\begin{enumerate}[(i)]
\item The domain is dense in each of these components.
\item Every point of the domain in the union maps back into the union.
\item The restriction of the map to these components has no singular values.
\end{enumerate}
\end{mainthm}

Theorem~\ref{severalB} specifies which components can be used in
the third alternative. They need not form a cycle of whole
components.

\subsection{Origins of the argument}
At a Lebesgue point of a line field, magnification gives an almost
constant direction. If a sequence of iterates maps smaller and
smaller neighbourhoods univalently to discs of a fixed size,
invariance makes that direction regular on a physical open set.
This underlies the work on the conical Julia set of McMullen
\cite{McM}, Rempe and van Strien \cite{RvS} and Mayer and Rempe
\cite{MR}. The problem is to find useful magnifications when the
available target discs shrink as well.

Ye and Chen \cite{YeChenRational2026} give an argument for absence of invariant
line fields for rational maps of degree at least two except for
flexible Lattès maps, and density of hyperbolicity in every such
degree. We use their return theorem, their estimates for repeated
inverse branches and their two choices of first visits. References
of the form \cite[(13.5)]{YeChenRational2026} use their numbering. The passage from
critical points to singular values requires control of components
of unbounded degree and of universal coverings of punctured discs.
The energy argument has an earlier history. Ye and Chen
\cite[acknowledgements]{YeChenExponential2026} credit Drach's Dirichlet energy
approach to the covering lemma of Kahn and Lyubich
\cite{Drach,KL}. Drach in turn points to hyperbolic area arguments
for wandering domains \cite[Remark 4]{Drach}. These are sources
of ideas. The particular two sums over times used here follow \cite[Section~13]{YeChenRational2026}.

For a natural family of entire functions with no open set of
$J$-stability see Astorg, Benini and Fagella
\cite[Proposition~6.1]{ABFM}. For bounded singular sets,
Epstein and Rempe-Gillen give an open set of instability in
the full deformation space and also in a family of translations
$z\mapsto f(z)+\beta$ \cite[Theorems~1.1(a) and~1.2(a)]{ER}.

The deformation argument uses Epstein's description of the
cotangent space \cite{Eps,Ast}, his idea of testing a Herman
ring by a quadratic differential with a jump \cite{Slides}, and the
parameter islands and logarithmic tract arguments of Astorg,
Benini and Fagella \cite{ABF}. For the history of quasiconformal
deformations in the entire case see Eremenko and Lyubich \cite{EL}.
For the equivalence of the usual definitions of hyperbolicity for
transcendental entire functions see \cite[Theorem~1.3]{RS}.
We explain the passage to varying compact surfaces and count
contributions only after pairing against quadratic differentials.
We assume standard complex analysis, iteration and quasiconformal
theory as in \cite{Ahl,Mil,Hub}.

\subsection{How the proof is organised}
The return theorem rules out iterates approaching the identity in
charts where the field becomes regular. The hard point is that an
earlier iterate can be even closer to the identity. Part~I analyses
this phenomenon in the same coordinates as the supposed return.
On a first reading one can take Proposition~\ref{R} as an input
and proceed directly from Section~\ref{cover} to Part~II.

Part~II measures how much a small disc contracts under successive
inverse branches. A large total change forces many inverse
branches to pass near one another. Two nearly equal branches
give precisely the return excluded in Part~I. Part~III applies
this principle inside the domain of a limiting map. It continues
local symmetries up to the boundary and leaves only a short list
of possible images.

Part~IV uses the symmetries of one more iterate, on a whole
component over a singular value. Typically the source disc can
then be enlarged. If it was already nearly maximal, the last
map must be quadratic. Repeating the test at two radii forces an
incompatible pair of singularities of the limiting field. Part~V
takes up the density problem. Its only dependence on the detailed
rescaling arguments is via the conclusion of Theorem~\ref{mainA}.

We start with a connected target and a nonempty proper domain
in Sections~\ref{cover}--\ref{count}. Subsection~\ref{planeproof}
proves Theorem~\ref{mainC}, including the entire case.
Section~\ref{full} covers rational maps and the other full domains. Part~VI passes to a
possibly disconnected target. Section~\ref{visits} treats first
returns to individual components, and Section~\ref{general-density}
proves Theorem~\ref{mainD}.

\clearpage
\tableofcontents
\clearpage
\section{Coverings, coordinates and limits}\label{cover}
Until Section~\ref{full}, assume that $X$ is connected and
$\varnothing\ne W\subsetneq X$.
\begin{definition}[Islands and singular arrivals]
An island over a Jordan domain is an open set mapped conformally
onto it. Fix pairwise disjoint coordinate discs $B_s$ with disjoint
closures at the singular values, and coordinates $w_s$ vanishing at
$s$. A step $u\mapsto f(u)\in B_s$ is a \emph{singular arrival}
at $s$ if its component over $B_s$ is branched or covers
$B_s\setminus\{s\}$ universally. Thus proximity to $s$ is only
half the test. A regular sheet over the whole disc never counts.
Write $S_\infty(f)$ for the singular values in the survivor set.
Let $D$ be the union of the orbits of the singular values that
abscond, including their first points outside $W$.
\end{definition}
\begin{knowninput}[Iteration theory]\label{islands}
A finite-type map has the Ahlfors islands property. In particular,
given sufficiently many Jordan domains with disjoint closures,
arbitrarily near any boundary point there is an island over one of
them. For iterates, one domain in such a collection has an island
of some iterate in \emph{every} open set meeting $J(f)$. The time
may depend on the open set. The Julia set is perfect, repelling
periodic points are dense in it, and Julia and Fatou membership
are invariant along defined steps.
\end{knowninput}
See \cite[Section 2, Theorem 2.2 and Lemma 2.3]{MR}, after
Baker and Epstein. The elementary case there is a conformal
isomorphism onto $X$, impossible for $W\subsetneq X$ by compactness.
Definition~\ref{julia} uses their convention. We also use
\cite[Theorem 6.1]{MR} for an invariant differential of type
$(-1,1)$ regular on a full complex neighbourhood of a Julia
point. Their classification forces full domain in that case.
For a field supported on $J_\infty(f)$, any regular patch meets
$J(f)$, since it has modulus one almost everywhere there.
Throughout the connected proper-domain proof of Theorem~\ref{mainA} we may therefore
exclude a regular field on any physical open patch.

\begin{lemma}[Components over a disc]\label{components}
For $F=f^n$, take a disc $B_a$ containing no defined $f^i(s)$
with $s\in S(f)$, $0\le i<n$, other than possibly $a$. Let
$\chi_a$ map $B_a$ conformally onto $\mathbb D$ with $\chi_a(a)=0$.
Each component $U$ of $F^{-1}B_a$ admits a conformal parametrisation
$\phi$ onto $U$ of one of the forms
\[
 \begin{aligned}
 \chi_a F\phi(u)&=u^d &&(u\in\mathbb D,\ d\ge1),\\
 \chi_a F\phi(v)&=e^v &&(\Re v<0).
 \end{aligned}
\]
\end{lemma}
\begin{proof}

Indeed $F$ covers off the finite list of defined singular images of
orders less than $n$, by successive lifting. Deleting the discrete
preimages of $a$ keeps the component connected. Connected coverings
of the punctured disc are the punctured power maps and the universal
covering. In the universal case no puncture is filled, since a point
over the centre would produce a finite cycle in the monodromy. In the
finite case the embedded punctured disc extends injectively over its
puncture. For example the embedding has finite area, so has a removable
singularity. Equivalently, the images of a sequence of shrinking
circles have lengths tending to zero by Cauchy--Schwarz and finite
area. The inner tails lie on their small sides, since a fixed open
piece of the outer annulus lies on the other side. This gives the
unique limit and then removability. Injectivity forces local degree
one at the filled puncture.

For clarity, the point so obtained must be in $\operatorname{dom}F$.
Otherwise $F$ would extend across a missing point with a whole punctured
neighbourhood in its domain. If the point were missing already from
$W$, it would be an isolated singularity of $f$. A nonremovable such
singularity has dense cluster set in $X$ (omitting an open disc gives
removability by Picard). Composing with the nonconstant $f^{n-1}$ on
a disc in its domain contradicts the unique limit of $F$. If the
point belongs to $W$, its image has a punctured neighbourhood in
$\operatorname{dom} f^{n-1}$ and $f^{n-1}$ has a unique limit there,
by local mapping degree. Induction finishes the argument.

\end{proof}
In particular for $n=1$ shrinking $B_s$ concentrically does not
change the type of an arrival in the smaller disc. We will refer
to the second model as a logarithmic component.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.91,>=stealth]
\draw[ink] (0,1.45) circle(.71);
\fill[ink] (0,1.45) circle(1.6pt);
\node[left] at (-.84,1.45) {$u^d$};
\draw[sea,thick] (-.98,-1.7)--(.67,-1.7)--(.67,.1)--(-.98,.1);
\draw[sea,dashed] (-.3,-1.7)--(-.3,.1);
\foreach \y in {-1.3,-.8,-.3} {\fill[sea] (-.3,\y) circle(1.5pt);}
\node[left] at (-1.02,-.8) {$e^v$};
\draw[ink,thick] (5.1,.22) circle(1.15);
\fill[ink] (5.1,.22) circle(1.6pt) node[below] {$s$};
\draw[sea] (5.1,.22) circle(.51);
\draw[->,ink] (.96,1.45) to[bend left=11] (3.97,.94);
\draw[->,sea] (1,-.8) to[bend right=11] (3.85,-.28);
\node[align=left,right] at (6.45,.86) {\small branched if $d\ge2$};
\node[align=left,right] at (6.45,-.4) {\small centre omitted below};
\end{tikzpicture}
\caption{Two components over the same disc. The smaller target
circle lifts to a circle in a power component. Its lifts in the
left half-plane lie on a vertical line, with parameters differing
by $2\pi i$ over a given value.}
\end{figure}

\subsection{Continuing identities and bounding periods}

By the covering property off $S(f)$, every inverse germ of $f^n$
continues along paths avoiding the defined $f^i(S(f))$ for $0\le i<n$.
At a puncture where an iterate is defined on the punctured disc
and has a limit, the iterate must be defined at its centre. Indeed
if the first arrow is missing, the singularity is isolated. It is
essential and has dense cluster set in $X$ by nonremovability and
Picard. Two small discs in the remaining domain with disjoint terminal
images contradict convergence. Otherwise use local mapping degree
of the first arrow and induction. This also proves the assertion
for an iterate of length one. Consequently equality $f^a P=Q$ on
a patch between embeddings of a connected domain extends to the
full domain. Continue the selected inverse over $Q$ away from its
finite exceptional list, then apply the puncture assertion there.
The identity case $P=Q=\mathrm{id}_X$ shows there are no open
identity germs of positive iterates.

The finite-type islands property supplies dense repelling periodic
points in $J(f)$ and the usual Julia and Fatou invariance wherever the
iteration is defined. For the parabolic estimate we only need a
dense Fatou set when there is a parabolic basin. Apply the island
lemma above to disjoint Jordan discs in that basin. Every
open set meeting $J(f)$ then contains an open subset mapping into
the basin under an iterate.

Each cycle of immediate attracting or parabolic components uses a
singular value. Otherwise each component maps by covering onto
the next. Indeed it is a component of the full preimage by complete
invariance and connectedness. The hyperbolic metric is then locally
preserved. This excludes an attracting point, and also a parabolic
petal, by the summable derivative errors in the Fatou coordinate
approximation used in Section~\ref{timeform}. The
components are hyperbolic since there are infinitely many Julia
points. Hence the relevant periods and least tangent periods are
bounded at each fixed map. This argument concerns actual cycles
in $W$.

\begin{definition}[Scales and limits]\label{scales}
Fix a smooth conformal metric and a finite atlas with relatively
compact subcharts. A chart at $p$ in units $r$ is the inverse of a
coordinate centred at $p$ and normalised to have derivative norm
one, evaluated at $rz$. Physical distance means distance on $X$.
Metric distortion tends to one as $r\to0$. We write $a\lesssim b$
if $a\le Cb$ with a uniform constant and $a\asymp b$ if both
comparisons hold. Subscripts indicate allowed dependencies. A
prefix of $f^n$ is $f^j$ with $0\le j\le n$, strict when $j<n$.
The remaining $n-j$ steps form the complementary segment.
\end{definition}
Fields converge in strong local $L^1$. At a Lebesgue point $p$
with $|\mu(p)|=1$, rescalings about $p_n$ in units $r_n\to0$
with $d(p_n,p)=O(r_n)$ have constant unit limits after choosing
a limiting phase. Indeed every fixed parameter disc lies in a
disc about $p$ of radius $O(r_n)$. Local changes of coordinate
converging univalently preserve this convergence by area change
and approximation by continuous functions.

\begin{definition}[Simultaneous limits]\label{limits}
As in \cite[Section~16]{YeChenRational2026}, fix a free ultrafilter on the positive
integers. This is a collection of sets, called large here, closed
under finite intersections and enlargement, containing no finite set,
and containing exactly one of any set and its complement. Eventually
means on a large set. A sequence tends to a point if it lies
eventually in every neighbourhood of the point.
\end{definition}
Such a choice exists by extending the cofinite filter using Zorn's
lemma. Every sequence in a compact Hausdorff space has a unique
limit in this sense. Indeed the closures of the images of large
sets have the finite intersection property, and two different
limits would have disjoint neighbourhoods. In particular there
is a unique choice from a finite partition. The point is to use
the \emph{same} notion of limit at two different radii. No
intersection of countably many large sets is required. In a
successive limit we first fix an outer index and take the inner
limit. Uniform estimates needed afterwards will be indicated.

\begin{knowninput}[Averages on discs]\label{maximal}
For $u\in L^1(\mathbb C)$ and $b>0$, the set of points where
some centred disc average of $|u|$ exceeds $b$ has area at most
$C\|u\|_1/b$. Almost everywhere the averages of $|u-u(z)|$ over
discs centred at $z$ tend to zero with the radius. These are the
Hardy--Littlewood maximal inequality and the Lebesgue differentiation
theorem \cite[Chapter~3]{SS}. We also use inner regularity and
Egorov's theorem \cite[Chapter~1]{SS}, which gives uniform
convergence off a set of arbitrarily small measure for an almost
everywhere convergent sequence on a set of finite measure.
\end{knowninput}

\parthead{I}{Returns in a chart where the field is regular}
\section{The return theorem and the cost of punctures}\label{green}
\begin{prop}[Return theorem, following {\cite[Theorem~12.1]{YeChenRational2026}}]\label{R}
Let $\mu$ be an invariant line field supported on $J_\infty(f)$.
Let $Y_n$ be univalent charts of a fixed disc into $X$ with
$Y_n^*\mu$ converging to a regular unit field. There are no
positive times $h_n$ with $Y_n^{-1}f^{h_n}Y_n$ eventually defined
on each compact subdisc and converging locally uniformly to the
identity.
\end{prop}
This is the return assertion, denoted by (R). We present the
argument of \cite[Sections~4--12]{YeChenRational2026}, with the changes needed for
finite type. The contradiction will come from two iterates
moving like small translations in opposite directions.
Translations along independent directions are excluded first.
The analytic difficulty is to produce a negative displacement
using only positive time. The construction in Section~\ref{timeform}
does this by following a flow until its first return.

\begin{definition}[Covering radius and Green function]
For a hyperbolic open set $V$ we use its component containing
the point under consideration.

We use the curvature $-1$ metric with density $\lambda_V$ and put
$R_V=2/\lambda_V$. The Green function $G_V$ has singularity
$-\log |z-z_0|$. We set it to zero off the component containing the
pole. The required domains are Greenian because they omit a set of
positive capacity. In the proof with isolated returns one can use the
obstacle disc for this assertion.

Equivalently $R_V(z)$ is the derivative norm of a universal
cover from the unit disc taking zero to $z$. Put $R_V=0$ off
$V$. We use the least positive Green function with the indicated
logarithmic pole, obtained by taking increasing limits on smooth
relatively compact subdomains.
\end{definition}
For the potential theory background see \cite{AS,Ra}. In a plane
coordinate we use $\Delta=\partial_x^2+\partial_y^2$,
so $-\Delta G/(2\pi)$ has a positive unit atom at the pole.
A domain is Greenian if this exhaustion limit is finite off
the pole. Section~\ref{levels} gives the comparison with a
logarithmic potential that ensures finiteness and decay at the
boundary of the domains used there.

\begin{definition}[Exit measure and charge]
For a smoothly bounded relatively compact domain $V$, the
\emph{exit measure} or \emph{harmonic measure} $\omega_V^p$ is the
probability on $\partial V$ whose integral against continuous
boundary data gives their harmonic extension at $p\in V$.
The \emph{charge} of a potential $u$ is $-\Delta u/(2\pi)$ in
distributions. With the zero extension of $G_V$ we have
\[
        -\Delta G_V(\cdot,p)/(2\pi)=\delta_p-\omega_V^p .
\]
Indeed, against a smooth test function this is Green's formula
for the difference between the function and the harmonic extension
of its boundary values. In particular moving a pole to the
boundary with this distribution preserves its effect against
harmonic test functions. For rougher boundaries we use exhaustion
and identify the limiting measure when needed.
\end{definition}

\subsection{Two bounds for the loss of hyperbolic derivative}
A covering preserves the hyperbolic metric. Removing the singular
values makes this true at the price of shrinking the source and
target. We need a bound linear in the Green function for long
isolated returns, and a quadratic bound for repeated inverse
branches. A regular sheet near a singular value requires a
separate estimate.

For a component $V$ of $f^{-1}D$ and $y=fx$ put
\[
 H(x)=\log\frac{\lambda_V(x)}{|f'(x)|\lambda_D(y)}.
\]
For $y\notin S(f)$ we have
\[
 0\le H(x)\le\sum_{s\in S(f)\cap D}
           \min\{G_D(y,s),G_D(y,s)^2/6\}.                     \tag{A1}\label{eq:A1}
\]
Indeed puncture the target at all its singular values and the source
at all their preimages. On the remaining surfaces there is a
covering, so the first upper bound is the increase of $\log\lambda_D$
on puncturing. On the universal covering disc a single puncture
$a$ increases this logarithm by $\log(\sinh t/t)$ for
$t=G_{\mathbb D}(z,a)$, by moving the puncture to the origin. This is
at most both $t$ and $t^2/6$, by $\sinh t\le te^t$ and the power series.
For a finite set of punctures the increases are subadditive. If $u$
is an increase, then
$\Delta u=\lambda_{\mathbb D}^2(e^{2u}-1)$. The sum of the single
increases has Laplacian at most the right side for that sum. A
positive maximum of the difference is impossible. At each puncture
comparison with a small punctured disc gives the boundary inequality,
and at the outside circle one uses inscribed hyperbolic discs of
radius tending to infinity. Pass to all lifts by increasing finite
sets. The densities converge by taking limits of centred covers,
using Hurwitz at each puncture and Schwarz's lemma in the limiting
domain. The sum of the disc Green functions over any one fibre is at
most the lifted $G_D$ by comparison on the disc. This proves (A1).

For the square estimate we use a collar integral on a fixed annulus. Let $B$ be a fixed coordinate disc about $s$ of radius one,
and suppose there is an inverse on $B$ through $x$, $|y|\le1/4$.
Use $E$, the component of $D\cap\{|w|<3/4\}$ containing $y$. Assume
$D$ lies in a fixed hyperbolic open surface whose disc covers form
a normal family in $X$, as for $X\setminus H_0$ with a fixed
Cantor repeller $H_0$. Then
\[
 H(x)\le C\int_{1/2<|v|<7/8}G_D(y,v)^2\,dA(v).                 \tag{A2}\label{eq:A2}
\]
The inverse and inclusion
bound $H$ by $u=\log(\lambda_E/\lambda_D)$ at $y$. To stay away from
the artificial boundary, take $b=\operatorname{arcosh} e^u$ in $E$
and work on $|w|<5/8$. This function is subharmonic. For the
normalised disc lift $g$ of the inclusion at any point, put
$a=|g'(0)|=e^{-u}$. Schwarz--Pick on $g(z)/z$ gives
$|g''(0)|\le2(1-a^2)$, hence
$|\nabla u|\le\lambda_E (1-a^2)/a$ in a plane chart. Thus
$|\nabla b|\le\lambda_E\sinh b$. Substitution in
$\Delta\log\cosh b=\lambda_E^2\tanh^2 b$ proves the assertion.
If equality in Schwarz's lemma ever occurs the claim is immediate.
On $|w|\le5/8$ the function $b$ is bounded uniformly by lifting a
fixed small disc of the centred cover of $D$. It tends to zero at
the actual boundary of $D$ in that region, since all compact
subdiscs of those covers shrink at such a boundary for each fixed
$D$, by omission of the limiting point and normality.

Take a smooth cutoff $\chi$ equal to one on $|w|\le 17/32$, zero
outside $|w|<19/32$, and put $b_\epsilon=(b-\epsilon)_+$.
Green's formula and one integration by parts give
\[
 2\pi b_\epsilon(y)\le
 \int b_\epsilon(2\nabla\chi\cdot\nabla G_E+G_E\Delta\chi).
\]
The product with the cutoff is compactly supported inside $E$.
On this smaller annulus the $L^2$ norm of $\nabla G_E$ is bounded
by a constant times the $L^2$ norm of $G_E$ on the larger annulus
in (A2). Indeed on a smooth exhaustion integrate against $\zeta^2G$
for an intermediate cutoff $\zeta$ away from the pole, then pass
to the limit. This avoids assumptions on smoothness of $\partial E$.
Let $\epsilon$ decrease to zero and use
$u=\log\cosh b\le b^2/2$ and $G_E\le G_D$ to get (A2).
Only the fixed area measure on the annulus is needed.

Along an orbit segment, apply (A2) to the entire step when the regular inverse
is available and a singular value is close. Otherwise apply (A1). This
rule is chosen \emph{per step}, so at a singular value reached on a
regular sheet we never evaluate (A1) at its pole.

\section{Isolating a return}\label{iso}
First consider a return whose intermediate images of a small
disc are disjoint. We will see that convergence to the identity
then extends to much larger discs. Applying this at the largest
possible radius of univalence forces an earlier return.
\subsection{Coordinates for comparing two iterates}\label{lifts}

On the sphere put a missing point at infinity and two different
points of a common fibre at zero and one. An injective proper-domain
example cannot occur. Over the complement of the finite singular
set its global inverse would be an embedding extending across
the punctures by finite area and hence an automorphism, giving
removable points. Any strict prefix of a univalent positive iterate
omits infinity and at least one of zero and one. Thus the charts
have bounded spherical derivatives on smaller discs by Koebe applied
to the difference from the omitted finite point. They are a normal
family. In particular if $Y$ is such a chart on $D(0,R)$ then
\[
       |Y'(0)|R\le4(1+|Y(0)|).
\]
All proper prefixes are holomorphic in the same affine coordinate,
even if the omitted finite point varies.

In positive genus use the universal covering plane or disc of the
surface. Every embedded chart has a univalent lift. Write $a(w)$
for the supremal Euclidean radius of a disc at $w$ on which the
covering projection is defined and injective. By Koebe each such
lift $Y$ satisfies $|Y'(0)|R\le4a(Y(0))$. This estimate does not
depend on the surface. For a fixed surface the charts are normal
as maps into the surface, by the hyperbolic metric or, on a torus,
the area bound and the mean inequality for the derivative squared.
In comparing charts at the same image take coincident lifts there.
Charts on discs exhausting the plane shrink physically on compacta
at each fixed surface, by choosing centred lifts and distortion.

The affine and lifted charts just described
suffice for all uses of Koebe. In genus zero the finite pair in a
fibre and a missing infinity replace the two critical points.
For positive genus one extra observation is useful. If an embedded
chart on a disc of radius $r$ has lift $P$, the projection is
injective on the disc about $P(0)$ of radius $r|P'(0)|/4$. This
follows by inclusion in the lifted image. Consequently a secant at
an input distance $o(r)$ has size $o(a(P(0)))$ in the lift, where
$a$ is the projection radius just defined. Two such secants from
a common starting value with the same projected image are
equal. This statement is uniform in the surface. It applies with
$O(\alpha r)$ for sufficiently small fixed $\alpha$ and the
corresponding $O(\alpha)$ error. The extension of a lifted return
on expanding discs always includes injectivity of projection of
the input discs in question. A disc on which the physical return
is univalent has all its prefixes univalent.

\begin{definition}[Radius of univalence]

For \cite[Sections~5 and~6]{YeChenRational2026}, in genus zero use the largest radius
$R(w)$ on which the positive time $h$ is defined, finite in the
chosen coordinate and univalent. We have $R(w)\le1+|w|$ by the
omitted pair. Work throughout in this same coordinate, including
at unbounded centres. In a positive-genus uniformising coordinate
use the largest centred disc on which the projection is injective
and the projected return is defined and univalent. In particular
$R(w)\le a(w)$. Both radius functions are 1-Lipschitz by inclusion
of discs.

\end{definition}
\subsection{Extension in the isolated case}\label{isolated}
\begin{lemma}[Isolated returns, following {\cite[Lemma~4.5]{YeChenRational2026}}]

Consider two successive limits with $h\to\infty$ at each fixed
outer map and with $\#S(f)$ bounded. The hypothesis is a univalent
chart $P$ on a fixed disc, $f^h P=P M$ with $M\to\mathrm{id}$
there, and a subdisc whose images through time $h-1$ are disjoint.
The conclusion is convergence to the identity on plane compacta
in centred charts in units of $|P'(0)|$. Here take any smooth
unit charts at the fixed outer surface, shrinking to infinitesimal
size in the inner limit.

\end{lemma}
Here the outer index allows the surface and the map to vary.
The inner limit is always taken at a fixed map. We first explain
the geometric construction, then prove the uniform Green function
estimate used in it.

\begin{itemize}
\item Fix the outer index for the simultaneous shrinkage of all
  prefix discs. A nonshrinking one has a nonconstant limit on a
  smaller disc, hence covers a fixed open set $O$ containing the
  centre and returned centre for all late inner indices. A return
  of this set at one such actual index contradicts disjointness at
  a later index with larger $h$. To check disjointness after a
  change of starting time, each time beyond $h$ crosses $h$ only
  once and uses the return close to identity on the original disc.
\item Use the smallest derivative as the new initial scale. The
  derivative ratios of all old prefixes at the mark and its return
  tend to one uniformly by distortion on the shrinking patches.
  In particular all new prefix discs contain balls with radius at
  least a fixed multiple of the new scale. Those meeting a fixed
  bounded region in these units, on an inner parameter disc, are
  bounded in number by packing and have bounded normalised
  derivative by disjointness from the starting point. Choose a
  small closed parameter disc avoiding the inverse images of a
  prescribed segment under this finite list of limiting maps.
  Both this disc and its image under the near identity avoid the
  segment under every strict prefix, with a uniform margin in
  normalised units. This gives the obstacles for the pull-backs
  of a thin analytic Jordan neighbourhood of the segment, even
  when one crosses time $h$. In the estimate below use the target charts through
  times $1,\ldots,h$, the last overlapping at most one of the
  original charts at each point.
\item Use fixed periodic cycles away from the inner limit of the
  mark for normality of the prefixes on the initial disc cover.
  Each prefix omits the corresponding obstacle close to its
  central value. Thus all shrink simultaneously by Hurwitz on
  compact subdiscs. The small loop argument of Section~\ref{levels} applies here with the final Jordan disc in place
  of a level. A lifted loop in one small image contracts once
  the chain of its small fillings ends in that Jordan disc.
  In particular the cover is injective on each compact subdisc
  eventually. The pull-backs have regular Green functions by
  the same argument at an arbitrary centre on a uniform small
  parameter disc for each fixed surface. At the last step the
  Jordan disc is simply connected and contained in a shrinking
  chart. No properness is used.
\item In the rescaled initial coordinate the cover has derivative
  bounded below at zero by the given local inverse and above by
  Schwarz applied to the normalised terminal disc map, using
  return derivative tending to one. The cover thus has a univalent
  limit. The return identity near the origin identifies this
  limit with the limiting disc map followed by the terminal
  Riemann map, first as germs, then on the whole disc. The estimate below makes
  the disc limit a rotation. Hence the limiting cover exhausts
  the chosen Jordan neighbourhood. Local inversion proves identity
  convergence around the segment. The complementary prefix to
  the old start, in the original and new units, is univalent
  on expanding discs and has a nondegenerate affine limit by
  distortion. Conjugation brings back the original start.
  Finally the change to the original affine or lifted units
  has an affine limit, as explained next.
\end{itemize}

This proof uses two successive limits only for the argument with
deformations. The distortion and packing constants after shrinkage
and the estimates below are uniform in the joint limit. The
existence of the small physical charts, uniform shrinkage, and
normality with fixed periodic cycles use the inner limit.

For affine charts on the sphere the extended centred charts on
arbitrarily large fixed discs omit the missing point as inputs.
The transition back to affine units tends to a rotation after
extraction, since the pole of this Möbius transition tends to
infinity in centred units. For a uniformising coordinate in positive
genus the corresponding transition is a lift and is univalent on
expanding discs. Its derivative normalisation and distortion give
the same conclusion. In both cases the affine convergence is on
plane compacta, as required in the moving graph argument.

\subsection{Removing poles on regular sheets}\label{pole}
Let $V_0$ be the terminal Jordan disc above and $V_i$ the successive
preimage components through the chosen orbit, numbered backwards.
Write $D_i=V_{i-1}$. The target charts are the forward images
of the original parametrisation at times $1,\ldots,h$, including
its composition with the return at the last time.

Write $P_i$ for the target charts
on a common parameter disc centred at the mark, with total multiplicity
at most two. Each lifts through the given input, and each has a
parameter disc of definite size missing all $D_j$. Retain a smaller
such obstacle. Work with the sum
\[
              \sum_{s\in D_i\cap S(f)}G_{D_i}(f(\cdot),s)
\]
on $V_i$. For any fixed $s$, charts not containing $s$ cost only
a bounded sum at the marks. Indeed take the Green function of the
union of the $D_i$ containing $s$ and exhaust that union smoothly.
Its pull-back to each of these charts, extended by zero, is subharmonic
and vanishes on the obstacle. Its Laplacian divided by $2\pi$ is the
pull-back of exit measure. Jensen's formula after moving the centre
to the obstacle gives a bound on a circle mean by a constant times
that mass, since there is no charge near the centre. The positive
subharmonic function at the mark is bounded by a fixed multiple of
the mean on a slightly larger circle. Sum by multiplicity and pass
to the exhaustion limit.

For the at most two charts per singular value containing it, the following
variant also works when the pole and chart edge nearly coincide.
Take a smaller working disc at the mark, still containing a closed
obstacle disc with margin, then a larger disc compactly contained
in the chart. Poles outside the larger disc satisfy the preceding
estimate on the working disc. Otherwise use a small circle about the
mark, missing the obstacle and separated in parameter by a fixed
distance from all singular values in the larger disc. There is such a radius
in a fixed interval since $\#S(f)$ is bounded. In that circle remove
the Green pole on the particular regular lift as follows,
for every singular value inside, using the component of its intersection
with $D_i$ containing the singular value. Subtract the Green function of that component on the specified inverse sheet and extend the subtraction by zero outside it. The original term minus the
subtracted term is nonnegative superharmonic with the pole replaced
by positive boundary charge. This follows also by applying the
charge formula locally on $V_i$.

Here is a direct uniform bound for the comparison on the circle.
On a parameter disc containing both the test circle and obstacle
with margin, the function $g=G_{D_i}(P_i(\cdot),s)$ extended by zero
has distributional Laplacian divided by $2\pi$ equal to a positive
measure of mass at most one minus at most one unit atom at the
parameter $\zeta_s$. Decompose
\[
                   g=B+G_{\rm disc}(\cdot,\zeta_s)-U,
\]
where $B$ is the nonnegative harmonic boundary extension, $U$ is
the disc Green potential of the positive measure, and the pole
term is zero if absent. This is the Green representation on a
slightly smaller disc with admissible boundary, or follows by
regular exhaustion. On a fixed small subdisc of the obstacle $B\le U$.
The integral of $U$ there is uniformly bounded by integration of
the disc logarithm against mass at most one. Harnack therefore
bounds $B$ on the test circle. The explicit pole term is bounded
there by separation. The same argument works on every surface,
as the entire estimate is in the parameter disc. After pole removal
the value at the mark is bounded by comparison on the patch
containing the mark. This includes the case that the pole lies in
a different component of the intersection.

The modified sum $B_i$ still dominates $H$ by (A1) and comparison
on the regular patches where $H$ is subharmonic. The subtracted
terms tend to zero at patch boundaries by Green regularity. In
particular no comparison across a critical point is involved.
The sum of $B_i$ at the marks is bounded independently of the
outer surface. For the terminal disc map $L$ on the cover of the
initial domain, $\log|L'|$ plus the contributions $B_i$ pulled
back to that disc is superharmonic. A critical point of degree $e$
costs $e-1$ while the potential has mass $e$, both multiplied by
the same intervening multiplicity. By telescoping the step losses,
the resulting function dominates
$\log((1-|L|^2)/(1-|z|^2))$. As $L(0)=0$ its circular means are
bounded above uniformly. This proves the precise estimate needed
for \cite[(4.4)]{YeChenRational2026}. A univalent limit then has boundary modulus one
almost everywhere by Fatou's lemma applied to these nonnegative
logarithms. With constant coefficient zero, its Hardy norm one
and area at most $\pi$ force all coefficients of order greater
than one to vanish. The limit is a rotation.

\subsection{The earlier return of least displacement}\label{nearest}

\begin{definition}[Earlier times]
For a return of length $h$ a \emph{proper time} is an integer
$a$ with $0<a<h$. We say that it \emph{joins} $u$ to $v$ when
$f^a(u)=v$. In a chart this equality concerns the projected
points. To compare displacements we must also choose lifts.
\end{definition}

In \cite[Section~5]{YeChenRational2026} the centre occurs in the identity case of
Proposition 8.2 at a fixed map. A return with derivative tending
to one on a fixed small disc in radius units precludes an attracting
cycle on that disc for $h\to\infty$. Use finiteness of the attracting
cycles from Section~\ref{cover}. The physical derivative
norm tends uniformly to one there. On the sphere this follows
from $R(w)\le1+|w|$, also for unbounded $w$. In positive genus
recentre the cover initially at the input and take the nearby lift
of the image. On a small fixed fraction of the radius this
is one bounded metric chart at the fixed map. The initial radii
in positive genus actually shrink at such long returns. Otherwise
a fixed neighbourhood meeting $J(f)$ would have all positive iterates
univalent, hence normal. The centres approach $J(f)$ because the
field limits have modulus one and the starting scales shrink.

Measure earlier displacements on the sphere in the fixed affine
coordinate and in positive genus in the centred uniformising
coordinate, minimising over the lifts of the image. In the disc
cover one can equivalently use hyperbolic displacement for this
initial minimum, as it is increasing in Euclidean displacement
from zero. The small-return comparisons in \cite[Lemma~5.1]{YeChenRational2026}, are
then in a single chart. More precisely, when a prefix takes a
point of $o(R)$ distance from the centre to another such point,
take its lift with this nearby output, and do the same for the
complementary prefix. The derivative product is that of the
return, since the compositions agree at the mark and then locally.

For a positive return $F=f^h$ let $R$ be its maximal radius of
univalence as defined above. Suppose $h\to\infty$ at a
fixed map, $F$ tends to the identity near zero in $R$ units,
and the displacement of the centre is negligible compared with the least
nonzero proper-time displacement, with no proper time fixing it.
In the applications the centres approach $J(f)$. The following
explains why \cite[Lemma~5.1]{YeChenRational2026}, still yields a translation and the
maximal radius cannot be an artificial restriction from a lift.

The return has physical derivative norm tending to one on a small
fixed disc in these units. Thus no closed subdisc is strictly
trapped by any power, by Section~\ref{cover} and the derivative on attracting
cycles for $h\to\infty$. If a proper time joins two points tending
to the origin in these units, its derivative and that of the
complementary time are bounded above and away from zero. Their
product tends to one, and either derivative tending to zero would
give trapping by distortion. The proper time then takes the origin
close to itself. A coincidence of two prefix images gives exactly
such a join after applying the complementary time of the earlier
prefix. Hence unless the least proper displacement is $o(R)$,
there is an isolated disc. The extension just proved contradicts
maximality of $R$, including the projection condition by Section~\ref{lifts}.

In units of the least displacement $d_0$, any prefix joining bounded
points has a limiting isometry. The two derivatives are controlled
as before, the limits are affine on the plane and inverse to one
another, and a contraction would trap a large fixed disc. If the
minimising time $k$ tends in these coordinates to a rotation
$z\mapsto1+\kappa z$, $\kappa\ne1$, all such isometries commute
with it. In particular all bounded images of zero have limiting
modulus at most $2/|1-\kappa|$. The set of times from zero to $h$
with image modulus below a fixed larger constant is closed under
positive differences eventually, by the preceding bounded-join
criterion. Its images before $h$ have mutual separation at least
$1-o(1)$ by minimality. The set is therefore the multiples of a
time $t$ through $h$ with $h/t$ bounded, and the limiting slopes
up to but excluding $h$ are distinct. A time before $t$ with
displacement $o(R)$ would commute with $f^k$ in radius units,
so its displacement $X$ in those units satisfies
$(\kappa-1+o(1))X=O(|d_0|/R)$, impossible. This gives a fixed
isolated disc through time $t-1$. For the finitely many multiples
of $t$ the limiting maps in $R$ units fix zero with distinct
derivatives. A smaller off-centre disc has disjoint images under
them inside that disc. All $h$ images are therefore disjoint by
univalence. Extension again contradicts maximality. This proves
the translation conclusion. Every comparison here takes place
in the one enlarged chart near the initial point as in Section~\ref{lifts}.

The comparison follows \cite[Lemma~5.1]{YeChenRational2026}. It requires the
same branches in the limits on the scales $d_0$ and $R$, including
the lift when the surface has positive genus. The deduction of
simultaneous comparisons on both scales is a dependency of the
argument.

\section{Following the earlier return}\label{flow}
There are now two time scales. One iterate is nearly a unit
translation and the longer one is nearly the identity. A curve
transverse to the short translation lets us compare their
displacements at many centres. After straightening the short
translation, a strip of width one becomes a cylinder. A finite
end of the cylinder will be cut along a horizontal circle,
called a cap. An infinite end requires a separate extension
argument.

Suppose the two times $0<k<h$ act as $G=f^k\to z+1$ and
$F=f^h\to z$ in affine or lifted units $d_0=G(p)-p$, on all
fixed discs. Suppose every proper time moves $p$ at least
$|d_0|/2$. These conditions also make sense in two successive
limits with $h\to\infty$ at each fixed deformation. We use the
geometric hypotheses of \cite[Section~7]{YeChenRational2026}.

\begin{definition}[Moving units and the three stopping rules]
Write $\pi$ for the covering projection, or the identity in the
affine case. In a lift we use $G,F$ also for the branches of the
two iterates continued from the initial values. Starting at
$w(0)=p$, solve in both directions of real time $t$
\[
        \frac{dw}{dt}=i d(w),\qquad d(w)=G(w)-w.
\]
The point on the surface is $\pi(w)$. The nonzero complex number
$d=d(w)$ specifies both a length and a direction. A point with
moving coordinate $u$ projects to $\pi(w+du)$, so $G$ sends
the centre to the point with coordinate one.
Fix $\alpha>0$ small and $0<\tau\ll\alpha$. Continue as long as
\[
 \frac{|d|}{R(w)}<\alpha,\qquad |G'(w)-1|<\alpha,\qquad
 \max_{|u|\le 100}\left|\frac{F(w+du)-(w+du)}{d}\right|<\tau.
\]
These are the three tests of \cite[(6.9)]{YeChenRational2026}.
\end{definition}

The first leaves room for univalent charts on the scales we shall
use. The second controls the variation of the unit and the third
makes the longer return small throughout the chart. All hold
initially for late indices at fixed $\tau$. On a bounded time
interval $|\dot d|\le\alpha|d|$, so $|d|$ stays bounded above and
away from zero. At a finite stop $w$ has a limit and $R(w)$ stays
positive. In a disc cover $R(w)\le 1-|w|$ prevents escape through
the boundary. The lifts thus continue across the stop. Every
fixed bounded time interval becomes available in the limit, by
the initial convergence to translations.

\subsection{A holomorphic coordinate for the short translation}

The analytic construction in \cite[(6.10)--(6.12)]{YeChenRational2026} only uses the local
lifts and the secant observation in Section~\ref{lifts}. Pass now
to a complex time $z$ with $\Psi(it)=w(t)$ and
$\Psi'=G(\Psi)-\Psi$. Near $it$ this is the inverse of the
primitive
\[
       v\longmapsto it+\int_{w(t)}^v\frac{d\zeta}{G(\zeta)-\zeta}
\]
on the $100$-disc in moving units. Indeed the denominator divided
by $d$ is uniformly $1+O(\alpha)$ there by distortion and the
first two tests. In centred coordinates the inverse is $C^1$ close to
the identity on the $60$-disc, with error $O(\alpha)$ in those
units. Uniqueness glues the discs. Interpolate smoothly in a strip
of width one between $\Psi(z)$ and $G\Psi(z-1)$, using the first
near the left edge and second near the right. Extend by $G$ in
the real direction by a fixed number of steps, using the local
near-translation inverses for negative steps. The extension is
locally a diffeomorphism in the lift. Its Beltrami coefficient is
periodic wherever compared and has norm $O(\alpha)$. Extend it
periodically and use zero beyond the extended height interval.
The normalised integrating map $H$ commutes with unit translation.
Its increments at \emph{every} centre differ from those of the identity
by $o_\alpha(1)$ on bounded discs, since subtracting its value at
the centre gives the same three-point normalisation after translating
the input. The derivative near the original imaginary axis satisfies
the same estimate by conformality there. In the new parameter let
$Y$ denote the holomorphic graph chart, and $\xi(y)$ the image
of that axis parametrised by height. Thus $\xi(y)=x_0(y)+iy$ with
$|x_0'|=o_\alpha(1)$. We have in a disc of radius four at the graph
\[
 GY(z)=Y(z+1),\qquad FY(z)=Y(z+\Delta(z)),\qquad
 f^{h-k}Y(z)=Y(z+\Delta(z)-1).                                \tag{B1}\label{eq:B1}
\]
For the middle equation invert on a larger disc using
$|\Delta|\le2\tau$. Commutation yields period one for $\Delta$
by local injectivity, hence its holomorphic extension to the
horizontal strip with a four-unit margin. The last equation follows
by starting one step back. These are exact identities on the
surface. The larger discs are also univalent in projection by
$|d|<\alpha R$.

If $P=f^a$, $0<a<h$, joins two points of a small disc in moving
units, apply the secant identity
\[
              (P(Gv)-P(v))/(Gv-v)=d(Pv)/d(v)
\]
near the centre, where $d(v)=G(v)-v$. Section~\ref{lifts} above justifies this
identity in the lift. Its right side is $1+O(\alpha)$ by distortion.
Consequently $P$ has derivative $1+O(\alpha)$ on the fixed discs
in these units. A join between two points within $\delta$ of
the centre therefore moves the centre by at most $3\delta$.

Consider the maximal interval of heights about this join on which
the same branch moves the centre by less than $1/10$ in moving
units. Write $P Y(z)=Y(z+U(z))$ near the graph, using the nearby
inverse. The lift is unique there. Commutation gives
$U(z+1)=U(z)$ where both sides are defined. Hence
\[
 I(y)=\int_{\xi(y)}^{\xi(y)+1}U(z)\,dz,\qquad
 I'(y)=\xi'(y)\big(U(\xi(y)+1)-U(\xi(y))\big)=0.
\]
The derivative estimate for $P$ and the approximation of the
normalised $Y$ by the identity show that throughout the segment
$U$ differs by $o_\alpha(1)$ from the displacement of the centre
in moving units. The latter is therefore bounded on the interval
by $3\delta+o_\alpha(1)$, less than $1/20$ for suitable fixed
$\delta,\alpha$. Thus the interval cannot end by reaching $1/10$.
The lifts and inverses continue with room to spare, so the
interval reaches height zero. This violates the lower bound at
$p$. It follows that no proper
time joins any two points in a disc of some absolute radius
$\delta$ in moving units. Hence the $h$ prefix images of a
smaller disc are disjoint by applying the complementary time to
a coincidence.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.89,>=stealth]
\fill[sea!8] (0,0)--(0,3.6)--(2.4,3.6)--(2.4,0)--cycle;
\foreach \x in {0,2.4} {
\draw[sea,thick] (\x,0) .. controls +(.55,1.3) and +(-.48,-1.2) .. (\x,3.6);}
\draw[->,ink] (.1,1.3)--(2.48,1.3) node[midway,below] {$+1$};
\node[ink,left] at (0,2.2) {$\xi(y)$};
\draw[->,ink] (3.15,1.8)--(5,1.8) node[midway,above] {$Y$};
\draw[sea,thick] (5.85,.15) .. controls (7,1.3) and (5.5,2.1) .. (6.7,3.5);
\fill[sea] (6.27,1.52) circle(1.6pt) node[left] {$w$};
\draw[->,ink,thick] (6.27,1.52)--(8.15,1.86) node[right] {$G(w)$};
\draw[->,rust,thick] (6.27,1.52)--(6.75,1.24) node[right] {$F(w)$};
\node[ink] at (1.2,-.4) {parameter};
\node[ink] at (7,-.4) {moving chart};
\end{tikzpicture}
\caption{A short return $G$ across the strip and the smaller
displacement of $F$. In the straightened parameter, integration
over one horizontal period makes a test for a still earlier
return independent of height.}
\end{figure}

Section~\ref{iso} now gives $|d|/R=o(1)$ uniformly along the path. The limit of
$G$ in arbitrary such units is affine with constant term one.
If its slope differs from one, its simple fixed point persists
and is fixed also by $F$, by commutation and local uniqueness.
Writing $q=h/\gcd(h,k)$ and $m=k/\gcd(h,k)$, $G^q=F^m$ on
the orbit implies that the limiting slope has modulus one.
Here $q\to\infty$ since bounded $q$ would contradict the two
initial translations. A fixed positive power $j$ of the
nontrivial rotation takes zero within $\delta/2$ of zero.
For the Euclidean division $jk=e_jh+a_j$ we have $0<a_j<h$
eventually. The points $F^{e_j}(w)$ and $G^j(w)$ violate the
exclusion just proved. Thus the limits are translations, and the
errors $O(\alpha)$ in the construction can now be taken to tend
to zero uniformly. The construction uses the same local branches
under this improvement.

\subsection{Cutting the cylinder at a finite stop}
The first two tests are consequently strict at a finite stop
for sufficiently small $\tau$ and sufficiently late indices.
Otherwise one could choose $\tau\to0$ and successively late
indices contradicting the uniform improvements just proved.
At a finite stop the third test must therefore be an equality.

Keep such a $\tau$ \emph{fixed}. In moving units set
$\widehat F(u)=(F(w+du)-w)/d$. Recentre the straightened
parameter at the stopping height on the graph, and use the same
moving units for the image of $Y$, writing $\widehat Y$ for the
result. We have
\[
 \max_{|u|\le100}|\widehat F(u)-u|=\tau,\qquad
 \widehat F(\widehat Y(z))=\widehat Y(z+\Delta(z)).
\]
These data belong to the bounded family in \cite[(6.7)]{YeChenRational2026}. Indeed
$\widehat F$ is univalent on the $200$-disc with value and
derivative at zero bounded by the test and Cauchy's estimate.
On smaller discs we have compactness by distortion. The local
$\widehat Y$ are close to the identity and $|\Delta|\le2\tau$
on a fixed neighbourhood of the required segments. In a
subsequential limit $\widehat Y$ is still nonconstant. If the
limiting $\Delta$ vanished identically, the limiting $\widehat F$
would fix an open set by the second equality, hence the whole
$200$-disc by the identity theorem. Uniform convergence on the
closed $100$-disc contradicts the first equality.

Some horizontal circle between one and two units inside the stop
therefore avoids the zeros of the limiting displacement. Indeed
only finitely many zeros meet the compact band of representatives.
On this circle the minimum modulus is positive and remains
bounded below along the subsequence. If no common $m_*(\tau)>0$
worked for the family, one could choose a sequence for which the
best such minimum tended to zero and obtain precisely this
contradiction. The circle may depend on the member of the family.

Only now choose a sequence of tolerances tending to zero. For each
successive $\tau$ wait until the initial tests hold, the finite
stops have the stated equality and the prescribed small quantity
$\eta>0$ satisfies $\eta\le\tau m_*(\tau)$. This gives
$\eta/m_*(\tau)\to0$ without needing a bound uniform in $\tau$.
Use the selected circles as caps.

Every zero on the remaining
cylinder corresponds to exact period $h$. Otherwise a proper time
fixing a representative within one unit of the graph would have
derivative tending to one by the secant comparison and force an
excluded small displacement at the graph. The multipliers at the
zeros are therefore nonattracting and different from one by Section~\ref{cover}
and inner divergence of $h$.

\subsection{Gluing the strips at an infinite end}

For an infinite end use $q$ strips, with $a_j$ as above and
$b_j=e_{j+1}-e_j\in\{0,1\}$. Identify the right edge of strip $j$
with the next left edge by $z\mapsto L^{b_j}(z)-1$, $L=z+\Delta$.
The left edge is $\xi(y)$ and the right edge is the inverse image
of this curve under the stated map. The maps $T_j=f^{a_j}Y$
agree by (B1), since $a_j+k=a_{j+1}+b_jh$. Their union $T$ takes
values in $\operatorname{dom} F$, with $FT_j(z)=T_j(Lz)$.
The strips with these identifications have an end conformally a
punctured disc. Linear interpolation in each tile between the two
edges at the corresponding height has bounded quasiconformal
distortion by the small slopes and derivatives of the displacement.
This identifies the end with a half-cylinder up to bounded
distortion, proving infinite modulus. With two infinite ends use
the whole cylinder.

In positive genus omission of $X\setminus W$ suffices for extension. On the sphere each strip chart omits
the normalised infinity and one of zero and one, giving uniformly
bounded spherical derivative in the part used. Thus
$d(F T,T)\le C\|\Delta\|_\infty$. If $\operatorname{dom} F$ is
dense, use two points near zero and one with the same first
image and defined $h$-step orbits. At one of them the spherical
displacement of $F$ is bounded below absolutely. Hence $T$ misses
a disc at the actual index. If the domain is not dense a disc is
already omitted. Picard gives extension at the puncture. Two
infinite ends would give a nonconstant map of a compact surface
missing an open disc or a point of the target, impossible.

The limit $p_*$ of the extended map is a common fixed point.
Indeed on bounded graph discs along the tail, $T_j$ converges
to $p_*$ on the tile interiors, hence on the enlarged discs by
normality at this actual index. Thus $FT$ has the same limit.
The extended $T$ covers a punctured neighbourhood there and
forces extension of $F$, so Section~\ref{cover} applies. The first relation in
(B1) gives the assertion for $G$. In a uniformising coordinate
the continuous lifted tail stays in one evenly covered
neighbourhood and tends to a single lift. Both chosen lifts fix
that point by the small displacement relative to the projection
radius.

Write $\epsilon=1$ for an upper end and $-1$ for a lower end.
At one such actual end let $A_*=\lim\Delta$ by periodic
removability, $\gamma=G'(p_*)-1$, $\lambda=F'(p_*)$. We have
$|\lambda-1|\le\tau|\gamma|$ by the stopping rule. If $\gamma=0$
both returns are tangent, so their leading displacement ratio is
$h/k>1$ by taking powers of the least tangent return, impossible.
Linearising the vector field $i(G-\mathrm{id})$ at its simple
zero gives $\epsilon\Im\gamma>0$ since the graph tends to the
zero along that end. We have $|\lambda|\ge1$ by Section~\ref{cover} since
$\lambda$ is close to one. Equality $\lambda=1$ would make the
least tangent return a proper time at large inner indices and its
displacement along the end $o(|d|)$, impossible. Put
$c=\log(1+\gamma)$, $b=\log\lambda$ using the small logarithms.
The functions
\[
      \log\frac{Y(\xi(y)+u)-p_*}{w_y-p_*}
\]
in the lift on a disc of radius four have bounded derivatives at
the end, since $|d_y|/|w_y-p_*|\to|\gamma|$ is small. Their
differences with increments $1,A_*$ tend to $c,b$ by (B1).
Integrating the second difference from $0$ to $1$ and the first
from $0$ to $A_*$ gives $b=A_*c$. Hence
\[
 A_*\ne0,\qquad (q-m A_*)c=2\pi i n,\qquad \epsilon n>0.
\]
From $q/A_*=m+2\pi i n/b$ and $\Re b\ge0$ we get
$\epsilon\Im A_*\le0$. This proves the end sign without a bound
on the degrees of $f$.

\section{Translations in either direction}\label{timeform}
In this section we use a differential whose integral measures
time. The poles occur at fixed points or at the ends just filled
in. Their residues control the vertical drift. This is why the
multiplier calculation at an end was needed.
\subsection{The period bound}

In the cylinder of Section~\ref{flow}, or a unit disc with a collar and a
holomorphic step $L=z+\Delta$ tending uniformly to the identity,
assume the cap estimates, multipliers and any end sign just proved.
The disc has its unit circle as cap. Use $\tau$ as a bound up to
an absolute factor on $\Delta$ in the collar as well. Write
$D=(1+\operatorname{dist}(\cdot,\text{caps}))^{-2}$ on the
cylinder, $D=1$ on the disc. Its integral is bounded independently
of the length. Cauchy estimates give
$|\Delta''|+|\Delta'''|\le C\tau D$.
Let $\eta>0$ tend to zero with $\eta/\min_{\rm caps}|\Delta|\to0$,
as arranged above in the cylinder case. The time differential of
\cite[(7.8)--(7.9)]{YeChenRational2026} is
\[
 \begin{aligned}
 \omega&=\eta\left(\frac{\phi(\Delta')}{\Delta}
                   +\psi(\Delta')\Delta''\right)dz,\qquad
 \phi(u)=\frac{u}{\log(1+u)},\\
 \psi(u)&=-\int_0^1\left(\frac{t\phi'(u)}{1+tu}
                    -\frac{t^2\phi(u)}{2(1+tu)^2}\right)dt.
 \end{aligned}
\]
It is nonvanishing, and its simple poles have residues
$\eta/\log\lambda$ or $\eta/(\epsilon 2\pi i A_*)$. All have
nonnegative real parts, since $\Re\log\lambda=\log|\lambda|\ge0$
and $\Re(\epsilon i A_*)=-\epsilon\Im A_*\ge0$.
Thus the imaginary period on every simple
closed curve has modulus bounded by the boundary integral
$E=\int_{\rm caps}|\omega|=o(1)$ by the residue theorem. In an
annulus take the subannulus between the curve and one boundary
component, using nonnegativity also on the complementary side.
In particular if $\Delta/\eta\to v\ne0$ at bounded heights on
the cylinder, the period of a horizontal circle gives
$\Im(1/v)=0$. This is the obstruction used in Section~\ref{indep}.

\subsection{A first return for the continuous flow}

Now let $B$ denote the input affine chart and suppose for
$\sigma\to0$, $|v|=1$,
\[
 B^{-1}Y(\sigma u)\to u,\qquad
            \Delta(\sigma u)/(\sigma\eta)\to v
\]
on plane compacta. These are also meaningful for the lifted
charts. A primitive of $\omega$ on this scale tends after centring
to $u/v$, so its inverse is available on an arbitrarily large
fixed square in time. Flow by real time for the holomorphic
vector field dual to $\omega$. A vertical segment in the middle
of the initial square is a transversal. Before first return, all
heights reaching any one cap have diameter at most $2E$.
Indeed join two first contacts by a simple cap arc and close along
the transversal. The trajectories are simple and disjoint by
uniqueness and the absence of intervening returns. Their time
integrals are real. The same period bound shows that at a first
return the height shift has size at most $E$.

Choose one of three disjoint long closed subintervals in the
middle of the transversal avoiding all direct cap contacts, passing
to a fixed choice in the limit. The first return from this interval
exists at finite time $T$ at each index. In a coordinate near a
pole with residue $r$, the form is $r\,d\zeta/\zeta$ by absorbing
its holomorphic part. Since $\Re(1/r)\ge0$, the trajectories cannot
enter a sufficiently small disc there. Up to first contact the
swept rectangle is embedded by uniqueness and has area in
$|\omega|^2$ equal to elapsed time times interval length. Available
area outside those discs is finite. Compactness and transversality
give the first return, with the initial square providing a lower
bound on $T$. At this same time all heights return with the same
shift $\delta$ by uniqueness for the differential equation in
the height variable. One can first extend the vector field smoothly
outside the caps so the contact argument uses a complete real flow.

After trimming the height interval, the holomorphic flow chart
$\Phi$ extends by fixed widths past both ends of $[0,T]$ using
the initial square and the shift. The original rectangle is
injective up to the first return. The two added parts have disjoint
images in the initial square. Multiplicity in the disc or cylinder
is at most two. In a plane lift the two descriptions of the
return differ by a fixed integer $J$ of modulus at most one, the
winding of the simple return curve. In the disc $J=0$.

\subsection{Comparing discrete and continuous time}

For a discrete step set $\Lambda(z)=\int_z^{z+\Delta(z)}\omega-\eta$.
In this integral Taylor expand along the segment. With
$d=\Delta(z)$, $u=\Delta'(z)$, one has
$\Delta(z+td)/d=1+tu+t^2d\Delta''(z)/2+O(\tau D|d|^2)$ and
$\Delta'(z+td)=u+td\Delta''(z)+O(\tau D|d|^2)$.
The affine contribution integrates to one after dividing by $\eta$,
and the coefficient of $d\Delta''$ cancels by the formula for
$\psi$. Hence $|\Lambda|\le C\eta\tau D|\Delta|^2$.
Since $|\Delta\circ\Phi|\le C\eta|\Phi'|$, the multiplicity bound
gives
\[
             \int|\Lambda\circ\Phi|\,dA=O(\eta^3\tau).
\]
The identities of the time chart yield
$L\Phi(w)=\Phi(w+\eta+\Lambda(\Phi(w)))$ away from the edge,
by continuing along the step segment. For
$n=\lfloor(T+s)/\eta\rfloor$, $|s|<2$, start inside a fixed
smaller square with ample margins. At each step the horizontal
increment is at least $\eta/2$. Thus fixed small discs about the
successive times have multiplicity $O(1/\eta)$. Submean and the
integral bound give total error $O(\eta^2\tau)$ through any initial
part staying within half the margins. Induction gives the stated
bound all the way to $n$, with constants independent of $T$.
This is the essential long-time estimate of \cite[(7.19)]{YeChenRational2026}.

In the cylinder, choose at each step the integer translate of the
parameter nearest the horizontal position of the graph at that
height. The integer removed changes by at most one. Use (B1)
for times $h-k,h,h+k$ respectively for changes $1,0,-1$.
All arguments lie within its indicated windows. The first integer
is zero and the last is $J$ on the fixed starting square, so the
total time $nh-Jk$ is positive and common to the square. In the
disc the time is $nh$. Returning to the $B$ units, the initial
chart tends to multiplication by $v$ in time coordinates,
and $\delta=o(1)$. Thus on a fixed disc of any prescribed radius,
possibly off centre, positive powers realise translations by $sv$
with uniform $o(1)$ error for $|s|<2$. This uses no global
coordinate for any intermediate point of the orbit.

\subsection{Applying the construction at a given scale}
We spell out the use of \cite[Proposition~8.2]{YeChenRational2026}. The observation
coordinate is $B(u)=x+\ell u$ in the affine plane or the local
lift. The small return in these units has displacement
$\eta(v+o(1))$ on fixed discs, with $\eta\to0^+$ and $|v|=1$.
Its earlier iterates must satisfy the separation tests of
\cite[(8.2)--(8.3)]{YeChenRational2026}. The observation centre is chosen so that the
mean absolute error from a unit constant tends to zero on all
smaller discs, as explained in Section~\ref{indep}.

In \cite[Proposition~8.2]{YeChenRational2026}, the centres are bounded and $E\to0$.
For the affine argument here we need the weaker condition
\[
                 E/(1+|x|)\to0,\qquad E=|\ell|>0.
\]
All the charts from \cite[Sections~9 and~12]{YeChenRational2026}, have this property by
the omitted pair and Koebe. Take the affine infinity at the same
missing point throughout. In positive genus use the centred lifts
as above and $E\to0$ on the fixed surface.

If $h$ remains fixed and the centre tends to a boundary point
of $\operatorname{dom} f^h$, \cite[(8.2)]{YeChenRational2026} is impossible. In a coordinate
centred at that point $y$, the input discs avoid $y$ and exhaust
the plane in the marked units. Thus the displacement is
$o(|x-y|)$ and the derivative tends to one in that coordinate.
At infinity this follows directly by inversion of the affine
coordinate. The inverse
of $F=f^h$ at $Fx$ over a fixed small target disc has derivative
tending to zero. Indeed the inverse on a power sheet has bound
\[
        C\frac{|x-y|}{|Fx-y|}\frac{1}{d(e^{t/d}-1)}
        \le C\frac{|x-y|}{t|Fx-y|},\qquad
                   t=-\log(|Fx-y|/r),
\]
with target disc radius $r$, by Koebe and omission of $y$.
The logarithmic sheet gives the last bound directly. A regular
target uses an ordinary inverse disc. In applying Koebe on the
sphere the component omits another fixed point different from
$y$ by choosing its image outside the disc. In positive genus
use the nearby lift of $y$. This argument applies to the iterate
by its covering property off a finite list and the puncture
argument above.

To obtain this conclusion for the data of \cite[(8.2)--(8.3)]{YeChenRational2026}, normalise
at the largest radius $R$ as in Section~\ref{iso}. Its ratio to the observation
scale $E_0=|\ell|$ tends to infinity. If the limit is the identity,
a bounded time is excluded by the calculation above.
At a boundary of a fixed iterate the inverse over the punctured
target would have derivative tending to zero when the return
displacement is negligible compared with the distance to that boundary point.
This follows on a power sheet of degree $d$ from
$1/(d(e^{t/d}-1))\le1/t$ at logarithmic depth $t\to\infty$,
and on the logarithmic sheet directly from Koebe. The needed
omission of that boundary point holds on the entire sheet.
At an interior limit the univalence radius is bounded below and
an identity germ would result. Thus Section~\ref{iso} and Section~\ref{flow} apply. Use
$\sigma=\ell/d_0$ and integrate the derivative of the normalised
$Y$ along the displacement to obtain the relative estimate in
the second hypothesis of Section~\ref{timeform}, as in \cite[(8.5)]{YeChenRational2026}.

If the limit is $z+cz^m+\cdots$, $c\ne0$, $m\ge2$, choose
$\alpha\to0$ slowly so the error on the half disc is $o(\alpha^m)$,
$E_0/R=o(\alpha)$ and $\eta=o(\alpha^{m-1})$. In $\alpha R$
units the displacement divided by $\alpha^{m-1}$ tends to $cz^m$
on the disc of radius two. This gives the cap estimate with
$\sigma=\ell/(\alpha R)$. Section~\ref{cover} excludes attracting zeros as their
multipliers would stay away from one. A tangent zero would be at
a fixed parabolic point $a$ after selection, with $F$ the $b$-th
power of its least tangent return of order $e+1$. This cannot
occur at unbounded affine centres by $R\le 1+|x|$ on the sphere.
In a bounded chart its coefficient in radius units has modulus
comparable to $bR^e$, bounded by Cauchy. Thus $b|x-a|^e=o(1)$.
Summing the $b$ steps in the fixed germ gives
$|F(x)-x|\asymp b|x-a|^{e+1}=o(E_0)$.
This violates \cite[Lemma~8.1]{YeChenRational2026}. Its proof uses only this germ and
the density of the Fatou set from Section~\ref{cover}. In the coordinate
$-1/(ec_1(z-a)^e)$ the step is $1+O(|w|^{-1/e})$ with summable
derivative errors up to first exit from $|w|>M$. A Julia point
where the field has small mean error at every smaller scale must exit, since otherwise
it enters the attracting petal. A fixed disc at exit contains
a Fatou subdisc of uniformly positive size by compactness and
density. Pulling back by the bounded-distortion chain gives a
Fatou area fraction bounded below on a disc of radius
$O(|z-a|^{e+1})=o(E_0)$ at that point, a contradiction.
This completes the reduction to the disc or cylinder case.

The application of \cite[Proposition~8.2]{YeChenRational2026}, uses both the
restriction on earlier returns and the normalisations in
\cite[(8.2)--(8.5)]{YeChenRational2026}. Both the independent-direction argument below
and the last use in Section~\ref{finishR} require these tests
on the discs where the actual iterates are defined.

\section{Excluding independent translations}\label{indep}
Independence here means linear independence over $\mathbb R$.
If two limiting translations were independent, they would
generate a lattice. The first step makes the two translations
exact, so that even displacements much smaller than the initial
error can be compared.

Suppose two actual positive powers in the same univalent charts
on expanding discs tend to translations by independent vectors,
and the field tends to a nonzero constant. Apply the purely local
straightening of \cite[Lemma~9.2]{YeChenRational2026}. For a fixed large disc the finite
words in these steps and their local inverses commute on a slightly
larger disc as required, by actual forward iteration and local
uniqueness. Averaging these words minus their ideal displacements
with a smooth compactly supported partition as in \cite[(9.3)]{YeChenRational2026} gives
a smooth change tending to identity in $C^1$. Reindexing gives
the two exact periods. The inverse coefficient is periodic with
small norm. Integrating its periodic extension makes the change
holomorphic and the new steps exact translations $A,B$ with
independent limits. This step only concerns the parameter plane.

In the original disc of radius $R\to\infty$ record all translation
identities $(j,w)$ of length at most $\sqrt R$, and their negatives.
Section~\ref{cover} extends each identity to the intersection of the two argument
discs. Thus one can add pairs whenever the sum vector is still
short, including differences by factoring the shorter forward
time. A zero time or vector requires both zero. There are finitely
many pairs at each index. Otherwise all powers are univalent on
the central half disc and normal by the prefix bounds, whereas
that disc meets the Julia set by field convergence. The shortest
vector $b$ and the shortest independent vector $c$ can be oriented
to have positive times $h,t$. Put $\delta=|b|$, $D=|c|$. Subtracting
a nearest multiple gives $|\det(b,c)|\ge\sqrt3\,\delta D/2$.
Every bounded recorded vector is an integral combination with
the same combination of times. Subtract multiples of $c$ and $b$
successively, reducing the transverse component and then the
parallel component to half their respective units. The remainder
has length less than $D$ and if parallel to $b$ has length less
than $\delta$. All intermediate vectors stay bounded.

A coincidence at bounded parameters by any time strictly between
zero and $h$ is recorded too. Compare the translated initial chart
with its image by the prefix at the coincidence, centred at the
common value. Both are univalent on expanding discs. In a common
lift the transition from the one of smaller derivative to the
other exists on expanding discs by Koebe and remains bounded on
fixed discs. It commutes with the two exact steps, since the
prefix and the two powers commute. Subtract the identity and
descend to the compact torus of these two periods. The difference
is constant and zero at the coincidence. Thus the relation is a
translation as claimed, in either ordering of the derivatives.

Use units $D$ in this parameter, centring at a good point if
$D\to0$, so the field still has a constant limit. A good point
means a point where averages of the absolute field error on
all smaller discs tend uniformly to zero. Existence on a fixed
interior patch follows from the weak maximal inequality applied
to the error extended by zero. When the lengths are comparable
one can exchange pairs so $h>t$. If $\lfloor t/h\rfloor\delta/D$
is unbounded, pass to divergence. Then $\delta=o(D)$ and no
proper time before $h$ can give a bounded coincidence in these
units. Indeed the coefficient of $c$ is bounded and nonzero,
and the required coefficient of $b$ would be too large. In the
corresponding physical affine or lifted coordinates, Section~\ref{timeform} applies
with $\eta=\delta/D$, $v=\lim b/\delta$. The transition to these
coordinates is asymptotic to the identity with derivatives, so
the relative displacement estimate follows by integration.
By Section~\ref{timeform} a positive power tends to translation by $-v$ on a fixed
disc of radius 20. Commuting with $b/D,c/D$ there forces it to be
an exact translation, again by compactness of the period torus,
even if one side tends to zero. Its transverse coefficient is an
integer tending to zero, and its coefficient of $b$ is negative.
This contradicts positivity of its time.

\subsection{Changing the complex structure in one direction}

In the other case subtract $\lfloor t/h\rfloor$ copies of the first
pair from the second, retaining $c$ for the new vector and writing
$k$ for its time. We have $0<k<h$, $|c|\asymp D$, and $h\to\infty$
because otherwise the bounded combination $kb-hc$ has time zero.
Normalise the field limit to one. With $B_*=\lim b/\delta$ and
$C_*=\lim c/D$, if $\delta=o(D)$ use the similarity $L(z)=z/C_*$.
Otherwise choose the real-linear maps
$L_l(B_*)=\pm i/l$, $L_l(C_*)=1$, choosing positive orientation.
For each fixed $l$ integrate $t_l\mu$ on $X$ by changing the
complex structure, with $t_l=(L_l)_{\bar z}/(L_l)_z$.
Invariance gives a holomorphic conjugate with the same finite
covering data. Essential boundary behaviour is preserved, since
a continuous limit at an isolated boundary point gives removability.
The Julia and Fatou sets are carried to those of the conjugate
by equicontinuity. Fix the normalisation of Section~\ref{lifts} on the
sphere. In the parameter plane integrate the pulled back coefficient,
extended by zero off the growing disc, fixing zero and infinity
and taking $C_*$ to one. This converges to $L_l$ with its inverse
on compacta by the normalised Beltrami theorem at fixed $l$.
The remaining chart into the new surface is univalent holomorphic.
Its transition to its affine derivative coordinate tends to the
identity with derivatives on plane compacta. Thus the total
transition $S$ and its inverse tend to $L_l,L_l^{-1}$.

For comparable lengths the first displacement in this chart is
$\eta(\pm i+o(1))$ with $\eta=\delta/(lD)$ in successive limits.
The absolute approximation error on each required compact set is
$o(1/l)$ in the inner limit since $l$ is fixed. For disparate
lengths use the holomorphic transition and the integrated derivative
with $\eta=\delta/D$. In both cases the first direction has nonzero
imaginary part and the second step tends to one. A closest proper
return has bounded coordinate by the second step. At fixed $l$
its original parameter is bounded, so it is recorded with vector
$ab+mc$, time $ah+mk$ strictly between $0,h$. This implies
$m\ne0$ and $|a|\le|m|$. The new length is at least
\[
       |m|\big(|L_l(c/D)|-|L_l(b/D)|\big)-o_l(1),
\]
where the error means convergence to zero at fixed $l$, evaluated
once at the full argument. This is at least $1-o(1)$ jointly.
Use the actual second displacement as the unit. The hypotheses
of Section~\ref{flow} hold with the first displacement of size $\eta$, and
(B1) gives $\Delta/\eta\to v$ on bounded graph discs by integration
of the derivative. The horizontal period test in Section~\ref{timeform} contradicts
$\Im v\ne0$. This proves the assertion of \cite[Proposition~9.1]{YeChenRational2026},
for the maps here.

The straightening uses \cite[Lemma~9.2]{YeChenRational2026}, for the actual
local words and inverse words. The passage to the limit at fixed
$l$ must retain all the estimates for the closest proper time
before $l$ tends to infinity. The argument would not justify a
single estimate uniform over all conformal structures.

\section{Opposite translations and the return theorem}\label{opposite}
We now consider two iterates which, in one coordinate with constant
limiting field, are small translations in opposite directions up
to errors negligible compared with their lengths. The idea of
\cite[Sections~10--11]{YeChenRational2026}, is to choose a shortest step under fixed
margin and error requirements, then construct a shorter one by
cancellation. The errors must be controlled even when the two
lengths nearly cancel.
\subsection{Compactness of small displacements}

We check the remaining hypotheses of \cite[Proposition~11.1]{YeChenRational2026}.
First we need compactness of normalised infinitesimal displacements.
For $M$ a time $p$ tending to the identity in expanding charts,
suppose no earlier time joins pairs in a compact set with distance
tending to zero. If $(M-\mathrm{id})/\theta$ is bounded on a disc
but unbounded on another compact set, take the weighted maximum
of $|g|=|M-\mathrm{id}|$ multiplied by $\exp(-1/(R-|z|))$ on
a disc containing both tests. The normalised functions tend to
zero on its interior by normality and the identity theorem.
Maximisers $z_n$ approach the edge. With $\rho=R-|z_n|$,
$c=\rho^2 z_n/|z_n|$, the quotients $g(z_n+cu)/g(z_n)$ are
bounded on compacta by $\exp(\Re u+o(1))$ and equal one at zero.
Their limit is $\exp u$. Differentiation and $M'\to1$ show
$\epsilon=|g(z_n)/c|\to0$. This gives an exponential step
$u\mapsto u+\epsilon v\exp u+o(\epsilon)$, $|v|=1$, with no
proper-time joins on any fixed bounded set. The argument passes
between the original charts and affine charts by the secant
comparison, so one may make this last rescaling in affine units.

For each $a=i((2j+1)\pi-\arg v)$ the disc $D(a,1/10)$ must meet
the physical list $f^t(S(f))$, $0\le t<p\lfloor2/\epsilon\rfloor$,
expressed in these units. Otherwise successive inverse germs
$K_l$ of $M^l$ extend there by Section~\ref{cover}. Form the next germ by
precomposing with the near-identity inverse at $a$. Koebe on the
disc gives
\[
 |K_{l+1}'(a)|\le (1+C\epsilon)|K_l'(a)|,\qquad
 |K_{l+1}(a)-K_l(a)|\le C\epsilon|K_l'(a)|.
\]
The chosen lifts agree at the indicated germs. Thus the backward
orbit through $\lfloor1/\epsilon\rfloor$ remains bounded. Summing
the step in $e^{-u}$ gives at its end $-v+\lfloor1/\epsilon\rfloor
\epsilon v+o(1)\to0$, impossible. Any one singular orbit can
visit only a bounded number of these discs. After a visit the
next $\lfloor c_0/\epsilon\rfloor$ multiples of $p$ stay in the
concentric unit disc for an absolute small $c_0$. A visit to
another disc in that interval would have a nonzero remainder on
division of the time difference by $p$, producing a forbidden
proper-time join. This works on arbitrarily long fixed finite
lists of discs, and also for orbits of singular values that abscond.
Finiteness of $S(f)$ is the contradiction. This proves \cite[Lemma~10.2]{YeChenRational2026}, in the present setting.

\subsection{The short period estimate and minimisation}

We now use the rectangle estimates of \cite[Section~11 and Appendix~A.2]{YeChenRational2026}. These estimates have no rationality hypothesis in their
parameter-plane proofs. In particular the exact coordinate for a
step $d$ with relative error $\epsilon$, $|d|\le r^2$,
$\epsilon\le r^5$, costs $O(\epsilon/r^3)$ in $C^1$ after trimming
by $5r$. The independence from the short period follows by
averaging the local powers over one fixed horizontal distance,
then solving the periodic Beltrami equation for the inverse
change on a torus of circumference $|d|$ and fixed height. With
normalised area the derivative Fourier multiplier has norm one
and the least nonzero dual frequency is bounded below. The
$L^2$ error on a fixed rectangle is therefore $O(\epsilon/r)$,
and the interior derivative estimate gives the stated power.
Only the step and its near-identity inverse in the rectangle are
used. The direction estimate \cite[Lemma~11.3]{YeChenRational2026}, follows from Section~\ref{indep}.
If the transverse relative component of a step dominates its
relative error, repeat it until the transverse displacement is
one unit of the larger length, correcting the horizontal part
after each step by a nearest nonnegative number of opposite
steps. The accumulated error is negligible compared with that length.
This and the other repeated step give independent limits at a
good centre.

For precision, the minimisation argument uses the following
checks on applying those estimates.

\begin{enumerate}
\item At a fixed index the exact translation time in \cite[(11.4)--(11.6)]{YeChenRational2026}
   has only finitely many possibilities. All the test rectangles
   contain the same fixed smaller physical disc in the original
   chart, meeting the Julia set. Unbounded times would give
   normality there as in Section~\ref{indep}. The displacement being minimised at
   its good marked point lies between $a/2$ and $2a$ for exact
   length $a$.
\item With $r=\sqrt a$, the opposite step of length $b\ge8a$ has
   periodic displacement by actual commutation. After trimming
   by $r$, Fourier decay bounds its oscillation about the mean by
   $O(b\exp(-c/r))$. Section~\ref{indep} and the direction estimate give this
   bound also for the imaginary part of the mean. Appending
   copies of the exact step reduces the opposite length to
   $[a,2a]$ with error $O(a^6)$ and the prescribed margins.
   A bounded pigeonhole combination gives a positive time $q$
   within $\gamma a/2$ of identity for $\gamma=10^{-8}$,
   univalent after trimming. Thus all prefixes through $q$ are
   univalent on that trimmed rectangle.
\item Choose the earliest $p\le q$ returning the centre within
   $\gamma a$. For any such prefix close to the identity at
   one point the secant of length $a$ is an exact translated
   secant by commutation. Use Section~\ref{lifts} for lifts. Its derivative differs
   from one in parameter units by $O(a/r)$ on a disc of radius
   $4a$. The local displacement has period $a$ and is within
   $O(a^2/r)$ of its constant period mean. Continuing the region
   of displacement below $4\gamma a$ from a point below $2\gamma a$
   gives the same estimate on the rectangle trimmed by $4r$,
   since the bound improves there to $3\gamma a$ and the image
   has interior margin. For $q$ itself the derivative estimate
   is immediate by Cauchy. This proves \cite[(11.10)]{YeChenRational2026} and excludes
   all earlier displacements below $\gamma a/2$ on that rectangle.
\item At the two good heights of \cite[(11.11)]{YeChenRational2026}, in units $a$ the
   displacement is periodic of period one. If its mean divided
   by $a$ tends to zero, the compactness just proved, applied
   with the maximum on the unit disc as normaliser, gives a
   nonzero entire limit. The maximum is positive by Section~\ref{cover}.
   Fixed small positive flow times of the limit are limits of
   positive powers by Euler approximation. They preserve the
   constant field, so their derivatives are real. Differentiating
   in time makes the generator affine with real slope, hence
   constant by periodicity. Integration over a period proves
   that even a very small mean is nonzero and the relative
   error tends to zero at the two heights. If the normalised
   mean stays away from zero this follows directly from step 3.
\item Between the heights, maximum principle and Fourier decay
   give the relative error $O(\exp(-c/r))$ after trimming by
   $10r$. Apply the direction estimate with the step of opposite
   sign from step 2 or the original exact translation. The new
   displacement has a real principal part of length
   $0<a'\le2\gamma a$ with relative error at most $a^4$.
   Straightening with trimming unit $r/4$ costs $O(a^{5/2})$
   in $C^1$. This fits the original error allowance $a_0-a'$
   and the new margins in \cite[(11.4)--(11.5)]{YeChenRational2026}, since
   $\sqrt{a'}<r/1000$ and the retained opposite length is at
   most $2a$. The displacement at the marked point is now at
   most $2a'<a/2$, impossible.
\end{enumerate}

This proves exclusion of two opposite small translations on a
common disc with constant limiting field. All changes in this
step were changes of parameter on fixed rectangles.

The quantitative change of coordinate on rectangles,
including its derivative bound independent of the period and
the margins after trimming, uses \cite[Appendix~A.2 and (11.4)--(11.11)]{YeChenRational2026}. These precise estimates remain an external
input to this reduction.

\subsection{Conclusion of the proof of (R)}\label{finishR}
By shrinking the original disc and using the coordinate in which
the regular limit is horizontal, assume the limiting field is
constant.

In a smaller disc choose a good centre $z_0$ with nonperiodic
Julia image. For the supposed identity return $H$ of time $h$
write $D_h=H(z_0)-z_0$, $\epsilon=\max(\sqrt{|D_h|},
\sup|H'-1|)$. Choose the smallest displacement $d$ in modulus
at $z_0$ among times through $h$ returning to this disc and
denote its time by $p$. Put $\rho=|d|/\sqrt\epsilon$.
A proper prefix joining any two points within $O(\rho)$ of
$z_0$ has derivative $1+O(\sqrt\epsilon)$ there, by comparing
the two commuting secants of $H$ as in \cite[(12.1)]{YeChenRational2026}. Their sizes
are $D_h+O(\epsilon\rho)$ and Section~\ref{lifts} permits comparison in the same
lift. Distortion gives a bounded second derivative on a fixed
smaller disc. At $z_0$ the time $p$ has the stronger derivative
bound $1+O(\epsilon)$ since the two points differ by $d$.
Thus in units $\rho$ this step is
$u+\sqrt\epsilon\,v+o(\sqrt\epsilon)$, $v=\lim d/|d|$.

If some earlier time $k<p$ moves the centre by $w=O(\rho)$,
in units $|w|$ the times $k,p-k$ give translations by $u_1,u_2$
with $|u_1|=1$, $|u_1+u_2|\le\min(1,|u_2|)$ by minimality and
the derivative estimates. Section~\ref{indep} forces real dependence, so
$u_2/u_1\in[-2,-1/2]$. Enlarging the unit by $\epsilon^{-1/8}$
turns these into opposite small translations with relative error
tending to zero, contradicting Section~\ref{opposite}. Otherwise Section~\ref{timeform} gives translations
by $sv$ for $|s|<2$ with a common error bound $\alpha_n\to0$
on a fixed disc. Taking $s=\pm\sqrt{\alpha_n}$ gives the same
contradiction, using a strictly positive bound. The good point
ensures constant field limits on all these shrinking scales.
This proves (R) with centres allowed to approach the boundary.

\parthead{II}{Recognising repeated inverse branches}
\section{Nested domains and intermediate scales}\label{levels}
A single step may have arbitrarily high degree. Consequently two
successive pull-backs can differ greatly in size. Instead of
interpolating the time of iteration, we change the set deleted
at the last time.

\begin{definition}[Uniform perfectness and thickness]
A closed set is \emph{uniformly perfect} if, at every point of it
and every sufficiently small radius $r$, the annulus of inner
radius $cr$ and outer radius $r$ meets the set, with one $0<c<1$.
We call a family of hyperbolic open sets uniformly thick if
$R_U(x)\asymp\operatorname{dist}(x,X\setminus U)$ uniformly.
The \emph{pointed kernel} at zero of domains containing zero is the
largest connected open neighbourhood of zero whose compact subsets
are eventually contained in the domains. We pass to limits with
convergent complements on the sphere.
\end{definition}

\subsection{The set to delete}
We want a forward invariant compact set $H$ of area zero avoiding
a given finite collection of orbits and with uniformly perfect
complementary boundary. The following is the finite-type version
of \cite[Lemma~3.5]{YeChenRational2026}.

Here is a construction that needs no assumption about the closure
of a singular orbit. By \cite[Theorem 2.2 and Lemma 2.3]{MR}, the Julia set is perfect
and, of sufficiently many Jordan domains with disjoint closures
meeting it, one domain $V$ receives an island of an iterate from
every Julia neighbourhood. In two disjoint very small relatively
compact subdomains of $V$ meeting the Julia set choose such islands.
The two inverse branches into them are strict contractions on
the relevant compact subdisc, as small as desired by choosing the
subdomains small and applying Cauchy on a larger compact subdisc
in a disc coordinate for $V$. Composing the two in the two
orders gives disjoint inverse branches of one common time $n$.
Keep a closed disc containing both ranges in its interior.
The coding by the two branches is injective. Uniform distortion
on this disc for all words follows by univalence on $V$. The
resulting Cantor set is in $J_\infty(f)$ by approximation with the
repelling periodic points of periodic words.

To avoid a finite list $E$ retain a subsystem of this shift.
There are arbitrarily many disjoint compact invariant subsystems
each obtained by concatenating either of two distinct equal-length
blocks and allowing all shifts of the result. For instance take
two words of length $m$ each containing exactly $i$ symbols of
type one, for $1\le i<m$. The limiting frequency distinguishes
the subsystems for different $i$. Choose one missing all defined
$f^j E$ for $0\le j\le n$. The union of its first $n$ images,
including itself, avoids $E$ since a hit could be pushed forward
to the subsystem within $n$ steps. This gives $H$ with $fH=H$.
It is uniformly perfect by the bounded ratios of child and parent
diameters and disjoint images under the contractions. Intermediate
images are finite unions of conformal images on compact pieces,
since all intervening arrows are regular there. It has area zero
by taking the initial contractions smaller than $1/4$. For $E$
take the finitely many required points and one accumulation point
of each of the finitely many prescribed orbits in the survivor set.
These orbits then avoid $H$ by forward invariance and compactness.
A point that absconds cannot visit $H$. The countably
many points belonging to these finitely many orbits are all
that the main argument uses.

\begin{definition}[Levels]
For this choice of $H$ define the levels and their covering radii by

\[
 V_j=f^{-j}(X\setminus H),\qquad r_j=R_{V_j}.
\]
Here and throughout a preimage includes all domain conditions. Thus
$V_j$ can miss a set of positive area. We use no full-area assertion
about $V_j$. Its complement increases with $j$.

\end{definition}
\subsection{Filling loops and controlling the geometry}

Work now on a fixed compact surface. In the small-filling argument
a loop in a sufficiently small coordinate disc whose image is also
small lies in a simply connected component over a disc containing
at most one singular value. A finite punctured cover completes
to a disc because an embedded punctured disc is removable into a
compact surface (finite area), and the missing centre for $f$ would
be removable. For a universal component no filling at a puncture
is required. In genus zero the complement of the simply connected
component is connected and has diameter bounded below, by a fixed
collection of test points with distinct images. Thus it cannot
meet the small filling. In higher genus lift the component and
the small coordinate disc to the universal cover. The same
conclusion follows by simple connectivity in the plane. The
argument principle now carries the small filling into the small
filling of the image. This proves the loop assertion used in
Sections~\ref{levels} and~\ref{scale}.

For levels, every prefix of the disc cover omits the same $H$,
so maps a fixed small parameter disc into uniformly small physical
charts. At the last stage use Schwarz--Pick and a fixed fraction
of the terminal radius to keep the loop in a disc in that terminal
set. This proves uniform injectivity on a fixed small subdisc by
lifting a path between any two putative preimages there.
Consequently $R_U\asymp\delta_U=\operatorname{dist}(\cdot,U^c)$
by Koebe and inscribed discs. For intersections the boundary
distance is the minimum and radius is monotone. These assertions
apply also to components. For a deep new terminal base obtained
by interpolation apply the same reasoning starting at its deleted
compact set, which contains $H$.

Here are details for passage between these estimates and uniform
perfectness on a compact surface. Uniformly perfect complements
in the family with a fixed lower diameter bound give an omitted
triple at distances comparable to $\delta_U(x)$ from $x$, with
mutual separations of that order, by using two successively larger
annuli about a nearest complementary point. For small $\delta_U$
lift the normalised covers and restrict first to a small fixed
parameter disc in a physical chart by normality. Divide by
$\delta_U$ and use the omitted triple and Montel for a uniform
derivative bound. For distances bounded below use normality
directly. Conversely a separating coordinate annulus of arbitrarily
large ratio in $U$, centred on the complement, would violate
$R_U\lesssim\delta_U$ on its middle circle by comparison with the
annulus metric, whose radius there is a constant times the middle
radius times the logarithm of the ratio. This proves the required
uniform equivalence. For radius estimates on hyperbolic balls,
integrate the Lipschitz boundary distance along paths using the
metric comparison. This bounds the physical length of any path
of bounded hyperbolic length from $x$ by $O(R_U(x))$ with
comparable covering radii along the path. The proof of \cite[Lemma~3.8]{YeChenRational2026}, for a pointed kernel now works in shrinking coordinate charts.
A normalised cover maps every fixed subdisc to a bounded region
in scaled units. Its limit omits the limiting complement by Hurwitz.
For the reverse inequality restrict the limiting domain cover and
use inclusion of compact subsets. In particular radii converge
at moving interior points.

\subsection{Boundary estimates for Green functions}

For Green's function estimates use the compact surface Green
kernel $K(x,y)$ with Laplacian in $y$ equal to $-2\pi$ times
point mass minus the compensating background in the sense
$-\Delta_y K/(2\pi)=\delta_x-dA/\operatorname{area}(X)$.
Its difference from $-\log d(x,y)$ is bounded uniformly on this
fixed surface. At any complementary point and small scale $r$
the complement carries a probability measure on its $r$-disc
satisfying $\nu(B(y,t))\le C(t/r)^\alpha$ for $t\le r$, by the
two separated children construction in Section~\ref{levels} with equal weights. Subtract the average of $K(\cdot,y)$
for such a measure at the scale $\delta_U(x)$ of a nearest
complementary point from $K(x,y)$. Adding a bounded constant
makes this nonnegative by the distance comparison near and far
from $x$. It majorises $G_U(x,y)$ by comparison on exhaustions.
Within a fixed multiple of that scale the averaged logarithm
equals $-\log\delta_U(x)+O(1)$, by integration of the mass bound.
Outside it the logarithms cancel to bounded error. Inscribed
disc comparison gives the complementary lower estimate.

For boundary decay take a coordinate ball of radius $r$ at a
complementary point, missing the pole. Average
$\log((3r/4)/|y-v|)$ against such a measure at scale $r/8$
at that point. This potential is uniformly bounded above, is
negative on the outer circle, and bounded below by a positive
constant on the concentric $r/8$ disc. It is harmonic off the
complement. Dividing it by a fixed upper bound and subtracting
from one therefore gives a barrier reducing the supremum of the
Green function by a fixed factor on the smaller disc. Apply this
first to regular exhaustions. Iteration at scales below a small
multiple of the distance from the boundary point to the pole
gives continuity by zero and \cite[(3.7)]{YeChenRational2026} by symmetry. This proves
the geometric and regular-part estimates used in the main
argument on compact surfaces.

The radii $r_j$ tend uniformly to zero on $J(f)$. Otherwise a fixed
disc at a limiting Julia point would lie in arbitrarily deep levels,
by thickness. All iterates would exist there and omit $H$. Montel's
theorem in genus zero and hyperbolicity of the punctured surface
in positive genus give normality.

\begin{lemma}[Interpolation]\label{interpolate}

For a point $p\in J_\infty(f)$ avoiding $H$ on
its orbit, and
\[
                r_{j+1}(p)\le a\le r_j(p),
\]
there is an open set $V$ with $V_{j+1}\subset V\subset V_j$ and
$R_V(p)\asymp a$. It can be taken of the form $f^{-j}(X\setminus H')$
with $H\subset H'\subset X\setminus V_1$ compact uniformly perfect
with uniform constants. Then $f^{-1}V\subset V$, and the geometry
above is uniform through all further pull-backs.

\end{lemma}

Here is a proof. It suffices by contradiction and choosing either extreme radius to treat sequences with $r_{j+1}(p)=o(a)$ and $a=o(r_j(p))$.
Let $F=f^j$ and $y=F(p)$. On the closed disc of radius $a$ in a
fixed chart at $p$ write
\[
 M=\max |F(z)-y|
\]
in a local chart at $y$. The map is defined on every fixed multiple
of this disc eventually. On each such multiple its image diameter
is $o(\operatorname{dist}(y,H))$ by Schwarz--Pick and thickness of
$V_0$. Thus $M>0$ and $M\to0$. Put $C=X\setminus V_1$. A point at
distance $o(a)$ from $p$ maps to $C$, by thickness of $V_{j+1}$
and the inclusion of the disc in $V_j$. By Schwarz on the $a$-disc
its image is at distance $o(M)$ from $y$.

Uniform perfectness of $C$ gives a point of $C$ at distance between
$3M$ and $C_1M$ from $y$, for a fixed large $C_1$. It also gives a
compact uniformly perfect subset $E$ of $C$ at distances between
$2M$ and $(C_1+1)M$, of diameter comparable to $M$, with constants
uniform up to scale $M$. For example inside the disc of radius $M/2$
at that point choose two children of radius a fixed small fraction
of the parent radius, with centres in $C$ separated by a fixed
fraction of the parent radius. Repeat with the same constants and
use the limiting binary Cantor set. To ensure that $H\cup E$ has
uniform perfectness also at the scales between $M$ and the distance
to $H$, include such subsets at successive doubled scales about the
same point of $C$ up to a fixed small physical scale. At scale $L$
use the annulus from $3L$ to $C_1L$ about $y$, starting with $L=M$.
The resulting finite union with $H$ is $H'$. The bounded ratios of
distances between these scales and the fixed diameter of $H$ give
the claimed uniform constants. In particular all the new sets miss
the closed $M$-disc at $y$.

The $a$-disc lies in $V$. If $R_V(p)/a\to\infty$, then $F$ maps
each fixed multiple into the complement of $E$. In units $M$ in
the target this omits three bounded separated points. Normality and
diagonal selection on the expanding source discs give a constant
limit by Picard, since the limit is finite at zero and omits a
triple if nonconstant. This contradicts the defining maximum one
on the closed unit disc. This proves the interpolation lemma. In
checking nesting, $H'$ may also contain points outside $W$.
Every point of $H'\cap W$ maps into $H$.

In particular for every $a$ between $r_{b+M}(p)$ and $r_b(p)$ one
can take such a level $V$, with
\[
 V_{b+M}\subset V\subset V_b,\qquad R_V(p)\asymp a.                   \tag{1}\label{eq:1}
\]
The argument makes no assertion of a uniform ratio of consecutive
radii. Later we only use (1) with one singular value $p$ at a time.

\section{Following an orbit segment backwards}\label{widths}
We measure discs at different times in common units by multiplying
their radii by the derivative to the final point. This is the
quantity whose successive logarithmic losses we can estimate.
A singular value creates two different difficulties. Its early
images might obstruct a branch over the final disc. Later, the
orbit might pass through a branched component too close to the
singular value. The next definition keeps these two tests separate.

\begin{definition}[Widths and cutoffs]

Use the levels $U_i=f^{-i}U_0$ of Section~\ref{levels}, including a shift of
the base. Put $x_i=f^{N-i}x$, with $x\in J_\infty(f)\cap U_N$, and
\[
   \rho_i=R_{U_i}(x_i),\qquad w_i=\rho_i |(f^i)'(x_i)|.
\]
Derivative norms here use the fixed metric. If $f^k(x)$ is critical,
then $w_N=0$ for all $N>k$ by the chain rule. For the area argument,
choose $x$ outside the set of points whose defined forward orbit
meets the critical set. This set is a countable union of null sets,
since the critical set has area zero and each defined iterate pulls
back area-zero sets to area-zero sets. Thus $w_N>0$ at every selected
time. For an individual orbit in Section~\ref{access}, the exclusion of exact
singular arrivals gives the same conclusion directly.

Give each $s\in S(f)$ a
cutoff $m_s$ (a nonnegative integer or infinity) and, for finite
cutoff, a bounded positive unit $u_s$ with $R_{U_{m_s}}(s)\le C u_s$.
Test the step $x_{j+1}\mapsto x_j$ at index $0\le j<N$ by
\[
\begin{aligned}
 j<m_s&\implies d(f^j s,x_0)\ge\eta\rho_0
                         &&\text{if the image exists},\\
 j\ge m_s&\implies |w_s(x_j)|\ge\epsilon u_s
                         &&\text{on a singular arrival at }s.
\end{aligned}                                                        \tag{2}\label{eq:2}
\]
In expressions with an argument, $w_s$ is the coordinate at $s$.
Singular values that abscond have infinite cutoff. The inclusion of $j=0$
in the early tests is essential.

\end{definition}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,>=stealth]
\foreach \x/\y in {0/N,3/{j+1},6/j,10/0} {
  \fill[ink] (\x,0) circle(1.6pt) node[below=2pt] {$x_{\y}$};}
\draw[->] (.25,0)--(2.76,0) node[midway,above] {$f^{N-j-1}$};
\draw[->] (3.25,0)--(5.75,0) node[midway,above] {$f$};
\draw[->] (6.25,0)--(9.75,0) node[midway,above] {$f^j$};
\fill[rust] (6,1.25) circle(1.6pt) node[above] {$s$};
\draw[->,rust,dashed] (6.2,1.25)--(9.76,1.25);
\fill[rust] (10,1.25) circle(1.6pt) node[above] {$f^j s$};
\draw[<->,sea] (6,.1)--(6,1.13) node[midway,left] {\small late};
\draw[<->,sea] (10,.1)--(10,1.13) node[midway,right] {\small early};
\end{tikzpicture}
\caption{The step from $x_{j+1}$ to $x_j$ is indexed at its
output. The early comparison takes place at $x_0$. The late
one takes place at $x_j$ and depends on the component of the step.
At $j=0$ the two positions coincide.}
\end{figure}

\subsection{Uniform inverse discs}

The estimates of \cite[Lemma~13.1]{YeChenRational2026}, hold with this change. In fact there
is an inverse through $x_{j+1}$ over a disc of radius $c\rho_j$ about
$x_j$. Take a disc of this order in $U_j$, small enough that if it
meets $S(f)$ it lies in the corresponding $B_s$. On a regular component
there is nothing to check. Otherwise $d(x_j,s)=o(\rho_j)$ is impossible.
It would put $s$ in $U_j$, with $R_{U_j}(s)\sim\rho_j$. At an early
index Schwarz--Pick for $f^j$ contradicts (2). At a late index use
nesting and the bound at $m_s$. Compactness of the finite list gives
the uniform constant. The inverse maps into $U_{j+1}$. Schwarz--Pick
applied to it and to $f$ gives
\[
                 \beta\le w_{j+1}/w_j\le1.
\]
Koebe gives forward univalence on a fixed fraction of the input
radius. The lifts between marked disc covers thus have a common
univalence disc about zero, preserved by Schwarz. This proves the
segment versions, with distortion and the inverse discs as in \cite{YeChenRational2026}.
An input radius much larger than the sum of displacement and output
width would give a trapping disc, giving \cite[(13.3)]{YeChenRational2026}. If the final point of the segment
is moved to $x_Q$ with $d(x_Q,x_0)=o(\rho_0)$, take $x_{i+Q}$ in
the original $U_i$. The early bounds still hold with $\eta/2$.
For a late index $i$ the same step was late at $i+Q$.

\subsection{A derivative bound on larger hyperbolic balls}

For deep bases the conclusion of \cite[Lemma~14.5]{YeChenRational2026}, holds as well.
In particular on the hyperbolic ball of any fixed radius $D_1$ at
$x$ in $U_N$,
\[
 |(f^N)'(z)|\le C_{D_1}|(f^N)'(x)|,\qquad
 d(f^N z,x_0)\le C_{D_1}w_N.                                        \tag{3}\label{eq:3}
\]
Call a step exceptional when the ratio is at most $1-\delta$.
Choose $\delta>0$ small in terms of $D_1$. On all other steps
the normalised lift is close enough to a rotation on the hyperbolic
disc of radius $D_1+3$ to be univalent there. Uniform local injectivity
of the projecting covers and Schwarz--Pick give physical univalence
on small balls of radius $c(D_1)\rho_{j+1}$ at points within
hyperbolic distance $D_1+1$ of $x_{j+1}$. Entire consecutive blocks
are univalent on such balls, by keeping the initial hyperbolic
diameter small.

An exceptional step must be a singular arrival at some $s$ within
bounded hyperbolic distance of $x_j$ in $U_j$. Indeed map a closed
disc of Euclidean radius $1-\delta/2$ by the marked target cover.
The image shrinks uniformly by thickness and decay of the levels on
$J(f)$. If it misses $S(f)$, lift the disc through the given input. If it
meets $s$ but the component is regular, lift using that component.
Either lift into $U_{j+1}$ contradicts the exceptional ratio. For
early exceptional indices $w_j\gtrsim\rho_0$, since otherwise the
lifts of $f^j$ tend to zero by Hurwitz on the common univalence disc
and normality on the whole disc. This contradicts the early test at
the bounded lift of $s$. For late exceptional indices
\[
             \epsilon u_s\le |w_s(x_j)|\lesssim\rho_j
                       \asymp R_{U_j}(s)\lesssim u_s .
\]
Packing these marks in sets of diameter $\theta u_s$ gives a
bounded count. For $i<j$ in one set, the derivative of $f^{j-i}$
at $x_j$ is $(w_j/w_i)(\rho_i/\rho_j)$. A small ratio $w_j/w_i$
would trap a disc about $x_j$ by the segment estimate for small
fixed $\theta$, impossible in $J(f)$. Every exception costs a fixed
factor. As in \cite{YeChenRational2026}, bounded distortion along a bounded disc chain
controls each nonexceptional block. For exceptional steps use
Schwarz--Pick and the lower ratio $\beta$ to bound the derivative
ratio from above. This proves (3).

\section{The two energy sums}\label{repeat}
Use a small disc about $x_0$ inside $U_0$. Denote by $D_i$ the
component of its preimage under $f^i$ containing $x_i$. Put
$w_i^D=R_{D_i}(x_i)|(f^i)'(x_i)|$. By (A1), when $x_i\notin S(f)$,
\[
 \log(w_i^D/w_{i+1}^D)\le \frac16\sum_{s\in S(f)}G_{D_i}(x_i,s)^2 .
 \tag{4}\label{eq:4}
\]
On a regular sheet with $x_i$ in the inner quarter of $B_s$
use (A2) instead for the entire step. This avoids evaluating a
Green function at its pole, even at an exact hit. Away from
these collars the only poles close to the orbit point occur on
singular arrivals.

\begin{definition}[Bands of widths]
A complete band, with upper threshold $e$ and factor $A>1$,
runs from the last $a$ with $w_a\ge e$ to the first later $l$
with $w_l\le e/A$. The upper thresholds in a dyadic list differ
successively by factors of two. A value has constant status on
the band if the indices $a\le i<l$ are all before its cutoff or
all at or after it.
\end{definition}

\begin{prop}[Repetition, following {\cite[Proposition~13.2]{YeChenRational2026}}]\label{repetition}
Under (2), with $A$ sufficiently large and a prescribed small
error, all but boundedly many complete dyadic bands admit
$L<L+D\le l$ with $D>0$ and inverse branches $I_i$ of $f^i$
through $x_i$ at $x_0$ satisfying
$I_{j+D}=I_j\circ I_D$ for $0\le j\le L$ on a disc of radius
$\kappa_0 e$. In units $e$ the branch $I_D$ is within the
prescribed error of the identity. The constant $\kappa_0>0$ is
independent of that error.
\end{prop}
The point of the square in (4) is that the sum of these squares
is controlled by a Dirichlet integral. A fixed drop in width
forces intersections among the pull-backs. We need many different
\emph{differences of times} of such intersections, since many
pairs with just one time difference would only repeat one test.
\subsection{The contact estimate}

There are two different systems of radii
here. The nested levels $U_i$ give $\rho_i$ and $w_i$, whereas
the components $D_i$ of the preimages of a smaller terminal ball
give $R_{D_i}$ and $w_i^D$. One compares the latter using Section~\ref{green}.
Uniform thickness for both and for the intersections follows from
Section~\ref{levels}. Round discs of sufficiently small radius $r$ have covering
radius $(1+o(1))r$ at their centre, so any fixed numerical margin
in the disc estimates below can be decreased.

We recall the contact bound of \cite[Lemma~13.4]{YeChenRational2026}, to check its
boundary requirements. Take marks $z_i\in Y_i\subset D_i\subset U$
where $Y_i$ is the component at $z_i$ of $D_i\cap V_i$. Suppose
$D_j\subset V_i$ for $j-i\ge q$, and
$b\le R_{Y_i}(z_i)/R_{D_i}(z_i)\le b_0$ with $b>0$ fixed and
$b_0$ sufficiently small. Take $A_i$ a small fixed fraction
$\alpha$ of $R_{Y_i}$ about the mark. For a subset of the indices
let $P$ count distinct $0<j-i<q$ among them with both
$\partial A_i\cap D_j$ and $\partial A_j\cap D_i$ nonempty.
For one pole $c$ assume $G_U(c,z_i)\le\gamma\le1$ on the subset.
With $v_i=G_{D_i}(z_i,c)$ we claim
\[
                        \sum v_i^2\le C\gamma(1+P).                \tag{C1}\label{eq:C1}
\]
Use the Dirichlet pairing normalised by $1/(2\pi)$ and extend by
zero. Put $p_i=G_{D_i}(z_i,\cdot)-G_{Y_i}(z_i,\cdot)$,
$g=\min(4\gamma,G_U(c,\cdot))$. The distributional charge of a
Green function is its point mass minus exit measure. Truncating
at a positive height replaces the point mass by the exit measure
from that superlevel set. These formulae hold by exhaustion at
regular heights, with weak convergence of exit measures by
regularity. The differences with cancelled poles are continuous
and have energy equal to the difference of the regular parts.
For example one can apply the smooth exhaustion formulae at
equal small regular levels, using the energy norm of the
difference of nested Green functions. The difference between
two truncations at the lower end has energy at most the larger
cutoff, by the same formula for nested levels. Thus these
identities pass to the energy limit. Continuous finite-energy
test functions are approximated in both norms in coordinate
patches using smooth convolution and a partition of unity.

The pairing $\langle p_i,g\rangle\ge v_i/2$. For $v_i>0$ a fixed
small fraction of the $D_i$ radius at $z_i$ is free of the pole
$c$ and has $G_U(c,\cdot)\le2\gamma$ by Harnack and Section~\ref{levels}. On its
boundary $G_{D_i}\ge1$ and $G_{Y_i}\le1/2$ by taking $b_0$ small.
Comparison gives $p_i\ge G_{D_i}/2$ outside. The positive charge
of $g$ lies there and its negative charge does not meet the
interior of $D_i$, yielding the claimed bound by symmetry of
the pairing. For the last comparison
$\langle G_{D_i},g\rangle=g(z_i)-\int g\,d\omega_{D_i,z_i}\ge v_i$,
since $g\le G_U(c,\cdot)$ with equality at the mark and the
harmonic sweep of $G_U$ to $D_i$ subtracts $G_{D_i}$.
The case $v_i=0$ uses just nonnegativity.

For $j-i\ge q$, $\langle p_i,p_j\rangle\le0$ since $p_i$ is
subharmonic on $V_i$ and $p_j$ vanishes outside $D_j$.
Within blocks of $q$ consecutive times write $p_i$ as a difference
of $G_{D_i}-G_{A_i}$ and $G_{Y_i}-G_{A_i}$ with the indicated
common pole. Each family has uniformly bounded individual energies
and positive pairings only at mutual contacts, by testing the two
exit charges in both orders. Thus every index has at most $2P$
positive partners within its block. Using the difference of the
two sums and then Cauchy--Schwarz for neighbouring blocks gives
$\|\sum v_i p_i\|^2\le C(1+P)\sum v_i^2$. Pairing with $g$ of
energy $4\gamma$ proves (C1). Zero weights throughout this argument
remove all unused times. In particular smooth boundaries of
$D_i$ are unnecessary.

\subsection{Choosing a band and summing the losses}

Use the notation of \cite[(13.4)]{YeChenRational2026}. For a dyadic top $e$ let $a$ be
the last time with $w_a\ge e$, $l$ the first later time with
$w_l\le e/A$, in a complete band. Write $E=w_a$,
$\ell_i=\rho_i/w_i$, $d_i=d(x_i,x_0)$.
By Section~\ref{widths}
\[
          e\le E\le e/\beta,\qquad
          c_* E\le w_l\le E/A,\qquad c_*=\beta^2/A.
\]
It suffices to work on sequences with $E/\rho_0\to0$, constant
status of each singular value on $[a,l)$, and with all the contributing
late, separated, and collar heights in $G_{U_a}$ tending uniformly
to zero on that interval. To verify this reduction, separate the
dyadic bands into a fixed number of disjoint classes by taking
indices modulo an integer $k$ with $2^{-k}<\beta^2/A$. Only a
bounded number contain status changes. A height above $\chi>0$
for a late singular arrival puts the mark within $O_\chi(u_s)$
of $s$, with an inscribed ball of radius $\gtrsim_\chi u_s$
in $U_a$, by Section~\ref{levels} and the late bound. The packing in Section~\ref{widths} applies. In a small cell of diameter $\theta u_s$
each selected mark except the last also has such a ball at its
own level by nesting from the next selected band. The upper
radius bound is immediate from $R_{U_a}(s)\lesssim u_s$.
A sufficiently small width ratio between two of these marks
would trap a disc by distortion, contradicting the Julia
condition. Thus there are boundedly many such bands for each
$\chi$. Separated and collar heights tend uniformly to zero
since $a\to\infty$ and $R_{U_a}$ decays uniformly on $J(f)$.
If there were unboundedly many failures at a fixed tolerance,
one could choose a sequence avoiding these bounded lists with
$\chi\downarrow0$, as required. Denote the resulting upper
bound for contributing heights by $\gamma\to0$.

Fix small $\xi$ as in \cite[(13.17)]{YeChenRational2026}, and $\sigma>0$ small enough
that the actual inverse of $f^a$ through $x_a$ maps a ball of
radius $\sigma E$ at $x_0$ into $B(x_a,\xi\rho_a)$. The image
is the full component $D_a$ since a full section over the ball
is open and relatively closed in its preimage. Let $m$ be the
first time after $a$ with $w_m\le\sigma E/8$ and put
$b_*=\beta\sigma/8$. Take $A$ large as below so $m<l$ and
$w_m\ge b_*E$. Since $w_a^D\ge\sigma E/2$ and $w_m^D\le\sigma E/8$,
summing (A1) and (A2) over $a\le i<m$ gives a fixed positive lower
bound for a sum of squares for a single pole over a subset of
these indices. For the collar use averaging followed by selection
of one point. The number of singular values and total areas are fixed.
Early poles in (A1) do not occur, by the early test and
$E=o(\rho_0)$. Every selected term has height at most $\gamma$.
This argument also applies below to shifted marks $x_{i+Q}$
since $i+Q$ belongs to the same band with unchanged status.

\subsection{The first set of intersections}

Set
\[
 \Lambda_i(u)=\frac{R_{U_i}(x_{i+u})}{\rho_{i+u}}w_{i+u}
             =\frac{R_{U_i}(x_{i+u})}{\ell_u}
                      |(f^i)'(x_{i+u})|.
\]
For fixed $u$ this is nonincreasing in $i$. Choose a large
constant $T$ for the application of (C1) in the next subsection.
The local distortion constants there use the bounds of
Section~\ref{widths} with the early threshold halved and are
independent of the eventual choice of a penalty $C_3$.
First suppose
$\Lambda_a(Q)\le2TE$ whenever $1\le Q\le m-a$ and
$d_Q\le K_0E$, with $K_0$ the local distortion bound below.
Apply (C1) on $[a,m)$ with $q=m-a$ and $V_i$ small balls of
radius a fixed sufficiently small multiple of $R_{D_i}(x_i)$.
This gives a growing number of differences $Q=j-i$ with a
point in $\partial A_j\cap D_i$. Apply $f^{i-a}$ to that point.
Its image is in $D_a$ and within $C\alpha\rho_{a+Q}$ of $x_{a+Q}$,
by Schwarz--Pick in $U_j$. Since $\rho_{a+Q}\le R_{U_a}(x_{a+Q})$,
the boundary distance comparison and absorption for small $\alpha$
give
\[
 d(x_{a+Q},x_a)\le2\xi\rho_a,\qquad
 R_{U_a}(x_{a+Q})\asymp\rho_a .
\]
Distortion for $f^a$ gives $d_Q\le K_0 E$. Thus
$\rho_{a+Q}/R_{U_a}(x_{a+Q})=w_{a+Q}/\Lambda_a(Q)\ge b_*/(2T)$.
This gives many distinct marks in one small region at comparable
radii.

\subsection{Shifting the final point and summing again}

In the other case a shift $Q$ produces too large a value of
$\Lambda_a(Q)$ even though $x_Q$ is close to $x_0$. Use $x_Q$ as
a new final point. We penalise shifts with large $\ell_Q$, so
that the second application of the contact estimate cannot
give many returns with a much smaller $\ell_u$.
More precisely, minimise $d_Q+C_3\ell_Q E$ among $1\le Q\le m-a$
with $\Lambda_a(Q)>2TE$. The violating time gives minimum
$O(E)$ since $\rho_Q\lesssim d_Q+w_Q$ and $w_Q\ge b_*E$.
Thus at the minimum $d_Q=O(E)$, $\ell_Q=O(1)$. Shift the
history to $x_Q$ using the original levels. This is allowable
by Section~\ref{widths}, including at index zero.
Its widths are $W_i=\ell_Q\Lambda_i(Q)$. We have
\[
      W_a>2T\ell_QE,\qquad W_{l-Q}\le C_0\ell_Q w_l.
\]
For the second assertion the shifted inverse through $x_l$ on
a ball of radius $c\min(W_{l-Q},\rho_Q)$ at $x_Q$ maps into
$U_l$, by the original level condition there. Schwarz--Pick gives
$\min(W_{l-Q},\rho_Q)\le C_0\ell_Qw_l$ with a fixed local
constant. Since $\rho_Q\ge b_*\ell_QE$, take $A>2C_0/b_*$
and $A>1/b_*$.

Take $s>a$ the first index with $W_s\le T\ell_QE$ and $t>s$
the first with $W_t\le\sigma W_s/8$. They occur by $l-Q$, with
$W_s\ge\beta T\ell_QE$, $W_t\ge b_* W_s$. Pull back a ball of
radius $\sigma W_s$ at $x_Q$ through this shifted history.
Again $D'_s\subset B(z_s,\xi R_{U_s}(z_s))$, $z_i=x_{i+Q}$,
and summing (A1) and (A2) on $[s,t)$ gives a pole and a subset with
a fixed positive sum. Indeed the terminal ball is $O(E)$ from
$x_0$ and of radius $O(E)$. At all $s\le i<t$ the shifted
inverse on a ball of radius $cW_i$ maps to $D'_i$, hence
\[
        c_5 T\le R_{D'_i}(z_i)/\rho_{i+Q}\le T/c_* .
\]
Use (C1) with $q=Q$, $V_i=U_{i+Q}$. The intersection radius
is between a constant times $\min(R_{D'_i},\rho_{i+Q})$ and
$\rho_{i+Q}$. Taking $T$ sufficiently large ensures the small
upper ratio. The long-interval inclusion follows from
$D'_j\subset U_j$. Obtain a growing number of differences
$0<j-i<Q$. This time take a point of $\partial A_i\cap D'_j$
and apply $f^{j-s}$. With $u=Q-(j-i)$ the point maps into
$D'_s$ and within $C\alpha\rho_{s+u}$ of $x_{s+u}$. The same
absorption gives
\[
 d(x_{s+u},z_s)\le2\xi R_{U_s}(z_s),\qquad
 R_{U_s}(x_{s+u})\asymp R_{U_s}(z_s).
\]
Distortion for the shifted segment of length $s$ yields
$d(x_u,x_Q)\le C_4 T\ell_Q E$ and
$\ell_u\Lambda_s(u)\asymp W_s$. If $\Lambda_a(u)\le2TE$
then $\Lambda_s(u)\le2TE$. Otherwise $u$ was a competitor and
$C_3(\ell_Q-\ell_u)\le C_4 T\ell_Q$. Choose $C_3>2C_4T$ to get
$\ell_u\ge\ell_Q/2$, and again $\Lambda_s(u)\lesssim TE$.
The constants in the local estimates were fixed with the early
threshold halved, before choosing $C_3$. We get
$\rho_{s+u}\asymp R_{U_s}(z_s)$ for these distinct marks.

Thus in either case there are arbitrarily many marks at indices
in $(a,l]$ whose inverse branches on a common disc in $e$ units
are univalent with bounded values and derivative moduli bounded
above and away from zero in one common output chart. The bounds
are independent of $\gamma$. By compactness two such maps of
indices $L<L+D\le l$ tend together on an inner disc. Inverting
the first on the second gives the actual $I_D=f^L I_{L+D}$,
tending to the identity with its local inverse $f^D$. More
precisely $I_{L+D}=I_L I_D$ and applying $f^{L-j}$ gives
$I_{j+D}=I_j I_D$ for $0\le j\le L$ on a fixed smaller disc.
The inverse disc margins are uniform because $w_i\ge c_*E$
for $i\le l$. This proves \cite[(13.5)]{YeChenRational2026} on a disc of radius
$\kappa_0 e$ with $\kappa_0$ independent of the desired error.
It also proves the single-band assertion whenever all contributing
heights on that band tend to zero. Nowhere did we need a finite
degree of a pulled-back component.

In particular the single-band conclusion of \cite[Corollary~13.5]{YeChenRational2026},
applies with $U_0=X\setminus H$ if all singular arrivals at values of $S_\infty(f)$ stay uniformly separated and $x_0$ stays a fixed distance
from $H\cup D$. Use zero cutoffs at the values of $S_\infty(f)$. No separation
of the intermediate marks from singular values that abscond is required.

\parthead{III}{The limit before a singular arrival}
\section{Rescaling a segment}\label{scale}
Consider an orbit ending in a singular arrival. Stop one step
earlier. The rescaled map to this point need not be injective,
but two points with the same image are related locally by an
affine map. Indeed a local inverse followed by a second branch
respects the constant limiting line field. A holomorphic
derivative respecting a fixed direction is real and hence
constant. Extending these local relations to the entire domain
is the main purpose of this part.

Use bases tending
to infinite depth. Write $S_x$ for the
centred source chart in units $\rho_N$, $\mathcal B$ for the
pointed kernel at zero of $S_x^{-1}U_N$, and $A$ for the target
chart at $x_0$ in units $h$. Suppose
\[
 S_x^*\mu\to\omega,\quad |\omega|=1\text{ constant on the plane},
 \qquad A^{-1}f^N S_x\to F\text{ nonconstant on }\mathcal B .
\]
In the first convergence use the coordinate on the ambient surface
also outside the levels. We need the following version of \cite[Propositions~14.6 and~14.7]{YeChenRational2026}. The statements concern the limit before
the final singular arrival, so $x_0$ is its input.

\begin{prop}[Limits of the segment before the last step]\label{class}

Keep the unit bounds of Section~\ref{widths}. Set $h_0=0$, or allow $h_0=1$
when $x$ is a fixed simple critical point of $f$ and $N\ge1$.
At some regular point $Z_*$ of $F$ require
\[
 |w_s(f^\ell S_x Z_*)|\ge\gamma u_s
 \quad(h_0<\ell\le N,\ m_s<\infty)
 \quad\text{on singular arrivals at }s.                              \tag{5}\label{eq:5}
\]
This test ignores the cutoff time, including at early steps.

\begin{itemize}
\item When $h=o(\rho_0)$ assume the early tests of (2) for
  $0\le j<N-h_0$. These data are impossible.
\item When $h=\rho_0$, take a simply connected domain $\Delta$ containing
  zero in the pointed kernel of $A^{-1}U_0$. On each compact subset
  $K\subset\Delta$ require eventually $f^j s\notin AK$ whenever
  $0\le j<m_s$ and the image exists, even for $j\ge N$. Let $C$ be
  the component of $F^{-1}\Delta$ in $\mathcal B$ through zero.
  Then $C$ is simply connected. The affine automorphisms of $C$
  preserving $F$ act transitively on every fibre in $C$, with real
  slopes. All local degrees are at most two. There are at most two
  branch values. Either $F(C)=\Delta$ or, for some $a\in\Delta$
  and a Riemann map $M\colon\Delta\to\mathbb D$ with $M(a)=0$,
  \[
      MF=\exp(-\Phi),\qquad \Phi\colon C\longrightarrow\{\Re v>0\}
                    \text{ conformally onto}.                        \tag{6}\label{eq:6}
  \]
\end{itemize}

\end{prop}
Here and below $\Delta$ is a proper plane domain. The first
conclusion prevents complete loss of size before the final step.
In the second conclusion the possible omission of a value will
matter when we try to lift the centre of the target disc.

\subsection{Propagating the test away from critical points}

First, the uniform shrinking in \cite[(14.13)]{YeChenRational2026} holds by Schwarz--Pick. In the
positive case fill any compact image loop in a Jordan disc compactly
contained in $\Delta$. In the small case use any sufficiently large
fixed disc in the scaled coordinates. Section~\ref{levels} gives the source
filling exactly as for (14.13). This proves simple connectivity
of $C$ (of $\mathcal B$ in the small case). In either case on small
discs about regular points of $F$ every prefix is eventually univalent.

For \cite[(14.14)]{YeChenRational2026} use $w_s f^\ell S_x/u_s$ on discs where the arrival is
singular and the output is near $s$. If these outputs tend to $s$
at a point, on any compact connected enlargement in the regular set
they stay inside $B_s$ and in the same type of component by (14.13).
The prefix omits $s$ there, since a preimage in this component would
be critical or absent. The univalent logarithmic derivative estimate
in (14.14) applies. Thus (5) propagates along finite disc chains
in the regular set. More precisely a failing sequence has output
tending to $s$ since units are bounded. Transport back to $Z_*$
to obtain the contradiction. This also proves uniformity on compact
subsets.

\begin{definition}[Time differences and local relations]
Fix a simply connected open subset $O$ of $\mathcal B$ on which
$F$ is univalent.

An affine relation of lag $j$ means $F_j=F T$ on a regular
patch with $T$ taking values in a regular patch of $F$, where
$F_j$ is a limit in target units of $f^{N-j}S_x$. A lag may
depend on the data. Positive means $1\le j\le N$ eventually.

We call $j$ the lag of the relation.
A real affine map here means $T(Z)=aZ+b$ with $a$ real and
nonzero and $b$ complex.
\end{definition}

Any holomorphic finite prefix limit on a patch extends throughout
$\mathcal B$. Small closed discs in the regular set of $F$ are
univalence discs for all actual prefixes eventually. Their physical
images shrink by Schwarz--Pick. Scale the output in the same
target coordinate wherever convergence is initially given.
One can then do so on every compact connected enlargement by
the uniform physical shrinkage. Distortion propagates bounds
on scaled derivatives along finite chains of regular discs,
integration bounds the functions, and the maximum principle
fills isolated critical points. This gives normality and the
claimed extension.

If a positive-lag limit agreed with $F$ on a disc, local inversion
at a regular point gives an identity return by time $j$ on a
fixed target disc. The field limit there is regular by transport
from the constant source limit. This contradicts (R). In
particular, for each fixed closed disc $K\Subset\mathcal B$ of
positive radius there is $\delta_K>0$ with
\[
            \sup_K [F_j,F]\ge\delta_K
\]
for all finite positive-lag limits, with chordal distance in
the scaled coordinate. Indeed minimise over all actual lags
first at each index, comparing to the actual full map. An error
tending to zero would give such agreement. For this comparison
define the distance as the distance to the point at infinity
for physical values outside the target chart. A minimising
sequence with vanishing error is necessarily inside the chart
on $K$. Actual inverse sections and field invariance show each
local relation is real affine, as in Section~\ref{scale}. This applies also at lag zero. Local power symmetries
imply degree at most two.

\subsection{Avoiding all singular values on one radius}\label{radial}
A different iterate may give the smallest distance to a singular
value at each point of a radius. A separate almost-everywhere
statement for each iterate would give no common lower bound.
The following integral deals with all the iterates together,
using the separation argument of \cite[Lemma~14.9]{YeChenRational2026}.

Assume for now there is a fixed $\sigma>0$ such that for all
positive-lag local relations $T(Z)=aZ+b$ within $O$,
\[
                        |a-1|+|b|\ge\sigma.                       \tag{D1}\label{eq:D1}
\]
Let $u\colon\mathbb D\to O$ be conformal onto. We need simultaneous
clearance along almost every radius. Consider the finite-cutoff
singular arrivals after time $h_0$. For
units tending to zero take all nonconstant finite limits $P$
of
\[
                  w_s f^\ell S_x u/u_s
\]
on compacta on the indicated singular components. Boundedness
of the ratio at one point implies physical approach to $s$,
hence one component on each compact connected enlargement.
Once there the ratio is zero-free by regularity of the full
map on compact subdiscs of this patch. The logarithmic derivative
bound from Koebe propagates the bounds and gives univalent
limits or nonzero constants. In particular all finite limits are
bounded away from zero on the half disc by (5) and propagation along regular disc chains. Units
bounded below have the same positive lower bound for the
limiting minimum along the entire radius. Indeed any limiting
physical distance below a fixed sufficiently small threshold
would put the arrival at $Z_*$ on that same component by physical
shrinkage. The threshold can be taken less than the clearance
at $Z_*$, independently of the fixed radius parameter.

For each singular value, equality $P(z)=Q(w)=v$ between distinct limits
gives a positive-lag relation between $u(z)$ and $u(w)$ in
one order. The earlier actual post-step prefix is lifted by the
inverse of the later one. Applying the remaining iterates gives
$F_{\ell'-\ell}=F T$, with $\ell<\ell'$. In that order its
slope is the ratio of
$D_P(z)=P'(z)/(v u'(z))$ to $D_Q(w)$. Thus among occurrences
of a value with $|u(z)|\le M$ and $2^k\le|D_P(z)|<2^{k+1}$
there is a bounded count independent of $k,v$, by packing the
position and scaled derivative simultaneously using (D1).
The family is countable by using rational complex values in
the open images and integer $M,k$.

Choose $0<\beta<1/2$ so all moduli on the half disc exceed
$2\beta$. On the sets
\[
 E_P=\{|u|\le M,\ |P|<\beta,\ |P'/P|\ge1\}
\]
distortion of $u$ and omission of zero by $P$ give
$c(1-|z|)^3\le|D_P|\le C(1-|z|)^{-2}$.
Consequently the sum of $\sqrt{1-|z|}$ over these occurrences
of each value is uniformly bounded, by geometric summation
over positive and negative $k$. For
\[
 H_M^2=\sum_{s,P}1_{E_P}
       \frac{|P'/P|^2}{(1+\log^+(\beta/|P|))^2}
\]
change variables using univalence and integrate in polar
coordinates. The integral of $H_M^2\sqrt{1-|z|}$ is bounded by
a constant times
$\int_0^\beta dr/(r(1+\log(\beta/r))^2)<\infty$.
Thus $\int_{1/2}^1 H_M(te^{i\theta})dt<\infty$ almost everywhere
by Cauchy--Schwarz. Almost every radius has $u$ bounded on it
by the univalent boundary limit theorem. Take an integer $M$
sufficient for that radius. Along it the derivative of
$\log(1+\log^+(\beta/|P|))$ is bounded by $1+H_M$, uniformly
over the family. This gives a common strictly positive lower
bound for all $|P|$ along that radius. A minimising sequence
of actual times at any fixed parameter has one of these limits,
a nonzero constant bounded away from zero, or does not approach
the singular value in the indicated units. This proves \cite[(14.22)]{YeChenRational2026} for
post-step tests, also for moving points converging to any
\emph{fixed} point on the radius. The lower bound is uniform in that
parameter after the limit of the sequence, which is the order needed next.

\section{Approaching the boundary of the limit domain}\label{continue}
\subsection{A test on almost every radius}\label{boundary}
The following argument will rule out continuation of a local
inverse across a genuine boundary of the rescaled source. A
radius with a short image tail gives an inverse disc. Many
different lengths of such tails give enough bands to invoke
Proposition~\ref{repetition}.

For a univalent plane function $g$ on the disc use \cite[Lemma~14.8]{YeChenRational2026}, a result about univalent functions alone. In particular
almost every radius has finite terminal value, and along a
sequence $t_m=1-2^{-m}$ with
$d_m=2^{-m}|g'(t_m e^{i\theta})|\to0$ its remaining image
has diameter at most $2C d_m$. A disc of radius $c d_m$
about the current image is covered univalently within a parameter
disc of radius $2^{-m}/4$. One quick verification is to use
$\log(g-y)$ for an omitted $y$. Its image has at most one
representative modulo $2\pi i$ and has real range
$O(1+\log(1/(1-r)))$ on $r\mathbb D$ by growth and the lower
distance bound from Koebe. Thus its derivative squared is
integrable with weight $\sqrt{1-|z|}$. Along almost every
radius its derivative is absolutely integrable by
Cauchy--Schwarz, giving finite radial limits and an integrable
majorant for its real part. This proves also
$\fint\log|g^*-y|=\log|g(0)-y|$. Distortion on dyadic pieces
now gives $d_m=O_\theta(2^{-m/4})$ by the weighted integral
on the radius and boundedness of $g-y$ there. Choose successive
indices maximising $2^{m/8}d_m$ on tails and sum the distortion
bounds. The disc inclusion is Koebe. Nontangential limits used
below follow also by the classical Fatou theorem for univalent
functions.

Put $z_t=u(te^{i\theta})$, $g=Fu$. Under (D1) almost no
direction can satisfy the three simultaneous conditions
\[
 z_t\to y_0\in\partial\mathcal B\cap\mathbb C,\qquad
 F(z_t)\to v\in\mathbb C,\qquad
 \liminf_{t\uparrow1}R_{\mathcal B}(z_t)|F'(z_t)|=0.
\]
In the positive-scale case also require a disc $W'$ about $v$
and a lag $j_0\ge0$ with $AW'\subset U_{j_0}$ and
$f^{j_0}AW'\subset AK'$ for a compact $K'\Subset\Delta$,
eventually.

\paragraph{Deleting an initial quadratic step.}
Before applying the repetition argument, we explain the allowance
$h_0=1$. For a point $Z_n$ of the rescaled domain approaching
a fixed point on the chosen radius, put $z=S_xZ_n$.

First compute the shortened width in the unshifted
levels. In \cite[(14.27)]{YeChenRational2026} the divisor is
\[
   \frac{R_{U_N}(z)|f'(z)|}{R_{U_{N-1}}(fz)},\qquad z=S_x Z_n .
\]
Near a finite boundary limit in the scaled source, $d(z,x)\asymp
\rho_N$ and the distance to $\partial U_N$ is $O(\rho_N)$. A
shortest segment to that boundary is in the fixed power coordinate,
with derivative $O(|f'(z)|)$ along it. Its endpoint maps to
$\partial U_{N-1}$. Thickness bounds the divisor below, uniformly
along this approach. Shifting the shortened levels only decreases
the new width. This proves the required (14.27). The extraction of
a near-identity relation on a radial tail uses just the repetition
statement of Section~\ref{repeat}.

Indeed choose a direction satisfying the preceding almost
everywhere conclusions. For each fixed $t$ near one approximate
$z_t$ by points $Z_n$ whose physical images belong to $J_\infty(f)$,
possible by local field convergence. Section~\ref{radial} gives the late clearance.
Use $U_{j_0}$ as base in the positive case and the unchanged
base in the small case, deleting the first arrow when $h_0=1$.
The early bounds, with cutoffs decreased by $j_0$ down to zero
in the positive case, hold exactly as in Section~\ref{scale}. In the positive case an image $f^i s$ in $AW'$
at $i<m_s-j_0$ would have a further defined image in $AK'$
before the original cutoff. This uses all early times even
beyond the length of the history. The radius at the final point divided
by $h$ has a fixed positive lower bound. The upper bound
on the new width $w'$ is
\[
               \lim w'/h\le C_\theta
                       R_{\mathcal B}(z_t)|F'(z_t)|.
\]
This follows before deletion from convergence of the radii
in Section~\ref{levels} and differentiation. Deletion divides by a step ratio
bounded below by the local quadratic estimate just proved.
The shift can only decrease the shortened initial radius.
All constants are independent of the fixed $t$ sufficiently
near one.

Take $K_0$ so large that $\kappa_0K_0>8(C+1)$ and an error
tolerance $\xi>0$ sufficiently small. Fix more than the bounded
number of exceptional bands of Section~\ref{repeat} of the good dyadic indices
for $g$, with $d_m$ successively smaller by factors exceeding
four and $2K_0d_m$ below the common lower radius bound. Only
now take $t$ beyond all of them with $Aw'/h<\min_m K_0d_m$
in the limit of the sequence, where in this inequality $A$ denotes the
width factor of Section~\ref{repeat}. The liminf assumption allows this.
At each late index choose dyadic tops in
$[hK_0d_m,2hK_0d_m)$. These are distinct complete bands.
One yields a returning inverse of positive lag $j$, with the
same $m$ after ultrafilter selection. In terminal coordinates
this inverse $J_n$ differs from identity by $O(\xi K_0d_m)$
with derivative error $O(\xi/\kappa_0)$ on its inner disc.
The identity $F_{j,n}=J_n F_n$ initially at $Z_n$ continues
to $z_t$ and along the radial path back to $u(t_m e^{i\theta})$,
by the tail diameter bound and compact convergence. Thus the
limit gives a local relation by inverting $g$ on the disc of
radius $cd_m$. In the disc parameter its displacement at
$t_m e^{i\theta}$ is $O(K_0\xi 2^{-m})$ with derivative error
$O(K_0\xi)$, by distortion. Conjugating by $u$ retains the
derivative bound and gives displacement
$O(K_0\xi 2^{-m}|u'|)$. Along the radius $|u|$ and $2^{-m}|u'|$
are bounded. Thus this affine relation violates (D1), with
$\xi$ chosen before the finite list and $t$. This proves the
boundary test.

\subsection{Extending one affine relation}\label{continuation}

Put $C=\mathcal B$ in the smaller-scale case. In either case
$C$ is simply connected by Section~\ref{levels} and the image-loop argument
in Section~\ref{scale}. In particular an arbitrary
Jordan loop with image in a compact subset of the simply
connected $\Delta$ can be handled by first surrounding that
compact set by a Jordan domain relatively compact in $\Delta$.
The filled physical source is in $U_N$ eventually. On the fixed
bounded interior of the rescaled loop, compact subsets have
positive distance to the scaled complement. They thus belong to
the kernel. The same filling applies with any terminal disc
compactly contained in the target level in scaled units.

Given a relation $F_j=F T$ on two patches in $C$, set
$H=F_j T^{-1}$ on $TC$. If $TC$ meets $\mathcal B^c$, take a
path in $TC$ from the known image patch to this complement,
avoiding the critical set of $H$. Such a choice is possible because
the complement has no isolated points by Section~\ref{levels}, whereas that
critical set is discrete. Stop at the first exit $y_0$ from
$\mathcal B$. Along the approaching path we have $H=F$ by
continuation. In the positive case $F_j$ is regular at $T^{-1}y_0$.
Inverting the actual $F_{j,n}$ on a disc $W'$ at $H(y_0)$ with
images in a fixed relatively compact patch of $C$ gives exactly
the extra condition of Section~\ref{boundary} with $j_0=j$. Indeed after applying
the remaining $j$ steps the images lie in a compact subset of
$\Delta$ in the scaled units.

Choose a small disc $V$ about $y_0$ on whose enlargement $H$
is univalent and, in the positive case, $H(\overline V)\subset W'$.
Let $O$ be the component of $V\cap\mathcal B$ containing the tail.
It is simply connected by the filling assertion just proved,
and $F=H$ there. On $O$ we have (D1). In fact for a near-identity
affine relation $F_i=F T_1$ in $O$, $H T_1$ is defined throughout
$V$, so $F_i=H T_1$ on $O$. On any fixed closed subdisc the
separation $\delta_K$ from Section~\ref{radial} therefore bounds the distance of
$T_1$ from the identity below. Now choose $u\colon\mathbb D\to O$
with $u(0)$ within one eighth the radius of $V$ from $y_0$.
The logarithmic mean identity in Section~\ref{boundary} gives a positive measure of
directions with limits within half that radius of $y_0$.
They land on $\partial\mathcal B$, with $F'$ bounded and
$R_{\mathcal B}\to0$. This contradicts Section~\ref{boundary}. It proves
\[
               TC\subset\mathcal B,\qquad F_j=F T\text{ on }C .
\]
For lag zero $TC\subset C$ by connectedness, and the inverse
relation gives equality. For positive lag, separation on one
fixed subdisc of $C$ now gives (D1) simultaneously on all
univalence patches in $C$.

\subsection{The group of symmetries}

The real-slope affine automorphisms preserving $F$ on $C$ form
a discrete group $\Gamma$, transitive on regular fibres by local
inversion. An element close enough to identity must be the
identity by a fixed univalence disc. The action is properly
discontinuous since an element taking a point of a compact set
back to that compact set has slope bounded above and away from
zero by the covering radius formula, and bounded intercept.
Approximating any common value by regular values and using local
mapping degree and proper discontinuity gives transitivity on
every fibre. The local symmetry about a branch point is a
half-turn, and fixed points of half-turns are branch points.

For completeness, if a slope of modulus different from one
occurs then no translation can occur, by conjugating to smaller
translations. Commutators are translations, so the group fixes
one common centre outside $C$ and has no half-turn, since a
holomorphic involution of the disc has a fixed point. The
logarithms of slope moduli form a discrete subgroup of the real
line with trivial kernel. Otherwise the group consists of
translations and possibly half-turns. In disc coordinates the
nontrivial translations have no interior fixed point. The
centraliser of any one of them in disc automorphisms is a
one-parameter group, by placing its fixed point or points at
infinity or zero and infinity in a half-plane. Hence the
translation subgroup is cyclic if nontrivial. An involution
conjugating a generator to its inverse rules out a parabolic
generator, since it would have to fix the unique boundary fixed
point. The group is thus trivial, of order two, infinite cyclic
or infinite dihedral. There are at most two conjugacy classes of
half-turns and hence at most two branch values.

\subsection{The image and its possible omitted value}

For a conformal map $\psi\colon\mathbb D\to C$, except at most two
boundary points there are adjoining sectors on which $F\psi$
is univalent. For a cyclic group take a short interval in a
translation coordinate, or radii varying by less than the
dilation ratio in a dilation coordinate. For the dihedral group
also keep to one side of the imaginary axis in the half-plane,
since the additional involution has form $z\mapsto-c/z$, $c>0$.
Use transitivity on fibres. Parametrise such a sector by
$\upsilon\colon\mathbb D\to\text{sector}$ and put $u=\psi\upsilon$.
Conformal reflection at the outer arc preserves angular null sets
on compact subarcs and preserves nontangential approach. For
almost every corresponding angle $z_t=u(te^{i\theta})$ tends to
a finite point of $\partial C$, $g=F u$ has a finite limit there
in the parameter, and
\[
 R_C(z_t)|F'(z_t)|=
 \frac{1-|\upsilon(te^{i\theta})|^2}{|\upsilon'(te^{i\theta})|}
       |g'(te^{i\theta})|\lesssim_\theta (1-t)|g'(te^{i\theta})|.
\]
The right side tends to zero along the sequence of Section~\ref{boundary}.
When $C=\mathcal B$ in the smaller-scale case this contradicts
Section~\ref{boundary} outright.

In the positive case if the limit of $F$ is interior to $\Delta$,
the limit of $z_t$ must be on $\partial\mathcal B$ by connectedness
of the local inverse image neighbourhood. The terminal inclusion
of Section~\ref{boundary} holds with lag zero. Also $R_{\mathcal B}(z_t)\lesssim R_C(z_t)$
there, since $F$ maps $\mathcal B$ into the pointed target kernel
and Schwarz--Pick gives a ball of fixed hyperbolic radius at $z_t$
mapping into $\Delta$. Thus Section~\ref{boundary} excludes interior limits on a
set of positive angular measure. For every conformal identification
$M$ of $\Delta$ with the disc, $MF\psi$ is inner. Indeed the
bounded function has nontangential boundary values almost
everywhere, and an interior value would imply the excluded
interior limit under $M^{-1}$.

If $a\in\Delta$ is omitted, let $M(a)=0$ and put
$\Phi=-\log(MF)$ on $C$. The Cayley transform of $\Phi\psi$
is inner, since near each unimodular boundary limit a logarithm
is available and differs from the chosen one by a fixed multiple
of $2\pi i$ on a radial tail. An inner function has dense image
in the disc by applying the harmonic mean property to its
log modulus after moving the centre of any omitted disc to zero.
Thus $\Phi(C)$ is open dense in the right half-plane. The
homomorphism $\Gamma\to\mathbb Z$ given by
$(\Phi T-\Phi)/(2\pi i)$ is surjective by considering two
points of that image differing by $2\pi i$ and using transitivity.
Of the four possible groups only the infinite cyclic group has
such a homomorphism, and the homomorphism is then injective.
Transitivity makes $\Phi$ univalent. A univalent inner function
is an automorphism by the area and boundary coefficient argument
in Section~\ref{pole} after centring. Thus $\Phi$ is conformal onto the right
half-plane. This proves the full alternative (6), including the absence of branching in the omission
case.

This completes the argument for Proposition~\ref{class}.
We make no use of the bound for rational maps in \cite[Section~15.4]{YeChenRational2026}.

\parthead{IV}{The last step and the first visits}
\section{A component above a singular value}\label{last}
The singular value belongs to a fixed finite set. The component
over it can change with every member of the sequence. Keeping the
entire component lets us use its rotations or translations even
when its degree tends to infinity.

Take a level $V$ at depth tending to infinity and a fixed
$q\in S_\infty(f)\cap J_\infty(f)$, and put $r=R_V(q)>0$. Fix $a_*>0$
small enough for all the discs $|w_q|<4a_* r$ to be in $V$, with
radius comparable to $r$ there. Suppose $L=N+1$ and the last
step of an orbit from $x$ is a singular arrival at $q$ with
\[
      |w_q(f^L x)|\le a r,\qquad 0<a<\alpha<a_* .
\]
Write $U_i=f^{-(i+1)}V$ and $x_0=f^N x$. Give the singular values cutoffs
$m_s$ in the levels of $V$ with $R_{f^{-m_s}V}(s)\le C u_s$ when
finite. Assume for now that there is no singular arrival from
$s$ at $q$ in $|w_q|<\alpha r$ at any time $1\le k<m_s$.
Only defined segments count. Work with cutoffs $(m_s-1)^+$ in
$U_i$. If $m_s=0$ their bound follows by nesting.

Let $\Omega$ be the component through $x_0$ over $|w_q|<\alpha r$.
Then $R_\Omega(x_0)\asymp \rho_0$. Indeed the image of a small
fixed hyperbolic ball at $x_0$ in $U_0$ stays in this disc by
Schwarz--Pick and the margin $\alpha-a$. The reverse bound follows
by inclusion. In particular the early tests of (2) hold. An early
image $f^j s$ in $\Omega$ would give a forbidden arrival at
$k=j+1<m_s$. This also excludes early images on every compact
subset of the rescaled component limit below.

Set $A$ equal to the chart at $x_0$ in units $\rho_0$. There are
two models for the component, after passage to limits.

\begin{enumerate}
\item In a power component take $\phi\colon\mathbb D\to\Omega$ conformal
   onto with $w_q f\phi(u)=\alpha r u^d$, $d\ge2$. If the mark
   $\phi^{-1}x_0$ stays away from the unit circle, then
   $A^{-1}\phi\to Y$ univalent on $\mathbb D$. The degree can
   be fixed or tend to infinity.
\item For a mark $e^{-l+i\theta}$ with $l\to0$, take $Q(v)=
   \phi(\exp(lv+i\theta))$ on the left half-plane $H_-$, with
   $T=dl$. On a universal component take $Q(v)=\phi(Tv+i\theta)$
   where $w_q f\phi(\zeta)=\alpha r e^\zeta$ and $Q(-1)=x_0$.
   In both cases $T\ge\log(\alpha/a)>0$, $Q$ is univalent on each
   compact subdisc eventually, and $A^{-1}Q\to Y$ univalent on
   $H_-$. These normalisations follow from the covering radius
   formulae $R_{\mathbb D}(u)=1-|u|^2$, $R_{H_-}(v)=-2\Re v$ and
   $R_\Omega(x_0)\asymp\rho_0$. The post-step modulus in units
   $\alpha r$ is $e^{T\Re v}$.
\end{enumerate}

In either case the image $\Delta$ of $Y$ contains zero and satisfies
the compact inclusions in Section~\ref{scale}, by local inversion. We only
need this inclusion, without equality with the full level kernel.
Use the positive conclusion of Section~\ref{scale} with this $\Delta$. Put
$G=Y^{-1}F$ on $C$.

Indeed the maps on compact subsets of either model shrink
physically, since their images stay in a bounded hyperbolic ball
about the input. Their derivatives in normalised units at the
marked parameter are bounded above and away from zero. For
$N=0$ the preceding map is the identity with the indicated change
of units and requires no positive-lag tests.

\begin{prop}[Two alternatives for the final component]\label{alternatives}

Either the components are quadratic, $G$ takes
the value zero and every zero is regular, or $F$ is regular on
$C$ and the following holds. For arbitrarily large fixed $R$
there are closed discs of radius $R$ with centres at distance at
most $4R$ from the origin inside $C$. On each such disc eventually
the actual length $L$ gives a singular arrival on the same
component with $|w_q|\le a' r$, for any preassigned $a'>0$
(choose the discs sufficiently far in).

\end{prop}
\begin{proof}

To prove this, the symmetries of the last step in the disc model
are rotations by multiples of $2\pi/d$. In the half-plane they
include translations by multiples of $2\pi i/T$. Even a growing integer multiple causing a bounded shift gives an exact equality of the last images in the exponential parametrisation. Use their limits,
including all rotations or all imaginary translations if the
corresponding denominator tends to infinity. For any such limit
$P$ and two points of $C$ with $G(z')=PG(z)$, with $z'$ regular,
the germ at $z$ given by
\[
                     G^{-1}_{z'} P G
\]
is real affine of nonzero slope. Indeed on a regular subpatch
lift the prefixes into the model coordinates near both points by
local inversion of the normalised embeddings above. Use the actual
symmetries tending to $P$ and the actual inverse of the second
prefix. Their composition preserves the source field because the
two full length $L$ images coincide. The limiting field is constant,
hence the limiting derivative is real and constant. Continue to
$z$ by the identity theorem. This shows in particular that a branch
value cannot be moved to a regular value. When a branch exists
there is no omitted value by (6).

We record a detail for an omitted value. Write (6) in model
coordinates and put $Z=\Phi^{-1}$ on the right half-plane. Then
$Z(v+2\pi i)$ is an affine function of $Z(v)$ by the fibre group
or by local inversion. Its slope is one, since
$Z'(v+2\pi i)/Z'(v)\to1$ by distortion as $\Re v\to\infty$.
Its translation part $b$ is nonzero. Integration over the period
gives $Z'(v)\to b/(2\pi i)$ uniformly at large depth. Thus for
real $t\to\infty$,
\[
       Z(tv)/t\longrightarrow b v/(2\pi i)
                \quad\text{locally on }\Re v>0 .                     \tag{7}\label{eq:7}
\]
In particular $Z(t)$ is unbounded. If $P$ takes the omitted
value to an attained value, the latter is regular by (6). Invert
near it and use the real affine relation on the connected deep
half-plane in the $Z$ parameter. This would send $Z(t)$ into a
bounded patch by one nonconstant affine map, a contradiction.
Consequently every symmetry fixes the omitted value.

In the half-plane model the symmetries have infinite orbits.
There are no branch values or omissions. The unbranched quotient
$C/\Gamma\to H_-$ is conformal and bijective by transitivity.
The group acts freely and properly discontinuously, so $G$ is
univalent onto the simply connected half-plane. For the inverse
of $G$ a fixed nonzero imaginary translation again lifts to a
real affine map. The proof of (7) applies with signs changed.
After division by $t$ the limiting inverse is linear with nonzero slope. A disc with radius half the modulus of this slope fits in the limiting image of the indicated disc after scaling. The images of $|v+t|<3t/4$ therefore contain discs as in the second
alternative, on which the last-step modulus is small by the lower
bound on $T$. Use compact subdiscs and local inversion to pass
back to the actual maps for each fixed $t$.

In the disc model the only possible omission is zero. If omitted,
(7) gives the same discs, using $|G|\to0$ at large depth and
$d\ge2$. If zero is attained and $d$ stays fixed, the normalised
full limit is $G^d$, up to target scaling. Its local power symmetries
on regular subpatches preserve the constant field. Thus its local
degree at any zero is at most two, which gives the first alternative.
If $d\to\infty$ and $G$ has a zero of order $e$, use a power
coordinate at this zero to lift an arbitrary limiting rotation
by angle $\theta$. Its lift fixing the zero has derivative
$e^{i\theta/e}$ there. It must be real by the affine germ argument
on a regular subpatch and continuation, a contradiction. This
proves the dichotomy.

\end{proof}

\section{An angular singularity at a quadratic value}\label{quadratic}
If a map behaves like $u\mapsto u^2$ near the last preimage,
a constant line field in the $u$-plane gives a field whose
coefficient in the image turns once on going around zero. This
is the only kind of nonregular limit needed below.
\begin{definition}[Quadratic inverse parametrisations]\label{quaddef}

Fix a Lebesgue point $x_*$ of the unit field. For a value $p\in J_\infty(f)\cap S_\infty(f)$ a quadratic parametrisation in units $s\to0$ consists of a quadratic
component over $B_p$, a time $L\ge1$, and a univalent map $I$ on
$|u|<1/B$ for a uniform $B\ge8$ satisfying
\[
 f^{L-1} I(u)=\phi(u),\qquad w_p f\phi(u)=s u^2,\qquad
                     d(I(0),x_*)\le B|I'(0)| .                       \tag{8}\label{eq:8}
\]
Here $\phi$ is the normalised power parametrisation, so the
derivative of $I$ is in parameter units. For a quadratic parametrisation with controlled earlier arrivals also
require on the orbit of $I(0)$
\[
        |w_v(f^\ell I(0))|\ge u_v/B\quad(1\le\ell<L)
             \quad\text{on every singular arrival at a finite-cutoff }v .
 \tag{9}\label{eq:9}
\]
Comparable changes of $s$ just change the constant. The component
and time can vary.

\end{definition}
\begin{definition}[Angular singularity]
A limiting field has an angular singularity at zero if it has
the form (10) below with $\tau$ continuous and unimodular,
and the field is regular away from zero. At any other point
we translate the coordinate first. The singularity is pure
when $\tau$ is constant.
\end{definition}

A quadratic parametrisation gives on a uniform disc at zero in $w_p/s$ a field
limit of the form
\[
                        \frac{z}{|z|}\tau(z),                         \tag{10}\label{eq:10}
\]
with $\tau$ continuous unimodular, regular field off zero. Indeed,
$I$ omits three fixed periodic points on cycles avoiding $p$, for
large indices. Its image shrinks on compacta. Otherwise a
nonconstant limit covers a neighbourhood of a limiting Julia point
eventually and the time $L$ images of that neighbourhood shrink to
$p$. If $L$ is unbounded use a preperiodic point on a backward orbit
of a cycle missing $p$, or normality of all prefixes omitting that
cycle. For bounded $L$ the neighbourhood is in the domain of that
fixed iterate and openness suffices. Normality of $I$ follows from
the same omitted points. The maps normalised in scale $|I'(0)|$
thus have a univalent limit on the parameter disc. Invariance and
the Lebesgue point give a regular field in $u$, even by $u\mapsto-u$.
Pushing through $u^2$ gives (10). Boundedness permits ignoring
arbitrarily small discs about the branch. The phase $\tau$ has a
uniform modulus of continuity at zero by univalent distortion in
the $u$ disc. This proof also gives a uniform disc and modulus if
the scale is changed by bounded factors.

If such parametrisations exist with uniform constants for every scale in
$[s_-,s_+]$, the field in units $s$ for $s_-\le s=o(s_+)$ has the
pure angular limit $\omega z/|z|$ on plane compacta. Indeed consider
$ks$ for each fixed integer $k$ and let $k$ tend to infinity after
taking the limit of the sequence, as in \cite[Lemma~14.3]{YeChenRational2026}. The phases at zero
agree on overlaps by continuity. We use also the fact that angular
singularities for one sequence of charts form a countable set,
since (10) precludes any other singularity in its punctured disc.
They are preserved by changes of coordinates converging locally
univalently, by the argument of \cite[Lemma~14.4]{YeChenRational2026}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=stealth,scale=1.05]
\draw[ink] (0,0) circle(1.65);
\foreach \x in {-1.2,-.6,0,.6,1.2} \foreach \y in {-1.2,-.6,0,.6,1.2}
{\pgfmathparse{\x*\x+\y*\y<2.2?1:0}
\ifnum\pgfmathresult=1\relax
\draw[sea,thick] (\x-.19,\y)--(\x+.19,\y);
\fi}
\draw[->,ink] (2,0)--(4.55,0) node[midway,above] {$u\mapsto u^2$};
\begin{scope}[shift={(6.55,0)}]
\draw[ink] (0,0) circle(1.65);
\foreach \radius/\step in {.54/45,1.02/30,1.45/20}
{\foreach \a in {0,\step,...,359}
 {\draw[sea,thick] (\a:\radius) ++({\a/2}:.15) -- ++({180+\a/2}:.30);}}
\fill[rust] (0,0) circle(1.5pt);
\end{scope}
\end{tikzpicture}
\caption{The horizontal field and its image under squaring.
At argument $\theta$ the new direction has angle $\theta/2$
modulo $\pi$, so the coefficient is $z/|z|$.}
\end{figure}
\subsection{First application of the alternatives}

In Section~\ref{last} assume $d(x,x_*)\le C_0\rho_N$ and that all earlier
singular arrivals at finite-cutoff singular values satisfy the clearance in
(5) on the marked orbit. The early and late bounds give (3) for
the segment before the final step. In units $w_N$ at its last point the limit
is nonconstant with derivative of modulus one at zero. This includes
$N=0$ by direct normalisation. The source field tends to a unit
constant by differentiation. Section~\ref{scale} excludes $w_N=o(\rho_0)$.
Consequently Section~\ref{last} applies in units $\rho_0$. In its first
alternative invert the actual normalised map up to that step near a
regular zero of $G$ to lift the power parameter over a fixed disc
about zero. Rescaling the power parameter by $1/\sqrt\alpha$ changes $\alpha r u^2$ to $r u^2$. The inverse has derivative comparable to $\rho_N$ in
physical units and centre within $O(\rho_N)$ of $x_*$. The
propagation of (5) in Section~\ref{scale} at this regular zero gives (9).
This is a quadratic parametrisation satisfying (9) at $q$ in units $r$. The second alternative
supplies the large discs in the $S_x$ chart.

\section{Joining two orbit segments}\label{join}
We now know something about the field at the first singular
value. We use it to analyse the next singular arrival. There
is no density hypothesis at the first value. Instead the
preceding quadratic map will give a branch point in the
rescaled source.

Suppose the final arrival of Section~\ref{last} is at time $M\ge1$ from
a value $p\in S_\infty(f)\cap J_\infty(f)$. Write
\[
  s=R_{f^{-M}V}(p),\qquad y=f^{M-1}p,\qquad
  w=s|(f^{M-1})'(p)|,\qquad \rho_0=R_{f^{-1}V}(y).
\]
All singular arrivals at values of $S_\infty(f)$ at times $1,\ldots,M-1$
are to satisfy clearance by a fixed multiple of their units.
Retain the early exclusions of Section~\ref{last}. Assume one of the two
following hypotheses.

\begin{enumerate}
\item There is a quadratic parametrisation satisfying (9) at $p$ in units $s$ with the current
   clearance units and $u_p=O(s)$.
\item In units $s$ at $p$ the field has the pure angular limit on the
   plane and $p$ has at least one simple critical preimage in $W$.
\end{enumerate}

Then the final component is quadratic, the limiting landing in units
$r$ is nonzero and is an angular singularity. In the first case
there is also a quadratic parametrisation satisfying (9) at $q$ in units $r$ with the same
clearance units.

To see this, (2) holds for the $M-1$ steps from $p$ to $y$.
In units $w$ at $y$ these steps in source units $s$ have a univalent
limit near zero. This includes the empty suffix. Prepend the actual
parametrisation of length $L$ in case 1. In case 2 prepend one step from a
fixed simple critical preimage $c$, so $L=1$ and $I$ in (8) is
just the local quadratic parametrisation at $c$. Put $x=I(0)$,
$N=L+M-1$, $\rho=R_{f^{-(L+M)}V}(x)$. We have
\[
                        \rho\asymp |I'(0)|.
\]
The lower bound follows by mapping a fixed subdisc by $I$ into
the indicated level. For the upper bound use Schwarz--Pick for
$f^{L-1}$ and
\[
       R_{f^{-(M+1)}V}(\phi(0))\asymp|\phi'(0)|.
\]
For the latter, a small fixed hyperbolic ball at $\phi(0)$ maps
to the disc of radius $c_1 s$ at $p$ by Schwarz--Pick. Its component
in the preimage of that disc has conformal radius
$\sqrt{c_1}|\phi'(0)|$. Use also the reverse inclusion for this
component. These estimates are uniform for varying quadratic
components. The source field is constant in the limit by (8) in
case 1. In case 2 this follows from the fixed local quadratic
power and the pure angular limit at $p$, since $\rho\asymp\sqrt s$.

In the chart at $y$ in units $w$ the map up to the last step has a
nonconstant limit with local degree two at the origin. Near zero
this follows by composing the inverse of the rescaled $I$, squaring
and then applying the univalent suffix. On compact parts of the
source kernel Schwarz--Pick for the first $L$ steps and (3) for
the suffix bound the maps, giving the full limit. At a fixed small nonzero regular point of this product we verify (5).
Along the initial inverse patch all prefixes through $L-1$ are
univalent. At $p$ a fixed small patch in $s$ units is a univalence
patch for the remaining segment. A failure of (5) on either
patch would imply approach to the singular value, since the
units are bounded. Physical shrinkage then places the whole
smaller patch on the same type of sheet, and the logarithmic
derivative bound propagates the failure to the centre. The step into $p$ in case 1 has output
distance comparable to $s$, sufficient since $u_p=O(s)$. In case 2
use $h_0=1$, including when the terminal scale is positive.

Section~\ref{scale} excludes $w=o(\rho_0)$. The marked branch at zero now
excludes the second alternative of Section~\ref{last}. In the quadratic
case the point $G(0)$ cannot be zero, as every zero is regular.
The univalent suffix transfers (10) at $p$ to $y$ in units
$\rho_0$, and the last step is regular in the limiting model
there, transferring (10) to the nonzero landing. In case 1, inversion
at a regular zero of $G$ gives a quadratic parametrisation satisfying (9) by the same
argument as in Section~\ref{quadratic}. This proves the concatenation assertion.

\section{Which singular values must be approached?}\label{access}
There is one case where the preceding argument cannot begin.
All accumulation points of the orbit may belong to $D$, the
union of the orbits of the singular values that abscond.
We first exclude a field on this part of $J_\infty(f)$.

\subsection{A map skipping the interior part of each finite segment}
The finite collection of target discs with power and logarithmic
components is also motivated by work on escaping dynamics of
Yiming Zhang reported by Lasse Rempe in personal communication.
We give the argument directly. It requires no claim about the
precise scope of that work.

\begin{lemma}\label{term}
An invariant field supported on $J_\infty(f)$ vanishes almost
everywhere on $\{z\in J_\infty(f)\colon\operatorname{dist}(f^nz,D)\to0\}$.
\end{lemma}
\begin{proof}

Temporarily restrict $D$ to the segments ending on $\partial W$ and put $B=D\cap\partial W$.
Suppose each $a\in D\cap W$ has a finite forward segment in $D$ ending
at some $b(a)\in B$. Denote the time of first such landing by $l(a)$,
and take $l(b)=0$, $b(b)=b$ for $b\in B$. Discard the orbits that end in $X\setminus\overline W$.
No orbit in the survivor set can accumulate on a point of
one of these discarded orbits, by continuity up to the
first point outside $W$. If $B$ is empty there is no case left to consider.

Assume only that each $a\in D$ has a neighbourhood containing no
singular value of $f$ other than possibly $a$. In particular $D$ need
not be isolated in the postsingular set. For each $b\in B$ take a small
coordinate disc $V_b$ about $b$. For each $a$ take the local power
neighbourhood $V_a$ over $V_{b(a)}$ by $f^{l(a)}$ through $a$. More
precisely choose the target discs small enough that the following
conditions hold simultaneously.

\begin{itemize}
\item The $V_a$ are disjoint and each contains at most the one indicated
  singular value of $f$.
\item For $a\in D\cap W$ the map $f^{l(a)}\colon V_a\to V_{b(a)}$ is a proper
  power map with a unique preimage of the centre. All its intermediate
  iterates of orders less than $l(a)$ stay in $W$.
\end{itemize}

Existence follows from local power coordinates on the finitely many
segments. Define an induced map
\[
     \Omega=\bigcup_{a\in D} f^{-1}(V_a),\qquad
     G|_{f^{-1}(V_a)}=f^{1+l(a)} .
\]
Then $\Omega\subset W\subset X\setminus B$. On each component of
$\Omega$ the new map is a power map to a full $V_b$ or a universal
covering of $V_b\setminus\{b\}$. Indeed the first step has these models
by the one-step argument of Lemma~\ref{components}. A power map followed by a
power map multiplies the local degrees and a universal covering
followed by a punctured power map is still universal. These statements
are independent of the choice of centred disc coordinates, which
differ by rotations. Also $G^*\mu=\mu$ on $\Omega$.

An orbit in the survivor set approaching $D$ eventually stays in
$\bigcup V_a$. The orbit under $G$ starting there advances between one
and $1+\max l(a)$ steps at a time. After the first such step every
selected point lies in $\bigcup_{b\in B}V_b$, so its distance to $B$
tends to zero. Conversely a proof excluding a field on this escaping
set for $G$ therefore excludes a field on the set in the lemma. To pass a positive
area set to a tail use a common starting time on a positive-area
subset and a regular local inverse patch. This preserves positive area
and the almost everywhere invariance equation.

Do not cut the source components at the boundary of a coordinate
neighbourhood. This could destroy the covering property. In genus
zero all the components omit another fixed point of $W$ whose
image misses the small neighbourhoods, chosen before fixing their
size. Identify the target discs with $\mathbb D$ by coordinates
$\chi_b$ at $b$.
\paragraph{A bound independent of the degree.}

In the target use $v=\log\chi_b$ on the left half-plane, and write
$t=-\Re v$. The inverse parametrisations of a component $U$ are
\[
            p(v)=\phi(v)\quad\text{or}\quad p(v)=\phi(e^{v/d})
\]
with the choices of deck transformation understood. Whenever the
input to $G$ lies in a sufficiently small fixed coordinate neighbourhood
of $b'\in B$, the local logarithm of its coordinate satisfies
\[
       \left|\frac{d}{dv}\log\chi_{b'}(p(v))\right|
                         \le C/t .                                      \tag{T6}\label{eq:T6}
\]
The constant is independent of the component and its degree.
In genus zero send an omitted point different from $b'$ to infinity
and $b'$ to zero. Koebe's quarter theorem for the univalent
parametrisation omitting zero gives the estimate $4/t$ in the universal
case and
\[
    \frac{4e^{-t/d}}{d(1-e^{-t/d})}\le \frac4t
\]
in the disc case. The fixed local coordinate changes only the constant.
In positive genus lift the embedding to the plane or disc, choosing
the local lift of its value near a fixed lift of $b'$. The lifted
embedding omits this lift of $b'$, so the same argument applies.
There are only finitely many local coordinate choices.

The same Koebe bound applied to a centred conformal parametrisation
$\psi\colon\mathbb D\to U$ gives
\[
     |(\log\chi_{b'}\psi)'(u)|\le C/(1-|u|)                             \tag{T7}\label{eq:T7}
\]
while its image stays in the prescribed neighbourhood. If the centre
tends to $b'$, this includes each fixed compact subdisc eventually,
by integrating (T7) along radii up to a hypothetical first exit.

\paragraph{Lifting compact subsets.}

Suppose the claim fails. By passing forward a fixed number of steps
on a positive-area subset and then using Egorov and inner regularity,
take a positive-area compact set $E$ in a single source coordinate on
which $|\mu|=1$ and the escape is uniform. All $z_i=G^i(y)$ for
$y\in E$ lie in the small coordinate neighbourhoods of points
$b_i\in B$, with
\[
          t_i=-\log|\chi_{b_i}(z_i)|\ge T,\qquad
          \inf_{y\in E} t_i\longrightarrow\infty .
\]
Choose $T$ large enough that $2C/T<1/2$ and that a change of at most
one in a logarithmic coordinate from any of these marks stays inside
the neighbourhood where (T6) holds. All visits are regular because
a critical point maps to a puncture, which is outside $\Omega$.

At time $m$ take the source component $U$ of $G$ containing $z_m$ and
a centred parametrisation $\psi$ there. For every fixed $0<s<1$ the
map $\psi$ on $s\mathbb D$ can be lifted through all $m$ earlier steps
along the prescribed orbit, for large $m$ uniformly in $y\in E$.
In fact (T7) bounds the logarithmic length of every radial path by
$L_s=C\log(1/(1-s))$. Its image stays in the punctured target disc
for the preceding step, since $\inf_E t_m\to\infty$. The first lift
has logarithmic length at most $2CL_s/t_m<1$ for large $m$.
Each further lift reduces this bound by a factor at most $1/2$, by
(T6). These estimates hold up to a putative first exit in the input
coordinate and so preclude such an exit. The lifted discs are
single-valued by simple connectivity, and univalent since they are
inverse sections over an embedded disc. The lifts are consistent
on nested subdiscs by uniqueness. Denote the resulting local inverse
of $G^m$ by $I$, defined on $\psi(s\mathbb D)$.

In particular $I\psi$ shrinks uniformly on these compact parts. Its
derivative modulus at zero in the source coordinate is
\[
                r_m(y)= |I'(z_m)|\, r_U(z_m),                          \tag{T8}\label{eq:T8}
\]
where the intermediate derivative and radius use the same coordinate.
This is positive and tends to zero uniformly on $E$, by Cauchy's
estimate.  The argument requires no uniform extension of
$I$ to the entire component.

Choose a density and unit Lebesgue point $x_*$
of $E$ and the field. At each $m$ choose $y\in E$ with
$|y-x_*|\le100r_m(y)$ and $r=r_m(y)$ greater than half the
supremum under this condition. The set is nonempty since $x_*$
qualifies. The field in $r$ units at $y$ tends to a unit constant,
and $E$ fills these units in area on every compact disc. Pull
back by the rescaled charts of the last component composed with
$I$ as just constructed. In the disc model with marked parameter
in a compact subdisc the limits are univalent. Fixed degree is
impossible since an open subdisc away from zero maps away from
the boundary marks, contradicting uniform convergence on $E$.
Degrees tending to infinity give all rotations in the limit,
impossible for a regular field at the rotation centre.

In the other case the half-plane charts $Q$ of Section~\ref{last} have depth parameter $T\to\infty$, with
$\alpha r$ in their definition replaced by the fixed target
radius. The limit $Z$ of $(IQ-y)/r$ is univalent on the left
half-plane, $Z(-1)=0$, $|Z'(-1)|=1/2$. Its pulled-back field is
invariant by all imaginary translations. Hence $Z'(v+it)/Z'(v)$
is constant real for each real $t$. Differentiating in $t$ gives
$iZ''/Z'$ constant real, so $Z$ is affine. The other possibility
would have a real nonzero period, impossible for a univalent
map of this half-plane. At nearby points in this chart the
ratio $r_m(IQ(v))/r$ tends to $-\Re v$. To compute it use the
same inverse germ $I$ there and multiply $|(IQ)'(v)|/r$ by
$-2\Re v$ in the universal case or by
$(1-e^{2l\Re v})/(l e^{l\Re v})$ in the disc-edge model, where
$l\to0^+$. These formulae concern points with the same itinerary
through the indicated inverse, which holds identically on the
patch. On $D(-4,1/2)$ the limiting ratio is at least $7/2$.
Thus a disc of radius $r/10$ within $3r$ of $y$ has ratio
greater than two throughout. It meets $E$ by density since it
lies within $103r$ of $x_*$. The new point still satisfies
the distance test and contradicts the choice of $y$.
This excludes the field on the set in Lemma~\ref{term}.
No rigidity theorem about escaping dynamics is needed here.

\end{proof}
\subsection{An individual orbit with an angular limit}

For an individual point with pure angular limits at every
scale, the same lifts have a limiting field with exactly one
angular singularity at the parameter mark, using the derivative
normalisation there. In bounded degree on an interior patch
away from the mark and zero, the last step has a univalent
limit onto a physical patch, forcing physical regularity there.
For unbounded degree with an interior mark the rotations would
fix the unique singularity and require the angular factor to
transform by $e^{2i\theta}$ instead of $e^{i\theta}$. At a
half-plane limit the translations would move the unique
singularity. The same conclusion holds after any fixed regular
initial segment. Univalence of that segment transports the
pure angular limit to the next centre because its centred
rescalings are similarities.

\subsection{Orbits with a regular limiting patch}

Let $z\in J_\infty(f)$ and suppose at every sequence of shrinking
scales centred at $z$ there is, after extraction, a regular limiting
patch arbitrarily close to zero. Suppose there are no singular
arrivals arbitrarily close to their corresponding values of $S_\infty(f)$ at
positive times, counting an exact hit as arbitrarily close.
If a subsequence of orbit points converges outside $D$, take $H$
missing that limit and use Section~\ref{widths} with $U_0=X\setminus H$ and
these orbit points, passing to sufficiently late times. The early
condition holds for the singular values that abscond. The radii at $z$
tend to zero. The rescaled maps in units $w_N$ have a univalent
limit on a fixed small disc. If $w_N$ stays bounded below this
gives a physical regular patch, impossible. If $w_N\to0$ apply
the single-band conclusion of Section~\ref{repeat} with scale $w_N$. Transfer
a regular patch close enough to zero into the disc of convergence
to the identity to contradict (R). This is \cite[Lemma~16.1]{YeChenRational2026}, with
the additional early exclusions. Thus the only remaining possibility
is convergence in distance to $D$.

In particular almost every point of the unit field approaches at
least one value in $S_\infty(f)$ along singular arrivals. Exclude the countable
set of orbits hitting a singular value or a periodic point. Choose
a positive-area subset $E$ of the unit field in $J_\infty(f)$ with a
common nonempty set $P$ of values of $S_\infty(f)$ approached by singular
arrivals, and a common positive lower bound for distances on
singular arrivals at all other values of $S_\infty(f)$. This uses finiteness of
$S(f)$ and a countable choice of lower bounds. Choose $x_*\in E$ a
density point of $E$ and Lebesgue point of the field. The positive
orbits from the singular values of $P$ have this same avoidance of the
other values of $S_\infty(f)$, reducing the bound if necessary. Indeed follow
the orbit of $x_*$ from inputs converging to the chosen singular value,
through any fixed number of steps. An arrival with small output
distance in a specified singular component persists by continuity.
Also $P\subset J_\infty(f)$ by closedness of $J(f)$.

In particular, at a point with pure angular limits at every scale
the absence of arbitrarily close singular arrivals at values of
$S_\infty(f)$ would imply convergence in distance to $D$. Its orbit
would be regular, since a critical point would give an exact
arrival at a singular value in $S_\infty(f)$. The individual
argument above excludes this possibility.

\section{A first visit with variable starting point}\label{select}
We now work with the set $E$ and the point $x_*$ just chosen.
A first visit from $x_*$ alone would not suffice. The second
alternative of Proposition~\ref{alternatives} gives a larger
disc whose centre can move. We must allow the starting point
to move too, and measure its distance to $x_*$ in its own radius.
Call the singular values in $P$ the selected values.

Choose $H$ avoiding the orbits of $S(f)$ and $x_*$ as above. Use as
base $V$ either $V_b$ or a level interpolated between $V_b$ and
$V_{b+1}$ as in Section~\ref{levels}, with $b\to\infty$. Write
\[
       V[h]=f^{-h}V,\quad r_h(z)=R_{V[h]}(z),\qquad r_p=r_0(p)
                    \quad(p\in P)
\]
in this section. The orbit of each mark stays in all the required
levels since $H'\cap W$ maps into $H$. We also use (1) for the
system starting at this $V$. Indeed $H'$ is uniformly perfect,
contains $H$, and $X\setminus f^{-1}(X\setminus H')$ is uniformly
perfect by thickness of the pull-back. The proof of interpolation
uses only uniform constants and thus works a second time. All new
pull-backs are nested and lie between the relevant original levels.

Partition $P$ into $G$ and $B$ according as a quadratic parametrisation at
$r_p$ exists with a bounded constant along the ultrafilter or does
not. We show that $B$ is empty. Suppose otherwise. For $p\in G$
choose $0<t_p\le1$ such that (10) is valid on a neighbourhood
of $|z|\le a_*t_p$ in units $r_p$. Take $t_p=1$ on $B$. As in
\cite[Section~16.3]{YeChenRational2026}, allow
\[
                 a_*/2<\lambda<3a_*/4
\]
and discard the countably many values for which some chart at
$p$ in units $r_p$ has an angular singularity on $|z|=\lambda t_p$.
Throughout this section tests at a singular value require a singular arrival.

Fix $0<a<a_*/4$ and let $Q$ be the first arrival from $x_*$ at
a value $q\in B$ within $a r_q$. It exists by the definition of $P$,
and tends to infinity. Choose an integer $D_0$ at each index
so large that, for every $p\in G$ and $1\le L\le Q$, there is
no $y\in E$ satisfying both
\[
      d(y,x_*)\le100 r_{D_0+L}(y),\qquad
                         |w_p(f^L y)|\le r_{D_0}(p).                  \tag{11}\label{eq:11}
\]
For fixed data there are finitely many tests and $f^L x_*\ne p$.
Uniform shrinkage on $J(f)$ and continuity at $x_*$ suffice.
This choice precedes $\lambda$. In particular we may use a
single $D_0$ for all the retained circles. We only need (11) at
values in $G$. All the limits used to discard circles, and those
used to select a singular value for a particular circle, refer to
the same ultrafilter.

For $p\in G$, let $J_p$ be the first positive time from $p$ to
a singular value $v\in P$ within $\lambda t_v r_v$, with infinity allowed.
Set
\[
 m_p=\min(J_p,D_0),\qquad u_p=r_{m_p}(p).
\]
For $p\in B$ take $m_p=0$, $u_p=r_p$. At values in $S_\infty(f)\setminus P$ use
cutoff zero and fixed bounded units dominating the radii. All
singular values that abscond retain infinite cutoff. In particular before
$m_s$, at any positive time from any singular value $s$, there is no
arrival at $v\in P$ within $\lambda t_v r_v$. For singular
values that abscond use the fixed separation of $D$ from $P$.

Choose a sufficiently small fixed $\delta>0$ as detailed below.
Minimise $1\le L\le Q$ among all $y\in E$ and singular values $p\in P$
with a singular arrival at $p$ such that
\[
 \begin{aligned}
 d(y,x_*)&\le100\,r_{L+m_p}(y),\\
 |w_p(f^L y)|&\le
       \begin{cases} a r_p &p\in B,\\
                     \delta u_p &p\in G.
       \end{cases}
 \end{aligned}                                                        \tag{12}\label{eq:12}
\]
There is a candidate $x_*$ at time $Q$. Fix a singular value at this
earliest time and choose a candidate whose positive radius
$\rho=r_{L+m_p}(y)$ is greater than half the supremum at that
time and singular value. The landing condition puts $f^L y$ in
$V[m_p]$, so radii of candidates are positive.

\paragraph{Earlier arrivals.} The earlier tests for $B$ fail by minimality
because $r_\ell(y)\ge\rho$ for $\ell<L$. For $s\in G$ and
$\ell<L$, if $\ell+m_s\le L+m_p$, again use nesting and minimality.
In the remaining case $k=L-\ell<m_s$. A hit at time $\ell$
within $\delta u_s$ would allow us to follow $s$ for $k$ steps
alongside that orbit. Join the two points by a segment in $V[m_s]$
of hyperbolic length at most $C\delta$, by thickness. Its image
after $k$ steps is in $V[m_s-k]\subset V$ with at most that
hyperbolic length. Since the final point is within the small test
at $p$, this path stays within $C'\delta r_p$ of that point.
The path just before the final step is in the same component
over $B_p$ as the actual input. Thus the orbit from $s$ has a
singular arrival at $p$ within $\lambda t_p r_p$, a contradiction.
Here choose
\[
        a+C'\delta<a_*/2,\qquad
        (1+C')\delta<(a_*/2)\min_{v\in P} t_v,\qquad \delta<1.
\]
The constants use just the uniform geometry at the tests. This
argument is why the arrival condition needs to be imposed on
the last component, including when the earlier starting point
varies.

Apply Sections~\ref{last} and~\ref{quadratic} with final level $V[m_p]$, radius $u_p$
and the above units and cutoffs. The level bounds follow by nesting.
Choose $\alpha$ strictly between the corresponding threshold
$a$ or $\delta$ and $(a_*/2)t_p$. The early exclusions apply
because $u_p\le r_p$. The first application in Section~\ref{quadratic} is
valid by (12) and the preceding paragraph.

The large discs of the second alternative are impossible. For
a fixed sufficiently large $R$, their images in the source chart
at $y$ in units $\rho$ lie in $V[L+m_p]$ and all their points
pass the same final test. In the concentric disc of radius $R/4$
the covering radius in physical units is at least $R\rho/2$,
by disc inclusion and asymptotic linearity of the chart. The
distance to $x_*$ is at most $(100+6R)\rho$. These points still
satisfy the first line of (12). The disc meets $E$ eventually by
density at $x_*$, since $R$ was fixed before taking the limit of the sequence. This contradicts maximality up to a factor two. We
therefore obtain a quadratic parametrisation satisfying (9) at $p$ in units $u_p$.
If $p\in B$ this contradicts the partition. Hence $p\in G$, and
(11) forces $M=m_p=J_p<D_0$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=stealth]
\draw[ink,dashed] (0,0) circle(.51);
\fill[ink] (0,0) circle(1.4pt) node[below] {$y$};
\fill[rust] (-2,.28) circle(1.6pt) node[above] {$x_*$};
\draw[<->] (-2,-.75)--(0,-.75) node[midway,below] {$\le100\rho$};
\filldraw[draw=sea,fill=sea!5] (4,.36) circle(1.78);
\filldraw[draw=sea,fill=sea!19] (4,.36) circle(.445);
\draw[->,sea] (4,.36)--(5.78,.36) node[midway,above] {$R\rho$};
\fill[ink] (3.85,.22) circle(1.4pt) node[below] {$\tilde y$};
\draw[ink,->] (5.9,-.7)--(4.4,.12);
\node[anchor=west,align=left] at (5.87,-.85) {\small inner quarter};
\end{tikzpicture}
\caption{The second alternative in starting coordinates.
Fix $R$ first. The inner quarter meets $E$ by
density at $x_*$. A new starting point $\tilde y$ there has
radius at least $R\rho/2$ and passes the same distance test.}
\end{figure}
\subsection{Intermediate scales and the two circles}

For every sequence $v\in[u_p,r_p]$ take a level $V'$ between
$V[M]$ and $V$ with $r'=R_{V'}(p)\asymp v$, using (1). Minimise
the time $L'\le L$ of a singular arrival from $y'\in E$ at $p$
within $\delta r'$ with
\[
             d(y',x_*)\le100 R_{f^{-L'}V'}(y').
\]
The previous candidate qualifies by inclusion. Here one uses the original $y\in E$, since the lifted centre $I(0)$ need not belong to $E$. Maximise the radius
within a factor two at this earliest time. Use the old cutoffs and
units, increasing just $u_p$ to $r'$. Earlier arrivals at $p$
are controlled by this new minimality and $f^{-1}V'\subset V'$.
For another value $s\in P$, if $\ell+m_s\le L'$ the old
minimality applies since
$f^{-L'}V'\subset V[L']\subset V[\ell+m_s]$. Otherwise follow
$s$ as in the earlier-arrival argument, using $r'\le r_p$.
The new early exclusions at $p$ are also valid in these units.
The same large-disc contradiction now gives a quadratic parametrisation satisfying (9) at
$r'$. Consequently quadratic parametrisations with uniform constants exist
throughout the entire real interval. To see the quantifiers, at each index take the supremum,
over this interval, of the least admissible integer constant,
allowing infinity. If these suprema are unbounded along the
ultrafilter, choose a scale attaining at least half the supremum
when finite, and requiring a constant larger than the index when
infinite. This contradicts the argument for that sequence of
scales and the uniform comparability in (1).

Write $q$ for the singular value first reached from $p$ at $M$ and
$\varpi=\lim w_q(f^M p)/r_q$. If $|\varpi|<\lambda t_q$ use
the original base $V$ and a fixed $\alpha$ strictly between these
numbers. The hypotheses of Section~\ref{join} hold with the original
quadratic parametrisation satisfying (9) at $u_p=R_{V[M]}(p)$ since earlier arrivals from
$p$ are separated even in units $r_v$ for every $v\in P$.
We obtain a quadratic parametrisation satisfying (9) at $q$ and a nonzero angular singularity
at $\varpi$. For $q\in B$ this contradicts the definition of $B$ and for
$q\in G$ it contradicts regularity off zero. Hence
\[
                        |\varpi|=\lambda t_q .                        \tag{13}\label{eq:13}
\]

Take $\#G+1$ retained values. Two, $\lambda^-<\lambda^+$, select
the same $p$. Then $M^+\le M^-$ and $u_p^-\le u_p^+\le r_p$.
Keep the landing for the smaller circle at $q=q^-$ and take $\alpha$ strictly
between $\lambda^-t_q$ and $\lambda^+t_q$.

\begin{itemize}
\item If $u_p^-=o(r_p)$, the intermediate scales for the smaller circle
  give a pure angular limit at $p$ in units $u_p^-$. A fixed simple
  critical preimage exists by any one parametrisation. Use case 2 of
  Section~\ref{join} with zero cutoffs on $S_\infty(f)$, ordinary units $r_v$ on $P$,
  and fixed units on values in $S_\infty(f)\setminus P$. The earlier arrivals
  satisfy the required separation by the smaller circle test.
\item Otherwise $u_p^-\asymp u_p^+\asymp r_p$. Use case 1 with the parametrisation,
  cutoffs and units for the larger circle. The ordinary clearance
  from the smaller circle test still suffices. The early exclusions follow
  from $\alpha<\lambda^+t_q$.
\end{itemize}

In both cases the angular singularity at the landing for the smaller circle contradicts
the choice of the retained circle by (13). Thus $B$ is empty.

\section{The last orbit segment}\label{endabsence}

The preceding argument applies to every sequence of the original
and interpolated bases. It follows that every value in $P$ admits
quadratic parametrisations at all sufficiently small real scales with a common
bound. Indeed for a sequence of such scales tending to zero choose
an interpolated base by Section~\ref{levels} at that one singular value and use
comparability in (8). An unbounded sequence of least constants
would put the value in $B$. By Section~\ref{quadratic} the field at each value in $P$ has pure angular limits at every sequence of scales, after
extraction.

Fix $p\in P$. Section~\ref{access} now implies that its positive orbit
has singular arrivals arbitrarily close to values of $S_\infty(f)$. These can
only be at values of $P$ by the definition of $E$. With $V=V_b$,
take the first such arrival within $(a_*/2)r_q$ at any $q\in P$,
and use $\alpha=3a_*/4$. Again use zero cutoffs on $S_\infty(f)$, ordinary
units on values of $P$ and fixed units at values in $S_\infty(f)\setminus P$.
The previous steps have the required clearance. A fixed simple
critical preimage of $p$ exists and the field is pure angular at
the source scale in Section~\ref{join}. Case 2 gives a nonzero angular
singularity at the landing in units $r_q$. The limit there is
pure angular about zero and regular away from it, a contradiction.

This gives the implication from (R) and the results of Parts II and III to absence of a field on $J_\infty(f)$ for proper-domain
finite-type maps. In particular the two-circle argument needs
no bound on the set of ramification degrees, no compactness
assumption on the postsingular set, and no separation of the
singular values that abscond from its accumulation points. 

This concludes the connected proper-domain case of
Theorem~\ref{mainA}.

\parthead{V}{The number of independent parameters}
\section{Tangent vectors and quadratic differentials}\label{deform}
Choose a small open set in the full parameter space of
Section~\ref{intro}. We call a relation \emph{persistent}
if it holds throughout a parameter neighbourhood.
We will first exclude persistent
relations and neutral cycles, then vary singular orbits that
approach the boundary. The final argument assigns to each
tangent vector a Beltrami differential whose restriction to
the survivor set is invariant. This is where
Theorem~\ref{mainA} enters.

\begin{definition}[Marked deformation space]\label{markedspace}
Choose a finite union $A$ of repelling cycles avoiding $S(f)$,
with at least three points on a sphere and one on a torus.
Put $B=A\cup S(f)$. In the Teichmüller space of a marked
surface two representatives give the same point if a conformal
identification makes the markings isotopic relative to the
indicated points. We use
\[
 \operatorname{Def}_A^B(f)
   =\{\tau\in\operatorname{Teich}(X,B)\colon f^*\tau=\pi_A\tau\}.
\]
Here $\pi_A$ forgets $B\setminus A$. To form $f^*\tau$, pull
back on $W$, retain the original structure off $W$ and mark
by $A$. Thus the two markings from the introduction agree on
$A$ and are isotopic relative to $A$. Closeness is measured in
the Teichmüller topology.
\end{definition}

\begin{knowninput}[Epstein's deformation theorem]\label{epstein}
For an admissible pair $A\subset B$ with $A\subset W$,
$f(A)\cup S(f)\subset B$ and the genus-dependent lower bounds of
Definition~\ref{markedspace}, the deformation space of a
nonexceptional finite-type map is a complex manifold of dimension
$\#(B\setminus A)$. Its cotangent space at the base point is
the quotient displayed below. See \cite[Definition 11 and
Theorem 2]{Ast}, after \cite{Eps}.
\end{knowninput}
The exceptions in \cite[Definition 5]{Ast} are automorphisms, torus endomorphisms and flexible Lattès maps. Do not confuse this list with the broader convention of \cite[Section 2.2]{ABF}, which also includes entire functions.
The auxiliary cycles satisfy $f(A)=A$. Write $s=\#S(f)$ for the
dimension in the full parameters. In a local coordinate the
push-forward of an integrable quadratic differential has coefficient
\[
 (f_*q)(w)=\sum_{f(z)=w}\frac{q(z)}{f'(z)^2}
\]
at regular values wherever the series converges absolutely.
The formula accounts for inverse branches of every component.

Use local marked families
\[
 f_t=\phi_t f\psi_t^{-1}\colon W_t=\psi_t(W)\longrightarrow X_t,
 \qquad \phi_0=\psi_0=\mathrm{id},
\]
where the markings agree on $A$. On a parameter disc write $\eta$
for the infinitesimal Beltrami coefficient of $\phi_t$. The one
for $\psi_t$ is $P\eta$, where $P\eta=f^*\eta$ on $W$ and is
zero off $W$. The markings move every fixed point holomorphically
in the total family of compact surfaces. These are the usual local
coordinates for the deformation space. Namely take a holomorphic
Beltrami section for marked $X,B$ and use its pull-back extended
by zero for marked $X,A$. The two resulting marked surfaces agree
after forgetting to $A$ by the definition of the deformation
space. Identifying their holomorphic universal curves over
Teichmüller space yields the displayed markings. Equivalently
one may use normalised solutions in uniformising charts. The
arrow is holomorphic in the total family by matching the complex
structures, or by testing on the moving graphs through all points
of $W$ in local product coordinates.

The difference $\xi=\dot\phi-\dot\psi$ is an intrinsic continuous
vector field with
\[
      \bar\partial\xi=\eta-P\eta,\qquad \xi|_A=0.
\]
By Input~\ref{epstein} the cotangent space is
\[
 Q(X,B)/\nabla Q(X,A),\qquad \nabla q=q-f_*q ,
\]
where $Q(X,B)$ denotes integrable meromorphic quadratic
differentials with poles at most simple in $B$ and nowhere else.
In particular if $\nabla q\in Q(X,B)$, its pairing with all
tangents is zero exactly when $\nabla q=\nabla q_0$ for some
$q_0\in Q(X,A)$. For integrable $q$ with $\nabla q\in Q(X,B)$ the pairing of $\nabla q$ with the tangent represented by $\eta$ is
\[
                   \int_X q\,\bar\partial\xi.                         \tag{P1}\label{eq:P1}
\]
We use the ordinary Beltrami pairing with area in a conformal
coordinate. The pushforward is computed over $W$ only. Absolute
summability in $L^1$ and area change justify the formula even for
infinitely many sheets. Off singular values and images of poles
the sum is locally normally convergent on any common unbranched
disc by the mean inequality and finite total mass.

There is no nonzero integrable $Q=f_*Q$ meromorphic off a finite
union of curves and poles if some regular open patch of $Q$
meets $J(f)$. Indeed equality of the integral norms forces $Q=0$
almost everywhere off $W$ and equality in the triangle inequality
in each fibre almost everywhere. The set where $Q\ne0$ maps
forward into itself modulo null sets, and on it the field
$\overline Q/|Q|$ is respected by the forward map by phase
alignment. Pull that field back to all points eventually in
the set, using the first hitting time. Every iterate pulls
null sets back to null sets. This gives an invariant field
regular near a Julia point, impossible on a proper domain by
\cite[Theorem 6.1]{MR}.
For meromorphic $Q$ with finitely many poles the required patch
exists by perfectness of $J(f)$.

A useful first consequence is that $\phi_t(s)=\psi_t(b)$ cannot
persist for $s\in S(f)$ and a marked $b$ which is a critical point or
belongs to $X\setminus W$. At a coincidence normalise the base
so $b=s$. Take a meromorphic $q$ with a prescribed nonzero simple
pole at $s$ and only auxiliary simple poles in $A$. Existence
follows by Riemann--Roch, taking $A$ large enough that
$H^0(X,TX(-A))=0$. Since the pole either has image in $S(f)$ or
is outside $W$, $\nabla q\in Q(X,B)$. Its class cannot vanish by
the preceding invariant-differential argument and the prescribed
pole. But (P1) is a nonzero scalar times the evaluation of $\xi$
by that pole at $s$, by integration by parts. This precludes
persistence. The argument works after re-basing at any point
of a local full family. A trajectory starting at a singular value
also cannot persistently land at a fixed moving boundary point
after several steps by the same chain calculation given next.

\section{Finite relations and neutral cycles}\label{neutral}
We use the same test three times. Prescribe principal parts so
that their contributions cancel under push-forward except at
allowed marked points. A persistent relation would annihilate
the resulting cotangent vector.
\subsection{Simple poles along a segment}

Suppose $z_0=s\in S(f)$ and $z_{i+1}=f(z_i)$ for $0\le i<n$,
and $z_n$ is a critical point or in $X\setminus W$. Suppose
this segment persists with the same initial singular marking and
the endpoint moving by $\psi_t$. For an endpoint in a critical
fibre the critical marking has this form automatically.
With $h_i=\dot z_i-\dot\psi(z_i)$ differentiation gives
\[
 h_0=\xi(z_0),\qquad h_{i+1}=Df(z_i)h_i+\xi(z_{i+1}),\qquad h_n=0.
\]
Use distinct points on the segment. For an eventual boundary
hit they are necessarily distinct. For a superattracting cycle
choose a singular value on the cycle just after a critical
point and stop at the next critical point, possibly at time
zero. Use simple pole coefficients $\alpha_n\ne0$ and
$\alpha_i=\alpha_{i+1}Df(z_i)$ in local coordinates, interpreting
these as covectors. Prescribe these poles and auxiliary poles
in $A$. Repellers in $A$ can be chosen away from the segment.
At every regular arrow, the pushed simple pole has the required
next coefficient. Uncancelled poles of $\nabla q$ are allowed
at $A$, $S(f)$, and nowhere else. Indeed the last arrow from
the endpoint either does not exist or lands at a singular value.
The pairing (P1) is proportional to $\sum\alpha_i\xi(z_i)=0$,
contradicting nonvanishing of its cotangent class. In particular
there is no persistently superattracting cycle.

A persistently marked cycle of multiplier one is excluded by
choosing nonzero simple coefficients satisfying the same
recursion cyclically. Those coefficients exist because the
product of derivatives is one. The velocity equation around
the cycle gives the same zero pairing. We may choose $A$
disjoint from the cycle.

\subsection{Double poles and the multiplier}
For a cycle of unit multiplier $\lambda\ne1$, take coordinates
at the successive points in which all arrows are
$z\mapsto a_i z+O(z^3)$ with $\prod a_i=\lambda$. This is
possible by eliminating the quadratic term for the return
and carrying the coordinate along the orbit. Prescribe principal
parts $dz^2/z^2$ there and only auxiliary simple poles in $A$.
Riemann--Roch gives a meromorphic $q$ with these parts. The
principal parts match under local pushforward, so $\nabla q$
is integrable with at most simple poles in $B$. Although $q$
itself need not be integrable, one may take $\eta$ vanishing
on neighbourhoods of the cycle. Indeed subtract $\bar\partial$
of localised solutions which vanish at the respective centres
and off these neighbourhoods, avoiding all other marked points.
This preserves the tangent relative to $B$ and also the
difference pairing since the corresponding change of $\xi$ is
a vector field minus its lift. In these representatives both
$\eta$ and $P\eta$ vanish near the cycle. Equation (P1) now
holds by ordinary integration off the pole discs, and $\xi$
is holomorphic there near the cycle. Its pairing is a nonzero
constant times $\sum_i \xi'_i(0)$. This is the logarithmic
multiplier derivative. Indeed using these representatives
the two markings are conformal to first order near the cycle
and the linear coefficient of each local arrow changes by
the difference of the two coordinate derivatives, summed
cyclically. Centre motions contribute zero because the
quadratic coefficients vanish. One may realise this choice
by a local holomorphic Beltrami section supported away from
the cycle, using representatives of a basis and the inverse
function theorem on Teichmüller space.

The class of $\nabla q$ cannot vanish. Otherwise $Q=q-q_0$
is invariant with the same double poles. Delete radius $\epsilon$
discs about the cycle in the chosen coordinates, denoting their
union by $U_\epsilon$. In comparing the two integrals
\[
 \int_{X\setminus U_\epsilon}|Q|
 \ \le\ \int_{W\setminus f^{-1}U_\epsilon}|Q|
\]
all contributions away from the cycle have integrable majorants.
At the poles the local inverse discs have radii
$\epsilon/|a_i|$ up to relative $o(1)$, so the limiting boundary
correction is $2\pi\sum_i\log|a_i|=0$. Thus the nonnegative
defect in the triangle inequality has integral tending to zero,
and so does the mass off $W$. More explicitly the difference
of the right and left sides tends to
$-\int_{X\setminus W}|Q|$. Equality of phases follows on every
compact set avoiding the cycle. The same field contradiction
as in Section~\ref{deform} applies. Thus a neutral multiplier different
from one has a nonzero differential in the full space.

\subsection{Exceptional parameters}

These tests exclude superattracting and indifferent cycles at
a residual set of parameters. For precision, cover all local
periodic point equations in the total space by countably many
Weierstrass charts, each with finitely many roots over its
parameter neighbourhood. On a dense open subset of each such
neighbourhood the number of distinct roots is locally maximal
and the distinct roots move holomorphically, even if some
have constant multiplicity greater than one. This follows
by root separation and the holomorphic sum of roots in a small
circle divided by their multiplicity. Shrink further to give
constant exact periods, using the finitely many divisors.
A persistently superattracting cycle would have a persistent
critical step after restriction, since a finite product of
holomorphic derivatives would vanish identically. The tests
above therefore give nowhere dense exceptional sets in those
charts. The identity theorem for positive iterates and the
puncture argument in Section~\ref{cover} exclude identically
zero periodic point equations in the dynamical variable.

\section{Moving an invariant circle in a Herman ring}\label{ring}
The multiplier test cannot see an annulus on which an iterate
acts as an irrational rotation. Instead we measure the average
radial velocity of a circle. The idea of a quadratic differential
discontinuous across the circle is due to Epstein
\cite[slide 25]{Slides}.
\begin{knowninput}[Solving a $\bar\partial$ equation]
Write $K_X$ for the bundle of holomorphic one-forms. For a
holomorphic line bundle $L$ on a compact Riemann surface, the
obstruction to solving $\bar\partial u=\alpha$ for a smooth
$L$-valued $(0,1)$-form lies in $H^1(X,L)$, dual to
$H^0(X,K_X\otimes L^{-1})$ by Dolbeault's theorem and Serre
duality \cite{Forster}. For $L=K_X^2(A)$, allowing a simple
pole at each point of $A$, the dual space consists of holomorphic
vector fields vanishing on $A$. Its vanishing follows from the
degree of the tangent bundle and the size of $A$. The same
vanishing gives the principal part prescriptions above by the
exact sequence for adjoining poles.
\end{knowninput}

Let an invariant circle of an irrational rotation in a Herman
ring and all its images form $\Gamma$. Take one circle in each
ring of a cycle of length $p$. On collars choose annular
coordinates in which the arrows are rotations, so
$q_i=dz_i^2/z_i^2$ is carried to $q_{i+1}$. Choose the circles
away from the finitely many singular values. Construct a
quadratic differential $q$ holomorphic off $\Gamma$ with
possible simple poles in $A$ and with jump $q_i$ across the
$i$-th circle in consistent orientations. Indeed on one side
of each collar take $q_i$ near the circle, cutting off smoothly
farther out in the collar. Subtract a solution of the smooth
part of its $\bar\partial$ equation on $K_X^2(A)$, possible
since by duality the obstruction space is dual to
$H^0(X,TX(-A))=0$. This leaves exactly the prescribed jumps.

Now $\nabla q\in Q(X,B)$. On each disc avoiding $B$ the
only discontinuity in the pushforward is the matching jump
from the preceding circle. The rest is holomorphic by the
normal convergence in Section~\ref{deform}. Removability of the jump
in the difference follows from the matching boundary values.
The class is nonzero. Otherwise $q-q_0$ would be invariant
with a nonzero jump, hence nonzero on an open piece on at
least one side. The component of $X\setminus\Gamma$ on that
side contains Julia points since the corresponding half of
the ring accumulates on its outer boundary in that direction
and the circles all lie in the interiors of Fatou components.
Perfectness and isolatedness of zeros give a regular patch
of this differential meeting $J(f)$. Section~\ref{deform} excludes this.

By (P1) and the jump formula, up to a nonzero universal factor
the functional on tangents is
\[
                 L=\sum_i\frac{1}{2\pi i}\int_{\Gamma_i}
                               \xi_i(z)\frac{dz}{z^2}.               \tag{P2}\label{eq:P2}
\]
It has the same value if we move the first circle to any
other radius in a compact concentric annulus in the same
ring and take its images. Indeed the difference is a sum
of integrals of $q_i(\eta-P\eta)$ over the annuli between
the circles. These telescope by conformal change of variables
and cyclic permutation. This argument also applies when an
intermediate circle passes through a singular value.

In coordinates pulled back by $\phi_t$ the map is
$g_t=f\circ(\psi_t^{-1}\phi_t)$. On compacta of the ring
the displacement of the latter change of coordinate is
$t\xi+o(|t|)$ uniformly, by holomorphic dependence, continuity
and subtraction of the two motions. The first variation
of $\log |g_t^p(z)|-\log|z|$ in the initial annular coordinate is
\[
     \Re\left(t\sum_{i=0}^{p-1}
                   \frac{\xi_i(z_i(f^i z))}{z_i(f^i z)}\right).
\]
Here each $\xi_i$ denotes the coefficient in its own annular
coordinate. Coordinate inclusions apply for all $p$ steps on
a fixed compact subannulus. On every concentric circle the
angular mean of the complex expression multiplying $t$ is
(P2). Choose a real parameter direction with $\Re L>0$.
Then for positive small $t$ there can be no $g_t^p$-invariant
probability carried by a prescribed compact subannulus of
the original ring. Otherwise pass to a weak limit. It is
invariant by the original irrational rotation, so its angular
conditionals are uniform, since all nonconstant angular Fourier modes have zero integral by irrationality, even after multiplication by any continuous function of the radius. Integrating the change of log modulus gives
zero, but after division by $t$ its limit is $\Re L>0$.

\begin{knowninput}[Weak compactness]\label{weak}
On a compact metric space every sequence of probabilities has
a subsequence converging against continuous functions. Similarly
a bounded sequence in $L^\infty$ on a coordinate patch or a
compact surface has a subsequence converging against $L^1$
tests, the \emph{weak-star} convergence used below. Indeed in
each case the test space is separable. Extract on a countable
dense set and extend by the uniform norm bound. The resulting
functional represents a measure or a bounded density by the
Riesz representation theorem or $L^1$ duality, respectively
\cite[Chapters~6 and~7]{FoRA}. Positivity and mass one in the
first assertion are preserved by testing.
\end{knowninput}

We use \emph{generic} for a property on a residual set, that is, one
containing a countable intersection of dense open sets.
Here is the countability argument needed to conclude generic
absence of rings. In countably many local parameter charts
use a fixed topological trivialisation for the surface. Take
all finite unions $K$ of closed coordinate discs from a
countable basis, all positive integers $p$, and countably many
open parameter neighbourhoods where the indicated $p$ steps
are defined on $K$ with margin. The existence of an invariant
probability supported on $K$ is relatively closed there by
weak compactness. At a parameter with a ring choose $K$ inside
a compact concentric subannulus and containing a whole invariant
circle. Such a parameter is on the relative boundary of the
closed locus by the perturbation just constructed. Using a
different trivialisation at the centre is harmless, as $K$
still stays in a slightly larger compact subannulus. These
countably many boundaries are meagre. This proof does not
require differentiable dependence of the ring on parameters.

\begin{knowninput}[Fatou components for finite type]\label{fatou}
By Epstein's no wandering domains theorem and classification
\cite{Eps,AstHDR}, every Fatou point for which all iterates
remain in $W$ eventually lies in the basin of an attracting or
parabolic cycle or enters a rotation domain, a Siegel disc or
a Herman ring. A Siegel disc has an indifferent periodic centre.
\end{knowninput}

Combining Sections~\ref{neutral} and~\ref{ring} with the Fatou classification, at
a residual set of maps every Fatou point whose orbit remains
in the domain is attracted to a cycle with nonzero multiplier
of modulus less than one. In particular no choice of a different
singular value on each boundary of a Herman ring is needed.

\section{Capture and stable absconding}\label{capture}
The next argument follows the method of Astorg, Benini and
Fagella \cite[Sections 2 and 4--5]{ABF}. We need normality of
the singular orbit sections when the compact target varies.
We use the two open conditions of Definition~\ref{hyp}.

Work in an arbitrary nonempty open parameter set. Mark the
singular values locally. For each critical value choose one
critical preimage. For each remaining singular value choose
a logarithmic tract above it, a parametrisation
$g\colon\{\Re v<0\}\to W$ with target coordinate $e^v$, and a
cluster point $b$ of $g(-T)$ as $T\to+\infty$. This point is
on $\partial W$ by the logarithmic model. Under deformation
use $\psi_t$ for these selected preimages and boundary points.
By Section~\ref{deform} we may first pass to an open subset on which
all these selected targets miss $S(f_t)$.
Maximise the number of singular values that are captured or
stably absconding. On a smaller open set the same values keep
their respective behaviours. None of the remaining singular
values can be captured or stably absconding there.

We claim the other singular orbits all stay in the domain for
every iterate on this open set. Suppose one has a first boundary
hit. In a local parameter disc through that map write $z(t)$
for its last defined value and $b_0=z(0)\in\partial W$. All
earlier steps are defined nearby. The equation $z(t)=\psi_t b_0$
can be taken nonpersistent, by Section~\ref{neutral} and restriction to a
suitable complex line. The map $t\mapsto\psi_t^{-1}z(t)$
therefore covers a neighbourhood of $b_0$ on each sufficiently
small parameter disc. This follows by Rouché applied to
$z(t)-\psi_t b'$ in a product coordinate for all $b'$ near
$b_0$. More generally a holomorphically moving target close
to the graph $\psi_t b_0$ uniformly on a closed parameter
disc has the same intersection property, with isolated
intersections after retaining a circle free of coincidences.

At $b_0$ there are inverse islands over a small disc about
any prescribed target $a\notin S(f)$, shrinking to $b_0$.
Here is a useful direct justification. Every neighbourhood of
a boundary point has dense image of its part in $W$, by the
islands property using all test discs in the given target
open set. Choose inputs tending to $b_0$ with images tending
to $a$. Inverse branches through these inputs extend over a
common disc at $a$ since it misses $S(f)$. They shrink on smaller
discs by normality and omission of $b_0$. In genus zero one
can take two fixed omitted points in $W$ with images outside
the disc, in addition to $b_0$. In positive genus use
univalence and area or the hyperbolic metric.

Take $a$ to be the selected target associated to the singular
value being followed. In a sufficiently small parameter disc,
$f_t$ has moving inverse images of $\psi_t a$ on those islands.
Indeed use the original branches at $\phi_t^{-1}\psi_t a$ and
apply $\psi_t$ to their values. These are continuous and
holomorphic by local inversion on regular sheets. They tend
uniformly to $\psi_t b_0$ on that parameter disc. Thus one
can arrange by an isolated parameter intersection that the
singular orbit takes one more step to $\psi_t a$. For a
critical preimage this gives a superattracting cycle containing
the singular value. For a tract it gives a \emph{nonpersistent}
landing on the transported cluster point. Nonpersistence
follows by inversion near the isolated intersection. The
preceding iterates are now all defined on a neighbourhood of
this new parameter.

For the latter alternative, keep that new parameter fixed
as the limit and use Rouché again to replace the transported
cluster point by $\psi_t g(-T_j)$ for $T_j\to\infty$ in its
defining subsequence. The number $m$ of steps to this landing
is fixed, and their composition has bounded derivative in a
fixed neighbourhood of the starting singular value at all
these late parameters. The discs
$\psi_t g(D(-T_j,1))$ contain a ball of radius at least
$cT_j^{-C}$ about the landing. Their next images lie in a
ball of radius at most $C e^{-cT_j}$ at the singular value.
For the first estimate the original half-plane embedding has
derivative bounded below by a negative power at $-T$ in the
physical metric. In genus zero send a point outside the tract
to infinity and use both growth and the derivative theorem
in a disc coordinate on the half-plane. The spherical conversion
costs at most another power. In positive genus use a lift
and a fixed flat or hyperbolic lower density. Koebe gives the
ball inclusion. The markings and their inverses have common
local Hölder exponents and constants on compact parameter
subsets. These give both displayed orders of magnitude.
The return of time $m+1$ thus maps a disc at the singular
value of radius a sufficiently small fixed multiple of
$T_j^{-C}$ strictly inside itself and captures the singular
value. This is the mechanism of Lemma 4.9 of Astorg, Benini
and Fagella. In particular no uniform estimate for a family
of variable-length initial segments is required. This is a
contradiction to maximality in both alternatives.

\subsection{Normality on moving surfaces}

For the remaining singular values the iterates are also normal as
parameter sections locally. For each such singular value every iterate
avoids the chosen target, by the preceding paragraph or the
absence of capture. Thus they avoid the graphs of at least
three distinct regular inverse images of that target, available
locally by the islands just constructed and the target's
separation from $S(f)$. Three disjoint holomorphic sections of
the compact fibres suffice for normality. One proof is to
rescale a hypothetical sequence with unbounded vertical
derivatives on small parameter discs at an interior limit
point. Maximise derivative times boundary distance and use
its reciprocal derivative as the new scale, so the rescaled
derivatives are bounded on compact subsets of the plane and
nonzero at the origin. In a smooth metric on the compact
family over a compact parameter neighbourhood this gives a
nonconstant entire limit into the limiting fibre. In local
product coordinates Hurwitz makes it omit the three limiting
values, contrary to Picard. For several parameters apply the
same rescaling in a direction of large derivative. This also
proves equicontinuity. We will only need this step on
one-dimensional parameter discs.

\section{Representing a tangent by averaging}\label{tangent}
We seek a representative of a given tangent that is invariant
on the survivor set. We first match velocities on a prescribed
set. We then pull back, with corrections at the last points of
stably absconding orbits, and take averages. The first stage
ensures that the second preserves the tangent.

Choose a parameter in the open set of Section~\ref{capture} which also
belongs to the residual set in Section~\ref{ring}. Re-base there. Partition
the $s$ singular values into $a$ captured values, $e$ stably
absconding values and $j$ values in $J_\infty(f)$. The last group
contains all remaining singular values by the Fatou classification.
We shall prove
\[
                       s\le a+e .                                    \tag{P3}\label{eq:P3}
\]
This is the step using absence of line fields.

\subsection{Moving the backward orbit of the auxiliary points}

We first construct velocities of all the marked forward orbits.
In the open set we may assume all equalities between defined
forward singular sections holding at the chosen parameter
are persistent, by removing countably many proper analytic
sets. For captured singular values the iterates are defined throughout
a common neighbourhood by trapping. For stably absconding values we
use the finite lists including the first point outside $W$.
For the singular values in $J_\infty(f)$ we have Section~\ref{capture}. Include coincidences
with the finitely many marked attracting cycles as well, using
local charts and countable exhaustion.

Take any holomorphic parameter disc through the base in the full
space. Choose auxiliary repelling cycles $A$ missed by all the
singular orbits there at the base. There are infinitely many
choices and each singular value can hit at most one cycle.
Mark enough points for normalisation. No singular orbit can
meet these repelling graphs on a sufficiently small parameter
disc, simultaneously for all times. Indeed for the last group
a collision with a repelling graph forces persistent equality
by normality of the orbit sections. If the difference has a
first nonzero Taylor coefficient, successive full periods
multiply that coefficient by arbitrarily high powers of the
repelling multiplier at the collision. This violates Cauchy
bounds from local normality. The other two groups are excluded
by capture or stable absconding.

Consequently all iterated preimages of $A$ move holomorphically
on this same disc. Lift one step at a time. The graph to be
lifted avoids the singular values, so in the marked coordinates
the inverse is obtained by the covering property along the
simply connected parameter disc. Holomorphicity follows by
local inversion. All points in the current fibre are obtained,
by reversing parameter paths. The moving graphs are disjoint
or identical by uniqueness of inversion and continuation along
$A$. This includes different depths by applying enough forward
steps and using the continued cycles. Their base set is dense
in $J(f)$. For example take arbitrarily many disjoint regular
inverse islands of one point of $A$ and apply the islands lemma
for iterates to their source discs.

These graphs are equicontinuous locally by omission of three
marked sections as in Section~\ref{capture}, ignoring the finitely many
exceptional graphs themselves. Limits of graphs through points
approaching any given point in $J(f)$ give the same section by
Hurwitz. Two disjoint sequences of graphs whose limits agree at zero
have identical limits. The extension to $J(f)$ is a holomorphic
motion, also by Hurwitz. Every section of the forward orbit of
a singular value in $J_\infty(f)$ agrees with the extended section through its initial
point, since it avoids the preimages of $A$ at every parameter.
The same argument applies to $\psi_t$ on $X\setminus W$ since
all the preimages belong to $W_t$. Thus on the union of $J(f)$
and $X\setminus W$ these prescriptions form a single motion.

\begin{knowninput}[Extension of a holomorphic motion]\label{motion}
A holomorphic motion of a subset of the sphere over the unit
disc extends to a motion of the whole sphere. Its maps at
parameter $t$ are quasiconformal with dilatation at most
$(1+|t|)/(1-|t|)$ after normalising at zero. We use Słodkowski's
theorem \cite{Sl} only in local product coordinates. Differentiation
at zero gives a continuous velocity with bounded
distributional $\bar\partial$, by holomorphic dependence of
the Beltrami coefficients and the normalised solutions.
\end{knowninput}

There is a velocity $V$ of the moving surface with these values,
such that $V-\dot\phi$ is a quasiconformal vector field on $X$
(a continuous field with distributional $\bar\partial$ in
$L^\infty$). One way to obtain it is to work on finitely many
coordinate discs in product charts on the total space. After
restriction in parameter, all the moving points in a smaller
patch remain in the same product chart by equicontinuity.
The holomorphic motion theorem on the sphere gives a local
quasiconformal velocity by extension of the motion in the
parameter disc. Take differences with $\dot\phi$ to obtain
ordinary vector fields and glue these differences with a smooth
partition of unity. They have the required common values on
the prescribed set. Only velocities, not a global extension
of the holomorphic motion on moving surfaces, are needed.

On the Fatou orbits prescribe the following additional values.

\begin{itemize}
\item For each stably absconding singular value prescribe the actual
  velocities along its orbit. At the last point $b$ we can match
  the velocity by adding to $\dot\psi$ a smooth field with one
  specified value
  there, supported in a small fixed disc about $b$ compactly
  contained in $X\setminus\overline W$. Fix one smooth cut-off
  function per distinct last point in advance. Write $u$ for this sum, with complex
  coefficients depending on the velocity. On the remainder of
  the complement retain $\dot\psi$. The intermediate points in
  $W$ can be treated by smooth corrections in disjoint discs.
\item In a basin of a cycle with $0<|\lambda|<1$, take a holomorphic
  family of Koenigs coordinates at a point of the cycle, with
  return $w\mapsto\lambda_t w$. Each captured singular orbit,
  after a fixed initial segment and in this phase, has tail
  $\lambda_t^n c_t$. If $c_0=0$ the hit persists by the parameter
  choice. Otherwise the required velocities at $w=\lambda^n c$
  are $w(\dot c/c+n\dot\lambda/\lambda)$. The vector field
  $w(\dot\lambda/\lambda)\log|w|/\log|\lambda|$ supplies the
  linear dependence on $n$ and has bounded $\bar\partial$ near
  zero. Add $w$ times a smooth function on
  $\mathbb C^*/\lambda^{\mathbb Z}$ to match the remaining
  finitely many values modulo the return. The prescribed
  constants agree for coincidences modulo the return by
  persistence of actual collisions after sufficiently many steps.
  The added field extends continuously to zero with bounded
  $\bar\partial$, by periodicity in logarithmic coordinates.
  Transport to the other phases and use cutoffs in the basin.
  Only finitely many initial points remain and can be matched
  by local corrections. Coordinate velocities are included
  when returning from the moving Koenigs coordinate.
\end{itemize}

These prescriptions leave a quasiconformal difference
$\delta=V-\dot\phi$ with $\delta|_B=0$. In particular the
coefficient $\nu_0=\eta+\bar\partial\delta$ represents the
original tangent relative to $B$. At every marked point in
$W$ on the forward list or in $A$ we have
\[
          Df(z)(V(z)-\dot\psi(z))=\delta(fz).                         \tag{P4}\label{eq:P4}
\]
This is differentiation of the moving orbit. At a critical
point in that list one has additionally $V(z)=\dot\psi(z)$.
Indeed its image is a marked singular value, so the equality
persists. Local power coordinates then identify the input
with the continued critical point, even for higher degree.

For a quasiconformal vector field $v$ vanishing at $S(f)$ let
$\widetilde f^*v$ denote $v(fz)/f'(z)$ extended by zero at
critical points and outside $W$. It is quasiconformal and
$\bar\partial(\widetilde f^*v)=P\bar\partial v$.

\subsection{Lifting a vector field across the boundary}

For completeness the local Cauchy transform estimate gives
$|v(w)|\lesssim |w-s|(1+|\log|w-s||)$ at a zero $s$.
This follows by splitting the difference of the two Cauchy
kernels at twice the input distance and integrating the
remaining $O(|w-s|/r^2)$ bound. At a critical point division
therefore leaves a continuous zero. Near the boundary the
lift is $O(\operatorname{dist}(z,X\setminus W))$.
Indeed away from $S(f)$ use an inverse over a fixed small disc
and Koebe with a nearest omitted boundary point. Near $S(f)$ the
inverse in logarithmic units at depth $t$ has derivative at
most $C\operatorname{dist}(z,X\setminus W)/t$ by the degree
independent power and universal cover estimates in Section~\ref{capture}
and Section~\ref{access}. The extra factor $1+t$ from the
vector field is absorbed. The spherical comparison can be made
with a second omitted point separated from the nearby boundary
point, using finitely many test points with images off the
small target disc. In positive genus use a local lift. Thus
cutting off at boundary distance $\epsilon$ gives a bounded
error supported in the inner layer of thickness $2\epsilon$,
whose area tends to zero. This proves the distributional
identity including on a boundary of positive area.

\subsection{Keeping the tangent fixed}

Iterate the affine operations
\[
\delta_{n+1}=-\xi+\widetilde f^*\delta_n+u,\qquad
 \nu_{n+1}=P\nu_n+\bar\partial u,\qquad \delta_0=\delta.
\]
By (P4) and the critical point observation, every $\delta_n$
has the same values as $\delta$ throughout the prescribed
forward lists and on $A$. At the last points of the stably
absconding orbits this uses precisely
$V=\dot\psi+u$. Thus
$\nu_n=\eta+\bar\partial\delta_n$ represents the same tangent
relative to $B$ for every $n$. These coefficients are uniformly
bounded in $L^\infty$ because the two terms defining the next
one are supported in disjoint sets and pull-back has norm at
most one. Take a weak-star limit of Cesàro averages. Pairing
with the finitely many cotangent tests passes to this limit
and $P$ is weak-star continuous by its $L^1$ preadjoint $f_*$.
The resulting representative $\nu$ satisfies
\[
                      \nu=P\nu+\bar\partial u .                      \tag{P5}\label{eq:P5}
\]
On the survivor set it is invariant. On $J_\infty(f)$ it
vanishes by Theorem~\ref{mainA}, normalising by the modulus
on the nonzero set. On any orbit that absconds it is determined
by pull-back of $\bar\partial u$ at the first point outside $W$.
As the tangent varies, these contributions span a space of
dimension at most the number of distinct last points of the
stably absconding singular orbits, hence at most $e$.

\section{Counting the attracting directions}\label{count}
\begin{definition}[Attracting torus]

The only remaining contribution to (P5) is on attracting basins.
For a cycle of exact period $p$ and multiplier $0<|\lambda|<1$
let $T=\mathbb C^*/\lambda^{\mathbb Z}$ in a Koenigs coordinate
at one chosen phase. Off the countable set eventually landing
on the cycle, every point of its full basin has a well-defined
projection $\pi$ to $T$. Iterate into that phase sufficiently
far and project its Koenigs coordinate. Different choices differ
by a power of $\lambda$. The projection is holomorphic and
$\pi f=\pi$ on the basin.
\end{definition}
Points over the same value eventually
merge, allowing different numbers of steps, by univalence in
the linearising neighbourhood. It follows by local inverses
and invariance that $\nu$ on the basin is a pull-back from $T$.

For $q\in Q(X,B)$ the sum $\pi_*q$ from the basin is integrable
and holomorphic off the projections of the singular values in
the basin which do not eventually land on the cycle. To see
normal convergence, take a small disc in $T$ avoiding these
projections. Its lifts in the linearising chart shrink to zero
by multiplication by $\lambda^n$. From any selected point in
the basin over its centre, iterate sufficiently far into one
such lift and then continue the inverse of that iterate on the
entire lift. The lift misses all defined forward singular images
since any such image inside the basin would come from a singular
value in the basin with the forbidden projection. The inverse
therefore continues, and gives a section of $\pi$. These
sections exhaust the preimage by path reversal, or by applying
the same construction starting at every point of the disc.
All poles of $q$ in the basin have excluded projections.
The area formula bounds the total $L^1$ norm by that of $q$
in the basin. Local normal convergence and at most simple
poles follow. For the dimension estimate it suffices that
the basin contains a singular value, even if all such values
eventually hit the cycle.

If $n$ is the number of distinct projected values, the space
of such differentials on $T$ has dimension $n$ for $n\ge1$
and one for $n=0$, by Riemann--Roch. Each attracting cycle
uses at least one singular value by the covering argument in
Section~\ref{cover}. Thus the rank of all the basin pairings
$\int_T \nu_T\,\pi_* q$ together is at most $a$. This is
a count of the dimension \emph{after testing against cotangent
vectors}. It does not require the space of invariant Beltrami
forms on a basin to be finite dimensional.

All tangent vectors in the full $s$-dimensional space have now
been represented. Their images under pairing against $Q(X,B)$
lie in a space of dimension at most $a+e$. These pairings
separate tangent vectors by the inclusion into marked Teichmüller
space. This proves (P3). Since $a+e+j=s$, we have $j=0$.
The starting open set was arbitrary. This proves
Theorem~\ref{mainB} for proper domains.

\subsection{Holomorphic maps with infinity fixed}\label{planeproof}

\begin{proof}[Proof of Theorem~\ref{mainC}]
Let $\varnothing\ne W\subset\C$ and let $f\colon W\to\Ch$ be
of finite type with $f(W)\subset\C$. Put
$q=\#(S(f)\setminus\{\infty\})$. The two markings must agree
at $\infty$, which may belong to $\partial W$. We first check the effect of this condition on the
deformation space and on the tests of Sections~\ref{deform}--\ref{ring}.
We then use stability to obtain normality of the remaining
singular orbits. This last step is particularly useful for
entire functions, where no finite singular orbit can hit
the boundary.

\smallskip
\noindent\emph{The parameter space.}
Keep $B=A\cup S(f)$ in Definition~\ref{markedspace}.
In a local coordinate at the common image of $\infty$, the
equation $\phi_t(\infty)=\psi_t(\infty)$ is holomorphic.
Its differential is evaluation of $\xi$ at $\infty$. This
is nonzero by the simple-pole test in Section~\ref{deform},
since $\infty\in S(f)\setminus W$. Thus the equation defines
a complex submanifold of dimension $q$. By a common M\"obius
normalisation we can take the common image to be $\infty$.
We then have precisely the local deformations with both
markings fixing $\infty$. In particular $W_t\subset\C$ and
$f_t(W_t)\subset\C$.

For $W=\C$ this is the space of Eremenko and Lyubich
\cite[Section~3]{EL} up to affine conjugacy. Indeed the two
markings of the plane extend over infinity, and the
dilatation of the source marking is determined by pull-back
on the plane. Normalising by affine conjugacy does not
affect the conclusion.

\smallskip
\noindent\emph{The tests on the submanifold.}
Let $p$ be a quadratic differential with a prescribed nonzero
simple pole at $\infty$ and only auxiliary poles in $A$.
The annihilator of the restricted tangent space is spanned
by $[\nabla p]$. If one of the other tests, with differential
$Q$, vanished on the restricted space, then for some $c\in\C$
and $Q_0\in Q(X,A)$ we would have
\[
                Q-cp-Q_0=f_*(Q-cp-Q_0).
\]
In the simple-pole test for a finite singular value meeting a
critical point or a finite boundary point, every point of the
segment belongs to $\C$ because $f$ omits $\infty$. The
prescribed pole at the last point therefore survives. For a
neutral cycle all its points lie in $W$, and for a Herman ring
the circles lie there too. Thus the principal parts on the
cycle or the jumps across the circles survive. The extra pole
at $\infty$ is at most simple, so it makes no change to the
limiting boundary correction in the double-pole calculation.
In each case the same contradiction as in
Sections~\ref{deform}--\ref{ring} follows.

In particular a finite singular orbit cannot persistently
land at the source marking of a fixed finite boundary point.
Also, on a residual set of the restricted parameters every
Fatou point in the survivor set tends to an attracting cycle
with nonzero multiplier, as at the end of Section~\ref{ring}.

\smallskip
\noindent\emph{Stability and the finite singular orbits.}
We use the stability theorem of Astorg, Benini and Fagella
\cite[Definition~1.4 and Theorem~1.6, $(3)\Rightarrow(1)$]{ABF}.
For a natural family of finite-type maps, a local bound on the
periods of all attracting cycles implies passivity of each
singular value. This means that locally either the orbit
leaves the domain at a fixed finite time throughout the
neighbourhood, or its iterates are all defined there and
form a normal family of parameter functions. For entire
functions this is the stability argument of Eremenko and
Lyubich \cite[Section~8]{EL}. The family here is natural
in the sense of \cite[Definition~1.3]{ABF}, with fixed
target $\Ch$ and holomorphically moving markings.

In an arbitrary nonempty open parameter set maximise the
number of finite singular values that are captured or stably
absconding. On a smaller open set the same values retain these
behaviours, and each captured value still tends to the
continuation of the same cycle. Every attracting cycle uses
a singular value by Section~\ref{cover}, and that value must
be finite. Hence these continued cycles exhaust the attracting
cycles throughout this open set. Their periods are bounded,
so the stability theorem applies.

For a remaining singular value, the first alternative in
passivity would give a landing on the finite boundary, since
stable absconding is excluded by maximality. Write $z(t)$
for the last point of the orbit and $b=z(0)$. The earlier
steps are defined nearby. The equality $z(t)=\psi_t(b)$
cannot persist by the simple-pole test above. On a suitable
parameter disc the zero at $t=0$ is isolated. By Rouch\'e,
$z(t)=\psi_t(b')$ then has a solution for every $b'$ close
to $b$. Taking $b'\in W$ contradicts the prescribed time of
absconding. Thus all the remaining singular orbits stay in
the domain and are normal in the parameter.

\smallskip
\noindent\emph{The count.}
We now apply Sections~\ref{tangent} and~\ref{count} in the
restricted space. At a parameter chosen as there, let $a,e,j$
count the captured, stably absconding and remaining finite
singular values respectively. The last $j$ values belong to
$J_\infty(f)$ by the Fatou classification.

The mark at $\infty$ is still in $B$. The prescribed velocity
there is $V(\infty)=\dot\psi(\infty)=\dot\phi(\infty)=0$.
No correction at infinity is needed, even if it lies outside
$\overline W$. Thus $\delta(\infty)=\xi(\infty)=u(\infty)=0$,
and since the lifted vector field vanishes off $W$, the
iteration in Section~\ref{tangent} preserves this zero.
All the averaged coefficients still represent the original
tangents relative to $B$.

Choose representatives satisfying (P5) for a basis of the
$q$-dimensional tangent space and extend the choice linearly.
The basin pairings have rank at most $a$ and the corrections
at the last points of the stably absconding orbits have rank
at most $e$. If $j>0$, then $q=a+e+j$ gives a nonzero tangent
annihilated by both contributions. Its representative in
(P5) must be nonzero on a set of positive area in $J_\infty(f)$,
since the pairings with $Q(X,B)$ separate tangents. Normalising there by its
modulus on the nonzero set gives a nonzero invariant line
field. This is impossible by Theorem~\ref{mainA}, as $W$
is a proper subset of $\Ch$. Hence $j=0$. The initial open
set was arbitrary, which proves density.
\end{proof}

\section{Maps defined on the entire surface}\label{full}
Here $X$ is connected and $W=X$. First consider the
line-field question and then the consequence for parameters.
\subsection{The affine exceptions}

On the sphere with degree at least two, exclude first maps with
a regular Julia field on an open patch. For them the classification
below applies directly. In the absence of a regular patch,
one may use the preceding argument with the following changes,
following \cite[Sections~2--16]{YeChenRational2026}. Their Theorem 16.4 gives a regular
patch for a nonzero normalised Julia field on the sphere.

\begin{itemize}
\item In Section~\ref{cover} choose critical points at infinity and zero, retained
  under deformation. They exist by Riemann--Hurwitz. All strict
  prefixes of a univalent iterate omit both, so the same
  normality and derivative bounds hold. Identity germs are
  excluded by degree and continuation is automatic. For Section~\ref{iso},
  any disc of univalence of a positive iterate avoids the
  critical point at infinity. In particular the transition
  from centred physical coordinates back to affine coordinates
  is asymptotically linear on expanding discs. In the fixed-time
  case of Section~\ref{timeform}, at an unbounded affine centre the return would
  have $F(x)/x\to1$, impossible because infinity is critical.
\item In Section~\ref{flow} the glued map misses a disc. Indeed every strict prefix
  on the graph discs omits the two normalised critical points,
  so the spherical displacement $d(FT,T)$ is uniformly small.
  A self-map of the sphere of degree greater than one has a
  point taken to its antipode, since otherwise the short
  geodesic homotopy makes it homotopic to the identity. Thus
  an open disc at this actual index is omitted. The end cannot
  land at infinity because along the graph
  $|F(w)-w|\le\tau\alpha |w|$ and infinity is critical. The
  multiplier and remaining return arguments apply without
  change. In Section~\ref{opposite} inverse branches of positive length omit the
  critical point at infinity, as required for the Koebe bounds.
\item For Parts II--IV all singular values belong to the survivor set,
  $D$ is empty, and the power components have
  bounded degree. The one-step estimates, extraction and
  concatenation apply as stated. A regular patch is the one
  alternative retained before applying this contradiction.
\end{itemize}

By \cite[Theorem 6.1]{MR}
a regular patch meeting $J(f)$ requires a full domain. In conformal coordinates the map is
a power $z\mapsto z^j$ with $|j|\ge2$, a Chebyshev polynomial
or its negative, a Lattès map, or an affine torus endomorphism.
The power and signed Chebyshev cases have area-zero Julia set. In the other cases lift
the field to the torus with affine endomorphism $A(z)=az+b$,
$|a|>1$. Its bounded coefficient $g$ satisfies
$g\circ A=(a/\overline a)g$. For every $n$ the Fourier support
of $g\circ A^n$ lies in the image of the dual lattice under
the $n$-th power of the transpose of the real linear part.
Their intersection contains only zero because this linear
part expands by $|a|$. Hence $g$ is constant. A nonzero
constant requires $a$ real, necessarily an integer since it
takes the lattice into itself. In a finite torus quotient
each deck linear part must also be real, hence $1$ or $-1$.
After translation factors are absorbed into the lattice the
sphere case is exactly the flexible Lattès case. Conversely
these real expanding torus maps and their indicated quotients
carry the field induced by a constant direction. The torus
case also follows directly from this Fourier argument without
using any return theorem. In genus greater than one a full
holomorphic self-map of positive degree is an automorphism by
Riemann--Hurwitz. Automorphisms of compact surfaces give no
positive-area Julia set, by normality in positive genus and
the classification of Möbius transformations on the sphere.

\subsection{Full parameters for rational maps}

Ye and Chen \cite[Theorem 1.2]{YeChenRational2026} state density of hyperbolicity
in the space of all rational maps of each degree $d\ge2$.
Their Theorem 18.1 supplies an invariant differential at a map
without critical orbit relations if density fails. For the variant
of the full tangent argument with distinct singular values marked,
we record the following points. Work off the flexible Lattès
locus. It has no open set in a full marked chart. The four
postcritical points of a flexible Lattès map are the branch
points of the torus projection, with only the torus modulus
and discrete affine data. Even in degree four, when only three
of the four are critical values, the full marked space has
dimension at least three. The Lattès maps of a given degree lie
in a proper algebraic locus, by the elliptic curve multiplication
formula in a coordinate normalising three of the branch points.
The preimage has empty interior in a full chart, since a fixed
map with continued markings has locally discrete marked
parameters. Equivalently, fixing the map fixes the marked
repelling cycles and singular values locally, hence fixes its
point of marked Teichmüller space.

Also exclude the power and signed Chebyshev conjugacy classes at
the outset. They have no interior in a full marked space.
This is needed because the test in Section~\ref{deform} can give a
field defined on an open neighbourhood of a Julia point
without being supported on $J(f)$. Sections~\ref{deform}--\ref{ring} now apply by
the affine classification and the torus lift for Lattès
maps in the preceding subsection.
For ordinary rational maps take a maximum
number of captures on an arbitrary open subset. One may
exclude the finitely many relations $s=c$ for a singular
value and a critical point by Section~\ref{deform}. At a remaining
uncaptured singular value choose a critical preimage $c$. Its forward
singular orbit misses $c$ and all backward images of $c$ at
every parameter of the piece. There are at least three
distinct points among $c$ and its first preimages since
$c\notin S(f)$ and the degree is at least two. These give moving
omitted graphs, proving normality without any boundary argument.
For each such test one can shrink to avoid $f(c)=c$ since a
noncaptured singular value cannot be a fixed critical point. The
preimages of suitable auxiliary repellers are dense by
Montel. Sections~\ref{tangent}--\ref{count} finish the count with $e=0$.
Together with the vacuous cases this proves
Theorem~\ref{mainB} for full domains.

An expanding torus endomorphism is hyperbolic. It has no
singular values. It also illustrates the dynamical origin of
the terminology. Its whole non-wandering set is repelling.
Indeed in the flat metric the derivative expands by $|a|>1$.
After translating a fixed point to zero, torsion points of
orders coprime to the degree are periodic, since the map
permutes each such finite group. They are dense, so every
open set returns to itself under some positive iterate in
the sense of nonempty intersection. Thus the splitting of
the non-wandering set into attracting and repelling parts
has empty attracting part here. This example can have the
line fields of Theorem~\ref{mainA}.

\parthead{VI}{Several components}
\section{First visits and line fields}\label{visits}
We now allow an arbitrary compact complex one-manifold $X$.
If the domain is empty there are no singular values to test
and the survivor set is empty.
The device which permits us to use the preceding arguments
is Epstein's first visit to a component \cite[slide 22]{Toulouse}.
It is important here that the return times can be unbounded.

\begin{definition}[Components and returns]\label{graph}
Draw an arrow from a component $Y$ of $X$ to a component $Z$
if some point of $Y\cap W$ maps to $Z$. Call two components
\emph{communicating} if each is reachable from the other along
arrows, allowing paths of length zero. Identify a class of
communicating components with their union $C$. It is
\emph{closed} if no arrow leaves it, and \emph{recurrent} if
it contains a directed cycle. Its \emph{internal map} is
\[
 f_C\colon C\cap W\cap f^{-1}(C)\longrightarrow C .
\]
A singular value of this restriction is called \emph{internal}
to $C$. The \emph{first return} $R_Y$ is $f^{n(z)}$ at a point
$z\in Y$ for which there is a least positive time $n(z)$ at
which the orbit visits $Y$ again.
\end{definition}
Here $X$ has finitely many components by compactness. Every
orbit in the survivor set therefore eventually stays in one
recurrent class. If $Y\subset W$, it has just one outgoing arrow and
maps onto the next component by compactness. A cycle of such
\emph{whole components} is consequently a closed class, and
its first return is an everywhere defined map of a single
compact Riemann surface. Other first returns need not have a
constant return time. We prove in Section~\ref{visits} that
they too are of finite type, following Epstein \cite[slide 22]{Toulouse}.

\begin{lemma}[Epstein's first visits]\label{induced}
Fix a component $Z$ of $X$. On the open set of points which
visit $Z$ at some positive time let $P_Z$ take each point to
its first such visit. The map $P_Z$ is of finite type, as
is its restriction $R_Z$ to starting points in $Z$. Their
singular values belong to the finite set
\[
 B_Z=\{ f^{j(s)}(s)\colon s\in S(f),\quad
      j(s)=\min\{j\ge0\colon f^j(s)\in Z\}\},
\]
with undefined minima discarded. The corresponding assertions
hold for every internal map.
\end{lemma}
\begin{proof}
A finite itinerary specifies an open and relatively closed
part of the domain of the corresponding iterate. Any one
arrow from $Y$ to $Z$ is of finite type on
$Y\cap W\cap f^{-1}(Z)$. Its regular sheets over discs outside
$S(f)$ are a selection of the original sheets. An isolated
missing point with that itinerary in a punctured neighbourhood
is missing from $W$, since a defined point has a locally
constant target component. Thus the arrow has no removable
puncture. These facts also apply to the internal map. Every
nonempty arrow has dense image in its target, so every finite
directed path is realised on an open set.

Let $B$ be a simply connected disc disjoint from $B_Z$. Start
with a preimage of a point of $B$ and lift back along its
itinerary. Each successive inverse extends over the entire
disc already obtained. Indeed a singular value in that disc
would have the prescribed itinerary up to its first visit to
$Z$, landing in $B$. The time-zero convention in $B_Z$ deals
with the first inverse. These branches exhaust the preimage
by path reversal and give a common evenly covered disc for
all times.

At an isolated missing point, the return time and the entire
itinerary are constant on a sufficiently small punctured disc
by connectedness. A limit of the composition would extend
that word through the centre. To see this, use the induction
of Section~\ref{cover}. At the first missing step the cluster
set is dense in the \emph{next component}, by the isolated
singularity theorem. The remaining word is defined and
nonconstant on an open subset there. If there is no remaining
step the contradiction is immediate. At a defined step use
local mapping degree. The continued word still follows the
same itinerary by openness of the components. This proves the
claim.
\end{proof}

\begin{lemma}[Returns and the Julia set]\label{juliareduction}
Suppose $z\in Z$ returns to $Z$ infinitely often. Then
\[
            z\in J(f)\quad\Longleftrightarrow\quad z\in J(R_Z).
\]
If $C$ is a recurrent class and $Z\subset C$, then
$J(f_C)\cap Z=J(R_Z)$, including points which cease to return.
Moreover $R_Z$ has full domain precisely when $C$ is a cycle
of whole components.
\end{lemma}
\begin{proof}
On a connected open set where all iterates of $f$ are defined,
the component itinerary is common to every point. Conversely,
on a connected neighbourhood $D$ of $z$ on which all powers of
$R_Z$ exist, the successive return times are constant across
$D$. Thus all powers of $f$ exist on $D$. Normality for all
times implies normality for the return times.

Suppose the return maps on $D$ form a normal family. For any
sequence of intermediate times $m$ pass to a common component
$Y$ of $f^m(D)$ and consider the numbers $r$ of steps remaining
until the next visit to $Z$. We can suppose $Y\ne Z$. If
$r\to\infty$, take a fixed open disc in $Y$ which reaches $Z$
in a fixed number of steps. Such a disc exists by any one of
the itineraries under consideration. All sufficiently late
images $f^m(D)$ miss this disc. If $r$ is bounded, fix it and
take a convergent subsequence of the return maps $f^{m+r}$.
Near any given point of $D$ the images by $f^m$ miss an open
disc in $Y$ on which $f^r$ is defined with image separated
from the value of the limit there. Such a disc exists by
nonconstancy on an open set. In either case omission gives
normality by Montel on a sphere or the hyperbolic metric on
a punctured surface of positive genus. This proves the first
assertion. We can apply it to $f_C$ since an orbit leaving
$C$ cannot return.

For the second assertion work entirely in $C$. Every
neighbourhood of a boundary point of the internal domain
contains points going to $Z$ in positive time. Indeed one
of the finitely many outgoing arrows accumulates at the
boundary point. Its image there is dense in its own target
by the finite-type islands theorem
\cite[slide 24]{Toulouse}, applied with this connected target.
Follow a finite directed path to $Z$. The same holds at a point
which first hits this boundary after finitely many steps, by
openness. In particular, along a finite orbit avoiding a new
visit to $Z$, a boundary encounter puts the starting point on
the boundary of the return domain.

Consider a point of $Z$ with no further visit. If its orbit
leaves the closure of the internal domain, it has a neighbourhood
with no visit. Conversely, suppose a point in the survivor set of
$f_C$ has a connected neighbourhood with no further visit to
$Z$. It then has a smaller neighbourhood on which every iterate
exists. Indeed for each iterate, a first failure of
definition somewhere on the connected neighbourhood would
give a boundary encounter by continuity, hence a visit nearby.
All these iterates omit in each component other than $Z$ a
fixed open set leading to $Z$, so are normal. This proves
the assertion for no further visit. For finitely many visits
apply invariance under defined steps, which follows locally
by openness and the finite local degree, as in
\cite[slide 25]{Toulouse}.

Finally, if every point of $Z$ returns, the itinerary to
first return is constant. Its first arrow has compact source,
hence fills the next component, and the same argument applies
at every step until the return. This gives a whole cycle.
The converse is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mainA} for general $X$]
Restriction of the coefficient to $Z$ gives an $R_Z$-invariant
coefficient. The pull-back equation holds on each open set of
constant return time away from a null set, and there are only
countably many times. Restrict this coefficient further to the
set of points returning infinitely often, setting it equal to
zero elsewhere in $Z$. This restriction is still invariant
because infinite return is unchanged by one defined return.
By Lemma~\ref{juliareduction} the restriction is supported on
$J_\infty(R_Z)$. The connected case applies.

Let $Z$ run through all components. Each point in the survivor
set visits some component infinitely often. The preimages of
the finitely many exceptional null sets at all finite times
are null. Thus almost every point with nonzero coefficient reaches
one of the cycles in the statement.
On any one phase the Fourier argument of Section~\ref{full}
gives a single parallel direction upstairs if the coefficient
is nonzero on a set of positive area. All other phases are then
determined by pull-back. Conversely the equation on the chosen
phase makes that pull-back independent of the visit used, and
complete invariance shows that the extension by zero works.
\end{proof}

For the local description, away from the branch values of
the torus quotient the parallel field has conformal coordinates
downstairs. At a branch value use $w=u^2$; in this coordinate
the coefficient downstairs is $\lambda w/|w|$ with
$|\lambda|=1$. In particular its almost-everywhere values have
no continuous extension across the centre. On each open set
of constant first entry time the only further points to omit
for regularity are the critical points of the entry map and
the inverse images of the branch values. This is a discrete
set there, hence countable in total. The analyticity assertion
concerns this open part of the support. No regular extension
through its boundary is required.

\begin{corollary}[Regular fields and Fatou components]\label{regularreturn}
On a recurrent class which is not a cycle of whole components,
an invariant differential of type $(-1,1)$ cannot be regular
on a neighbourhood of a point of $J(f_C)$. On a whole cycle
of degree greater than one a regular patch meeting the Julia
set gives the list of Mayer and Rempe for the first return,
namely integer powers of absolute exponent at least two,
signed Chebyshev polynomials, Lattès maps and affine torus
endomorphisms.

Every Fatou point in the survivor set whose orbit avoids cycles
of automorphisms eventually belongs to an attracting or parabolic
basin or a rotation domain.
\end{corollary}
\begin{proof}
Use Lemma~\ref{juliareduction} and \cite[Theorem 6.1]{MR}
for the return to the component containing the patch. Here
one restricts the differential to the component, without
cutting it down to the returning points. A neighbourhood
of regularity is therefore retained.

For the last assertion pass to a component visited infinitely
often and use the connected Fatou classification for its first
return. On any connected open set of infinite return the
successive return times are constant in the space variable.
A periodic Fatou component of period $p$ for the return thus
has a fixed total time for those $p$ visits. On the component
that power of $f$ is exactly the periodic return. Its
intermediate images are Fatou by invariance. In a basin the
intervening iterates converge to the corresponding phases
by continuity near the limiting cycle. For a rotation domain
the same fixed total time gives the rotation, and the whole
Fatou component has that itinerary by connectedness and the
definition of the Fatou set.
\end{proof}

\section{Full parameters on a union of surfaces}\label{general-density}

\begin{definition}[The additional possibility for a disconnected range]\label{terminal}
Let $E(f)$ be the union of the closed classes $C$ for which
$W\cap C$ is dense in $C$ and $f_C$ has no singular values.
The \emph{reduced map} is the restriction
\[
 g\colon U=W\cap f^{-1}(X\setminus E(f))\longrightarrow Y=X\setminus E(f) .
\]
\end{definition}
Since no arrow leaves $E(f)$, we have $U\subset Y$.
In particular all cycles of automorphisms and all cycles of
unbranched torus coverings belong to $E(f)$. A singular value
of an arrow arriving from another component can lie on such
a cycle. It need never be captured or leave the domain.
We give examples below, including one
with a proper domain on the receiving component.

\begin{theorem}[Full natural parameters on several components]\label{severalB}
For a finite-type map on a compact complex one-manifold, the
maps for which each singular value is captured, is stably
absconding or enters $E(f)$ at a finite time form a dense open set
in full natural parameters. Entry at time zero is allowed.
In particular hyperbolicity is open and dense if $E(f)$ is empty.
\end{theorem}

To see that this gives Theorem~\ref{mainD}, take the closed class
containing the point of entry into $E(f)$. The domain is dense there,
no arrow leaves the class and the restriction has no singular
values. These are precisely the three required properties.

For a connected $X$ the only other case is $E(f)=X$, when there
are no singular values. We use the orbit condition of
Definition~\ref{hyp} throughout. It is vacuous for automorphisms,
including those with neutral dynamics. An orbit arriving in a
closed class from outside need have no bearing on its
non-wandering dynamics.

\subsection{Removing the classes in Definition~\ref{terminal}}

The singular values of the reduced map are exactly $S(f)\cap Y$,
since all preimages of points of $Y$ are retained. As in
Lemma~\ref{induced}, a puncture of its domain cannot be
removable. A former class which loses an outgoing arrow has
an open disc outside the closure of its new domain in that
component. Hence the reduced map has no class of the kind
removed. The orbit of an original singular value outside $E(f)$
is the same up to its first exit from $U$. If this exit is
in $W$, the next point belongs to $E(f)$.

A point outside $\overline U$ may lie on $\partial W$ if only
arrows into $E(f)$ accumulate there. We will arrange that the last
point of each stably absconding singular orbit of $g$ also
avoids $\partial W$. It suffices to make this point move
through an open set relative to the source marking.
The last simple-pole test of Section~\ref{neutral} will give
exactly this freedom.

Any small full marked deformation of the reduced map extends
to the original system. Use its two markings on $Y$ and the
identity on $E(f)$. On $W\setminus U$ in $Y$ the source marking
is conformal, so the deleted arrows, precomposed with its
inverse, are holomorphic. The arrows in $E(f)$ are unchanged.
The markings agree up to isotopy and can be taken arbitrarily
close to the identity. This construction works about every
base map. For density it suffices to produce a map in every
neighbourhood in this way. We use no assertion that restriction
of an arbitrary deformation gives a deformation with zero
source dilatation outside $U$.

\subsection{Auxiliary points and the dimension}
Use the marked space of Definition~\ref{markedspace}, now
taking the product of the Teichmüller spaces of the components.
Allow a finite auxiliary set $A$ disjoint from $S(f)$ with
$f(A\cap W)\subset A$. We explain below how to include fixed
auxiliary points on components disjoint from $W$ and regular
preimages as well as repelling cycles. If $E(f)$ is nonempty,
we use this chart for the reduced map in the dimension count.
The approximation statement allows all components of the
original system to vary.

For the moment write $f,W,X$ for a system with $E(f)=\varnothing$,
which may in particular be the reduced system. Its recurrent
classes have either proper first returns or a whole cycle with
rational return of degree at least two. Indeed for a full cycle
the degree is the product of its arrow degrees. In positive
genus a full return is unbranched by Riemann--Hurwitz and
the same then holds for every arrow in the cycle. In degree
one every arrow is an isomorphism. These cases would belong
to $E(f)$.

On each recurrent class take arbitrarily many repelling
periodic points on each component, by passing to $R_Z$ and
using \cite[Theorem 2.2]{MR}. Every such cycle is repelling
for $f$ since the germ of the periodic return is the same.
Choose cycles disjoint from all the singular orbits, each of
which meets at most one cycle. On components where the
domain is empty choose arbitrarily many auxiliary points
disjoint from the finitely many singular orbit endpoints.
On every remaining component outside the recurrent classes,
choose a directed path to one of these two types of component
and take regular inverse images of the chosen points along
the path, including all intermediate points. The graph of
classes has no directed cycles, so the paths can be fixed
in advance. All lifts exist since the points chosen at the
end of each path miss all singular orbits. None of their
preimages can belong to a singular orbit either. This gives
an auxiliary set $A$ as above, with at least three
points in \emph{every} component if desired.

These choices amount to local normalisations. For a nearby
map write $a_t$ for the continuation of each auxiliary point.
Use the repelling branches, the regular inverse branches and,
on an empty source component, the prescribed value $\psi_t(a)$.
A small smooth isotopy fixing $S(f)$ can send every $a\in A$
to $\phi_t^{-1}(a_t)$ in pairwise disjoint discs. Compose
$\phi_t$ on the right with its final map and $\psi_t$ with
the lift from the identity. Then both new markings take $a$
to $a_t$. Indeed on the domain this follows by local inversion
of the arrow ending at the continued next point. Off the
domain the lift fixes the starting point. Their relative
isotopy class is the identity for sufficiently small changes,
by discreteness of the marked mapping class group. One can
make the same adjustment for a second choice of auxiliary
points. The continuations are holomorphic in local marked
families. This also covers a component which originally
had only arrows going into $E(f)$.

Here are details about lifting isotopies in the pull-back
construction of \cite{Eps,Ast}. Increase $A$ as above to
give at least three points on each component. An isotopy
relative to $B$ between equivalent quasiconformal markings
may be taken through quasiconformal maps of bounded
dilatation, by the quasiconformal isotopy theorem of
Earle and McMullen \cite[Section~1]{EM} applied on the
punctured surfaces. Indeed the identity lift of a
homeomorphism isotopic to the identity relative to $B$
commutes with the deck group and fixes the circle at
infinity, as explained below. Lift from the identity
through the covering
off $B$. The lifted isotopy fixes points over $B$ and
extends by the identity on $X\setminus W$. To see the
boundary assertion, give each target punctured at $B$ its
hyperbolic metric. On the universal disc the identity lift
of each map of the isotopy fixes the circle pointwise. It
commutes with the deck group, hence fixes the attracting
fixed points of its hyperbolic elements, dense on the circle
for a finite-area surface. Such lifts move points a bounded
hyperbolic distance, uniformly for bounded dilatation.
Conjugate the given point to zero and use compactness of
normalised quasiconformal maps fixing the circle. Thus the
same displacement bound holds on each covering component
in $W\setminus f^{-1}B$.

Fixed hyperbolic balls about points tending to a point of
$X\setminus W$ shrink physically. Indeed the covering discs
omit all the auxiliary points on their source components,
since $f(A\cap W)\subset B$. They are normal, and any limit
at such a centre is constant by Hurwitz and omission of the
limiting boundary point. This proves continuity of the lifted
isotopy across that boundary, uniformly in time. At points
over $B$ use the local power model. The extension is
quasiconformal by absolute continuity on lines, using the
area bound for the Dirichlet integral on the open set and
the identity on the complement. In particular the lift
fixes $A$ throughout. For the preliminary change of
auxiliary points the supporting discs miss $S(f)$. Their
regular lifts shrink on smaller discs at the boundary by
normality as in Section~\ref{capture}, giving the required
identity extension for that isotopy as well.

\begin{lemma}[Dimension on a disjoint union]\label{jointdim}
The marked space with these choices is locally a complex
manifold of dimension $\#S(f)$ with cotangent space
\[
   Q(X,B)/(\mathrm{id}-f_*)Q(X,A).
\]
Restriction to the internal map on any closed recurrent
class, retaining just its internal singular values and the
auxiliary repelling cycles there, is a submersion.
\end{lemma}
\begin{proof}
The source structures on all components are pulled back
simultaneously. In local Beltrami coordinates the map is
$\eta\mapsto P\eta$, with zero extension off $W$. The
isotopy argument above gives descent relative to $A$.
The resulting map is holomorphic, using local
holomorphic sections as in Section~\ref{deform}. Its dual
derivative is the sum over all inverse branches on all
components, by the area formula. Consequently the transpose
of the derivative of the difference between forgetting and
pull-back is $\nabla=\mathrm{id}-f_*$. The spaces of quadratic
differentials are direct sums, whereas this operator need
not preserve the individual summands.

We prove injectivity on $Q(X,A)$. For $Q=f_*Q$, the norm
comparison of Section~\ref{deform} shows that $|Q|$ is a
finite invariant measure giving zero mass off $W$. Almost
every point returns infinitely often to its own component
by recurrence. Indeed the successive inverse images of the
set of points in a component which never return are disjoint
and of equal mass. Thus transient components carry no mass.
On any recurrent component where $Q$ is nonzero its direction
field is regular near a Julia point of the internal map,
by perfectness and isolated zeros and poles. As in
Section~\ref{deform} extend by first hitting on the other
components. Corollary~\ref{regularreturn} rules out every
proper return. For a whole rational cycle, only its own
arrows can then contribute positive mass to it. A simple
pole coefficient at an auxiliary point must reproduce itself
divided by the repelling multiplier after one period. Indeed
these points avoid $S(f)$ and the auxiliary points on the cycle
are permuted. Thus there are no poles, and a holomorphic
quadratic differential on a sphere vanishes. This proves
injectivity even on the flexible locus. The holomorphic
implicit function theorem now gives the formula, since the
difference of the product Teichmüller dimensions is $\#S(f)$.

For the submersion first restrict to all the data on the
closed class, including additional incoming singular values.
Its equations involve those components alone. The derivative
of the remaining equations in the remaining variables is
surjective. In fact a kernel vector for its transpose would
give a differential $Q$ on the remaining components equal to
its push-forward there, discarding branches into the closed
class. The same norm argument forces zero loss on discarded
branches and proves vanishing just as above. The implicit
function theorem permits arbitrary small solutions on the
closed class. Forgetting the extra singular values there is
also a submersion, since the intrinsic pull-back factors
through this forgetting and the forgetful map is locally
a projection in the coordinates of distinct additional
points. This proves the assertion.
\end{proof}

\subsection{Whole cycles of spheres}

Consider a whole cycle with rational return $R_Z$ of degree
$d\ge2$ in its own full marked space. It has at least two
internal singular values in total. Indeed the first visits of
these values contain all critical values of $R_Z$, by
Lemma~\ref{induced}, and $R_Z$ has at least two critical values
by Riemann--Hurwitz. By Lemma~\ref{jointdim} the dimension
is therefore at least two.

The power and signed Chebyshev conjugacy classes and the flexible
Lattès locus for $R_Z$ have empty interior in this space.
Here is the additional detail for a composition. Up to
conformal changes on the intervening spheres a rational map
has only finitely many decompositions with a given list
of positive degrees. Over the complement of its critical
values a decomposition gives intermediate coverings of a
fixed finite covering. Each is specified by a partition of
one finite fibre preserved by monodromy. There are finitely
many such chains, and the fillings over the punctures are
unique by the power model. The additional finite markings are
locally discrete for fixed maps. To see the dimension
conclusion explicitly, normalise the return by three labelled
repelling points and map to the space of its coefficients.
The fibres are locally discrete by this finiteness and the
finite choices of periodic points with prescribed periods.
Thus the maximum rank is the dimension of the chart by the
constant rank theorem. The exceptional families just listed
have dimension at most one in these coordinates, as in
Section~\ref{full}, since marking finitely many points of
specified periods gives only finitely many choices. Their
algebraic closures have the same dimension. We can therefore
avoid them on a dense open set. This argument applies to each
phase. By Lemma~\ref{jointdim} the same exclusions can be made
in the full system.

\subsection{The finite tests and the closed classes}

We give the details of the passage from connected parameters
to several components. Work first off the loci just excluded.
The simple- and double-pole tests of Sections~\ref{deform}
and~\ref{neutral}, and the circle test of Section~\ref{ring},
hold with the following specifications.
\begin{itemize}
\item Prescribe principal parts and solve the smooth
$\bar\partial$ equation on each component. The auxiliary
points kill its infinitesimal automorphisms separately.
In the simple-pole test for a prescribed endpoint outside
$W$, choose the auxiliary points off the segment. In
particular a fixed point used to normalise an empty source
component must be kept distinct from the prescribed endpoint.
\item For meromorphic invariant differentials with integrable
poles, recurrence again removes the transient components.
A nonzero restriction on a recurrent component gives a regular
patch meeting its internal Julia set. The same patch is
available for the double-pole test on a component of the
indifferent cycle by the nonzero principal part and perfectness.
In the circle test consider a side on which the differential
with a jump is nonzero. The rotation annulus is a rotation
domain for the first return to that component, possibly
after several visits. Its boundary there belongs to $J(R_Z)$,
by the Fatou argument of Corollary~\ref{regularreturn}.
Hence this side also supplies the required patch. The equality
of phases used in the double-pole test follows from the very
same sum of boundary corrections over the cycle, even on
different surfaces.
\item In each case use Corollary~\ref{regularreturn}. On a
rational cycle the remaining Lattès maps with a regular
invariant line field are flexible by the Fourier argument,
since their Julia set is the sphere. All possibilities have
therefore been excluded.
\end{itemize}
Consequently the nonpersistence results and the residual Fatou
conclusion of Section~\ref{ring} hold. Each attracting cycle
uses an internal singular value. Indeed, if its immediate
components for the internal map contain none, the arrows
between them are coverings, as in Section~\ref{cover}. They
are hyperbolic surfaces by the infinite Julia sets of the
first returns. This contradicts contraction at the cycle.

We first prove density for the internal map on a closed
recurrent class alone. If its domain has an open exterior,
each component has a nonempty open set of stably absconding
points following a fixed path. In this case we can replace a
nonpersistent boundary landing by stable absconding.
At the boundary point choose an accumulating arrow, take an
island over a disc of stably absconding points and apply the parameter
intersection of Section~\ref{capture}. Equivalently choose
a regular value in that disc and take its inverse graphs
tending to the boundary point. These exist by
\cite[slide 24]{Toulouse}. Orbits that do not abscond stably omit
three moving points in each component, by taking three distinct
points in the open set just constructed. This supplies the
normality assertion of Section~\ref{capture}.

Suppose instead that the internal domain is dense. For each
singular value choose a critical preimage or a tract and its
boundary cluster point as in Section~\ref{capture}. We explain
why the selected target $a$ can be reached from every component.
Choose paths from every component to the one containing $a$.
If some vertex has a proper domain, choose the paths to
pass through such a vertex and use one of its outgoing
arrows. This gives infinitely many inverse images of a
regular target along the path by the islands theorem on
that arrow. In the whole rational case go around the
cycle twice before finishing the path, to obtain at least
three inverse images. Let $M$ exceed the lengths of all these
finitely many paths by one.

Shrink to an open parameter set on which no chosen target
is a defined singular image of orders $0$ through $M$.
For each such finite test one first restricts to the interior
of the set of definition or the exterior of its closure.
Where defined, persistent equality is excluded by the
simple-pole test. If the segment has a prior critical point,
stop there first. A repetition before the first critical
point is impossible if the orbit subsequently reaches it
for the first time. This explains the order of these
finitely many exclusions. We may now lift $a$ regularly
along each chosen path, continuing the finite choices
holomorphically. At a boundary encounter, take the path
starting at the target of an accumulating arrow. Its lifted
point avoids $S(f)$ by the extra step in $M$. Inverse islands
of that arrow then give the moving graphs tending to the
boundary point needed for the same parameter intersection.
The resulting landing on $a$ takes a fixed finite number of
additional steps. All these added steps are regular, so the
isolated intersection remains isolated at $a$. The estimates
for the logarithmic tract in Section~\ref{capture} apply with
this enlarged, fixed time. The critical case again gives a
superattracting cycle. For normality the three chosen inverse
images on each component supply the three omitted graphs
for an uncaptured orbit in the survivor set.

Thus on an open set where the number of captured or stably
absconding singular values is maximal, the remaining singular
orbits stay in the domain and are normal in the parameter. The count below
applies to this class alone and proves density on it. In
particular when the domain is dense there is then an
attracting basin, since the class has at least one internal
singular value by $E(f)=\varnothing$.

\subsection{The count and passage between classes}\label{jointcount}

Here are the details needed for the count whenever the
remaining singular orbits are defined and normal on a
parameter neighbourhood. Choose the auxiliary sets above
with at least three points on every component, missing all
singular orbits at the chosen parameter. A collision with
a repelling cycle is excluded by the Taylor coefficient
argument of Section~\ref{tangent}. A collision with one of
its selected preimages implies such a collision. Points
whose orbits reach an empty component abscond, so they lie
outside the survivor set. Shrink the parameter neighbourhood
for the stably absconding singular values and the captured tails. All inverse images of $A$ now move on one
disc, exactly as in Section~\ref{tangent}. The terminal
auxiliary points are continued by the source marking. When
comparing inverse images at different depths, follow them
to the shallower prescribed point. Its subsequent finite
itinerary in $A$ either gives the deeper point or terminates,
so coincidences persist.

These inverse images accumulate on every Julia point.
At a boundary point take any accumulating arrow and use
an auxiliary point in its target outside $S(f)$. At a preimage
of a boundary point use openness. If a neighbourhood of a
point of $J_\infty(f)$ missed the closure of the inverse
images, on a smaller connected neighbourhood all iterates
would be defined. Otherwise a first failure gives a boundary
encounter there. The iterates would omit three fixed points
on each component and hence be normal, a contradiction.
This proof includes transient components. When extending the
motion to the closure, coincident prescribed auxiliary points
on the complement have the source marking already. Thus the
motion agrees with the source marking on the complement
where required. In the velocity construction use the
prescribed velocities on $A$, including points eventually
leaving $W$. The cut-offs at the last points of stably
absconding singular orbits can be supported away from terminal
auxiliary points. The other finite initial
pieces of auxiliary orbits use (P4) and need no new term
in (P5).

All the remaining pairings in Sections~\ref{tangent} and
\ref{count} sum over the components. In particular each
attracting cycle has a single attracting torus, using any
one phase, and at least one singular value. The full marked
dimension is $\#S(f)$ by Lemma~\ref{jointdim}. This proves
(P3) whenever the stated normality holds, finishing first
the case of a single closed recurrent class.

In the general case use the submersions of
Lemma~\ref{jointdim} to arrange hyperbolicity on every closed
recurrent class simultaneously. Each has a nonempty open set
of points captured or leaving through the interior. An empty
terminal component is itself such an open set. From every
component a fixed path leads to one of these open sets.
The paths can be followed from small discs uniformly in a
neighbourhood of the parameter. As in the open-exterior
case above, a nonpersistent boundary hit now leads to capture
or stable absconding. Three points in each of the discs give
normality for all remaining singular orbits.
Maximising the number of captured or stably absconding singular
values and applying the count proves density for $E(f)=\varnothing$.

\begin{proof}[Conclusion of Theorem~\ref{severalB}]
Use this result on the reduced system. For each stably absconding singular value of the reduced map,
the last point of its orbit varies through an open set relative
to the moving source. Indeed
at a coincidence with the source marking of a given point
the simple-pole test excludes persistence and the Rouché
argument of Section~\ref{capture} applies. Work off the
exceptional rational loci as above and take the auxiliary
points away from the finitely many orbits in question. We can
thus arrange for all their last points to avoid the original
boundary $\partial W$, since that closed set has empty interior.
More precisely, on a parameter neighbourhood with fixed times
of absconding, each condition of landing on the transported boundary is closed
and has empty interior, by this argument at each coincidence.
The extended system therefore has exactly the stated finite
outcomes. Each persists on an open set. The graph, the
internal singular sets and density of the domain in each
component are transported by the markings, so $E(f)$ itself
is also persistent.
\end{proof}

\subsection{Why there is a third outcome}
\begin{example}[A singular value on an expanding torus]\label{movingtorus}
Let $T=\mathbb C/\Lambda$, let $X=\widehat{\mathbb C}\sqcup T$
and let $W=\mathbb C\sqcup T$. On the two components put
\[
                  z\longmapsto [z^2],\qquad [w]\longmapsto[2w].
\]
The only singular value is $[0]$. Off that value the first
map is a composition of coverings, and it has an essential
singularity at infinity. The second map is an unbranched
covering. In every natural deformation the first arrow still
has a critical value on the second component, and the return
there is an unbranched self-cover of degree four. It expands
in a flat metric. The incoming value can neither leave nor
be captured. All points of the first component are wandering
where the dynamics is defined, and the non-wandering set of
the system is the repelling torus.
\end{example}

\begin{example}[A proper domain with no internal singular value]
On a compact surface $Z$ of genus at least two, cut along a
finite graph to give a dense simply connected open set $D$,
for instance the interior of a fundamental polygon. Identify
$D$ conformally with the disc and follow this identification
by the universal covering of $Z$. This arrow has no singular
values and there is no isolated missing point. A second
surface can supply an incoming critical value by a double
cover of $Z$ branched at two points. Such a cover is obtained
by cutting two copies along a simple arc and identifying the
opposite banks, with square-root coordinates at the ends.
In every deformation the internal map is still a covering
from a dense proper domain to $Z_t$. Its derivative expands
strictly in the hyperbolic metric of $Z_t$, by applying
Schwarz--Pick to the strict inclusion of its domain and using
the covering isometry for the domain metric. Hence no orbit
on that component can be captured or abscond stably.
Here the obstruction occurs without any whole cycle.
\end{example}

\section*{Sources and acknowledgements}
The mathematical starting point for this account was a set of
AI-generated research drafts prepared during an investigation
with Lasse Rempe in December 2026. They contain the
extensions to proper domains and the separate deformation argument.
This account was written with AI assistance throughout. The
reduction by first visits is due to Epstein \cite{Toulouse}.
We use the version of
Part~II \cite{YeChenRational2026} supplied by Rempe. Part~I \cite[reference~29]{YeChenExponential2026}, lists a manuscript
subtitled \emph{Complex Polynomials}. The version cited here is
entitled \emph{Part II: Rational Maps}.

We acknowledge the extensive dependence on the proof strategy
of Ye and Chen. In \cite[p.~97]{YeChenRational2026} they credit generative AI
with the rational-map argument, including the separate
cutoffs for critical points, the first-entry area estimates and
the induction on critical points. Their Part~I \cite{YeChenExponential2026} describes
earlier sources of the energy method. Drach
\cite{Drach} distinguishes exploratory discussions with ChatGPT
from the authorship of his proof and text. His historical account
points back to work of Ye, Drach--Pardo-Simón--Učakar and
Prochorov--Rempe--Waterman on wandering domains
\cite{YeWandering2026,YeHyperbolicArea2026,DPU,PRW}. For the
deformation argument the contributions of Epstein, McMullen and
Sullivan, and Astorg, Benini and Fagella are particularly relevant.
The present discussion of Zhang's work reports the motivation
communicated by Rempe, without relying on an unpublished theorem.

\clearpage
\begingroup
\small\raggedright
\bibliographystyle{amsalpha}
\bibliography{finite-type-linefields-v11}
\endgroup
\end{document}